\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\GF}[1]{\mathrm{GF}(#1)}
\newcommand{\Wb}{\overline{W}}
\newcommand{\Prof}{\operatorname{pf}}
\newcommand{\Lo}{\operatorname{lo}}
\newcommand{\Hi}{\operatorname{hi}}
\newcommand{\Sh}{\operatorname{sh}}
\newcommand{\LinCone}{\overline{\mathcal{L}}}
\newcommand{\FFCone}{\overline{\mathcal{F}}}
\newcommand{\AbCone}{\overline{\mathcal{A}}}
\newcommand{\hc}[2]{h(#1\,|\,#2)}
\newcommand{\Ih}[2]{I_h(#1;#2)}
\newcommand{\Spn}[1]{\langle #1\rangle}
\newcommand{\sv}{\mathsf}
\newcommand{\rev}{cada2849423a33ee92582b424f7c9881e5c7292c8cc785e5f742f5f8d61fbb18}
\newcommand{\revC}{94aa541829c4ac86c82032d0b225d2c17ab209153406c4e07c5f21e456e29f61}
\newcommand{\revD}{dc5be9df7a6022c49fa2c874efc597337745e2b9e6430bd8f0523ec5dcbaec81}
\newcommand{\revE}{cbc3b86ca8e6006484c041f20607aa569b232bb93c305ee9d5daeccedca053f3}
\newcommand{\revP}{main}
\newcommand{\Wf}{W_4}

\title{Sharp entropy thresholds for subgroups of
\texorpdfstring{$(\mathbb{Z}/4)^4\times(\mathbb{Z}/2)^r$}{(Z/4)\textasciicircum 4 x (Z/2)\textasciicircum r}}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Entropy thresholds for subgroups of \texorpdfstring{$(\mathbb{Z}/4)^4\times(\mathbb{Z}/2)^r$}{(Z/4)\textasciicircum 4 x (Z/2)\textasciicircum r}}

\hypersetup{
  pdftitle={Sharp entropy thresholds for subgroups of (Z/4)\textasciicircum 4 x (Z/2)\textasciicircum r},
  pdfauthor={Yifeng Li},
  pdfsubject={For a finite abelian group, the joint entropies of the cosets of a family of subgroups are the binary logarithms of the indices of their intersections. We determine two sharp thresholds for these entropy functions in the groups (Z/4)\textasciicircum 4 x (Z/2)\textasciicircum r. Every family of at most six subgroups is mapped onto binary subspaces by a single bijection of the ambient set. For at most seven subgroups, the entropy function is the sum of two subspace rank functions, one over the binary field and one over any prescribed prime field of order at least seven. Some families of seven subgroups admit no such bijection, and their entropy function is not the rank function of subspaces over a single division ring. An example of AxelHu with eight subgroups lies outside the closed cone generated by rank functions over division rings, which shows that the second threshold is sharp. The proof classifies configurations of subspaces in the four-dimensional binary residue space and resolves the exceptional configurations by splitting a coordinate, by character duality and by a construction based on the Fano plane. We also prove a simultaneous recoding theorem for at most seven subgroups of (Z/p\textasciicircum 2)\textasciicircum 3 x E, where p is an odd prime and pE = 0. The results are formalised in Lean 4.},
  pdfkeywords={entropy functions, abelian groups, linear rank inequalities, polymatroids, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For a finite abelian group, the joint entropies of the cosets of a family of subgroups are the
binary logarithms of the indices of their intersections. We determine two sharp thresholds for
these entropy functions in the groups $(\ZZ/4)^4\times(\ZZ/2)^r$. Every family of at most six
subgroups is mapped onto binary subspaces by a single bijection of the ambient set. For at most
seven subgroups, the entropy function is the sum of two subspace rank functions, one over the binary
field and one over any prescribed prime field of order at least seven. Some families of seven
subgroups admit no such bijection, and their entropy function is not the rank function of subspaces
over a single division ring. An example of AxelHu with eight subgroups lies outside the closed cone
generated by rank functions over division rings, which shows that the second threshold is sharp.
The proof classifies configurations of subspaces in the four-dimensional binary residue space and
resolves the exceptional configurations by splitting a coordinate, by character duality and by a
construction based on the Fano plane. We also prove a simultaneous recoding theorem for at most
seven subgroups of $(\ZZ/p^2)^3\times E$, where $p$ is an odd prime and $pE=0$. The results are
formalised in Lean~4.
\end{abstract}


\section{Introduction}

The entropy function of a family of finitely valued random variables assigns to each set $s$ of
indices the joint entropy of the variables indexed by $s$. Throughout, a rank function is a function
$s\mapsto\dim_K\sum_{i\in s}V_i$ of subspaces $V_i$ of a finite-dimensional vector space over a
division ring $K$, and linear rank inequalities are the linear inequalities that all rank functions
satisfy. Rank functions over finite fields are entropy functions up to a positive constant factor.
The first linear rank inequality that is not a Shannon inequality is that of Ingleton
\cite{Ingleton1971}, and Hammer, Romashchenko, Shen and Vereshchagin showed that it fails for entropy
functions \cite[Section~4, Theorem~4]{HammerRSV2000}. Dougherty, Freiling and Zeger determined the
linear rank inequalities on five variables \cite{DFZ2009LinearRank}, and they note that none of them
depends on the characteristic \cite[Section~I]{DFZ2015Characteristic}. Characteristic-dependent
inequalities were developed by Blasiak, Kleinberg and Lubetzky \cite{BlasiakKleinbergLubetzky2011},
by Dougherty, Freiling and Zeger \cite{DFZ2015Rate,DFZ2015Characteristic}, and by Pe\~na-Mac\'{\i}as
and Sarria \cite{PenaSarria2019TwentyOne,PenaSarria2021Complementary}. For subgroups $H_i$ of a finite
group $\Gamma$, Chan and Yeung showed that $s\mapsto\log_2[\Gamma:\bigcap_{i\in s}H_i]$ is the
entropy function of the cosets of the $H_i$ that contain a uniform element of $\Gamma$
\cite[Theorem~3.1]{ChanYeung2002}, and that the closure of the cone generated by these
group-characterisable functions is the closure of the set of entropy functions
\cite[Theorem~4.1 and Corollary~4.1]{ChanYeung2002}. Chan proved that abelian groups satisfy the
Ingleton inequality \cite[Theorem~3]{Chan2007Group}.

Two closed cones on $n$ variables compare abelian groups with vector spaces. The mixed-linear cone
is generated by the functions $s\mapsto\log_2[V:\bigcap_{i\in s}U_i]$ of subspaces $U_i$ of
finite-dimensional vector spaces $V$ over finite fields, the field being allowed to change from one
generator to the next; it is also the closed cone generated by the rank functions over finite fields
(\cref{sec:prelim}). The abelian cone is generated by the functions
$s\mapsto\log_2[\Gamma:\bigcap_{i\in s}H_i]$ of subgroups of finite abelian groups, and it contains
the mixed-linear cone. AxelHu works with the closed cone $M_n$ generated by the rank functions over
arbitrary fields, and Dougherty, Freiling and Zeger observe, by the theorem of Rado \cite{Rado1957},
that this cone equals the closed cone generated by rank functions over finite fields
\cite[Section~1]{DFZ2009LinearRank}. Jafari and Khazaei introduced mixed-linear secret sharing
schemes and asked whether every access structure that admits an abelian scheme admits, for each such
scheme, a mixed-linear scheme for the same access structure whose convec is coordinatewise no larger
\cite[Question~8.3]{JafariKhazaei2021}. Khazaei and Nasirzadeh answer the abelian versus mixed-linear
part of this question negatively, with an access structure on sixteen participants
\cite[Corollary~5.4]{KhazaeiNasirzadeh2026}. In the extended version of their work, Jafari and
Khazaei observe that the mixed-linear, abelian and homomorphic entropy regions satisfy
$\tilde\Gamma^{\mathrm{MixL}}_n\subseteq\tilde\Gamma^{\mathrm{Abl}}_n\subseteq\tilde\Gamma^{\mathrm{Hom}}_n$
and state that it remains open whether these inclusions are proper for any $n$
\cite[Section~7.1 and Problem~6.4]{JafariKhazaei2019ePrint}. Mej\'{\i}a and Montoya proved that an
access structure whose abelian capacity is smaller than its linear capacity would show that the
common information method does not produce all linear rank inequalities
\cite[Corollary~48]{MejiaMontoya2022}, and they asked whether abelian random variables can violate a
linear rank inequality \cite[Section~4]{MejiaMontoya2022}. Khazaei restated the question
\cite[equation~(2) and Section~V]{Khazaei2026Separating} and noted, from the five-variable
description of Dougherty, Freiling and Zeger, that the two cones coincide on at most five variables
\cite[Section~I]{Khazaei2026Separating}; his main result separates the abelian cone from the larger
cone of normal subgroups of finite groups on sixteen variables \cite[Theorem~1]{Khazaei2026Separating}.

The strict separation of the mixed-linear and the abelian cones was shown by Mej\'{\i}a and
Montoya with seventeen labelled observations, the cosets of four base subgroups and of thirteen
joins \cite[Section~3.1 and Theorem~1]{MejiaMontoya2026Two}. AxelHu then separated the cones with
eight random variables \cite[Theorem~1]{AxelHu2026RankGap}. For independent uniform elements
$a,b,c$ of $\ZZ/4$ the eight observations are $a$, $b$, $c$, $a+b$, $a+c$, $b+c$, $a+b+c$ and
$(a-b,2c)$, called $\sv A,\dots,\sv G$ and $\sv H$ by him and $\sv A,\dots,\sv G$ and $\sv X$ here,
and their entropy function violates by one bit an integer linear inequality valid over every
division ring. He notes that the first seven observations form the Fano and non-Fano configurations,
and he asks: \enquote{Can one separate the mixed-linear and abelian cones on six or seven variables?}
\cite[Section~8]{AxelHu2026RankGap}. Song and Cao compute the Smith invariants of the $3\times7$
matrix whose columns are the nonzero vectors of $\{0,1\}^3$, the coefficient vectors of the first
seven observations: every set of columns has Smith invariants $1$ except the three columns $110$,
$101$ and $011$, whose invariants are $1$, $1$ and $2$, and they state the decomposition
$S_{\mathrm F}+S_{\mathrm{NF}}$ of the entropy vector of the $\ZZ/4$ seven-point stabilizer state
into Fano and non-Fano parts \cite[Supplementary Notes~7.5 and~8.5]{SongCao2026Arithmetic}.

We study the groups $\Wf\times E$, where $\Wf=(\ZZ/4)^4$ and $E$ is an abelian group with $2E=0$;
a finite such $E$ is isomorphic to $(\ZZ/2)^r$ for some $r$. \Cref{thm:main} shows that no six- or
seven-variable separating example arises from $\Wf\times E$, and that both of its thresholds are
sharp there: six subgroups for a single recoding bijection, and seven subgroups for membership in
the mixed-linear cone.
% Lean: elementary_two (P0006/Charts.lean)
Version~4 of this paper \cite{Li2026SevenVOne} treats the groups $(\ZZ/4)^3\times E$. It contains
the results on these groups \cite[Theorems~1.1, 1.3 and~1.4 and Corollary~1.2]{Li2026SevenVOne},
whose part on seven subgroups is the result \texttt{R0052} of batch \texttt{B0017} and
\cref{prop:three-seven} below, the results on $(\ZZ/p^2)^3\times E$
\cite[Theorem~1.5 and Corollary~6.11]{Li2026SevenVOne}, a second separating functional
\cite[Section~7]{Li2026SevenVOne} and a family of linear rank inequalities with violations on
abelian groups \cite[Section~8]{Li2026SevenVOne}, and it asks whether the function above of at most
seven subgroups of $(\ZZ/4)^4\times E$ lies in the mixed-linear cone
\cite[Section~9, Question~2]{Li2026SevenVOne}. Part (ii) of \cref{thm:main} answers that question
positively.

\subsection{Main results}

The precise definitions are given in \cref{sec:prelim}. For a finite abelian group $\Gamma$,
subgroups $(H_i)_{i\in I}$ of $\Gamma$ and an integer $p\ge2$, the \emph{$p$-profile} of the family
is the function $\Prof_p(H)(s)=\log_p[\Gamma:H_s]$ on the finite sets $s\subseteq I$, where
$H_s=\bigcap_{i\in s}H_i$ and $H_\emptyset=\Gamma$. For a prime $p$, a \emph{$\GF p$-profile} is the
$p$-profile of a family of subspaces of a finite $\GF p$-vector space, and for a prime $q$ a
\emph{$(2,q)$-profile} is a sum $f+g$ of a $\GF2$-profile $f$ and a $\GF q$-profile $g$, either of
which may be zero. The $2$-profile of subgroups is their entropy function in bits, and the
$p$-profile of subspaces of a $\GF p$-vector space is the rank function of their annihilators in the
dual space \eqref{eq:dual}.
% Lean: coset_entropy, dualAnnihilator_finset_inf, exists_rank_of_representable (P0006Four/Cones.lean)
We write $\LinCone_n$ for the closed cone generated by the rank functions
on $\{1,\dots,n\}$, which contains the mixed-linear cone $\FFCone_n$ (\cref{def:lincone,def:cones}),
and $\mathcal R_n$ for the set of finite sums $\sum_ja_jr_j$ with real $a_j\ge0$ and rank functions
$r_j$ on $\{1,\dots,n\}$, the division ring being allowed to change with $j$.

\begin{theorem}[sharp thresholds for $\Wf\times E$]\label{thm:main}
Let $\Wf=(\ZZ/4)^4$ and let $E$ be an abelian group with $2e=0$ for every $e\in E$. Part (iii) holds
for every such $E$, and parts (i), (ii), (iv) and (v) hold whenever $E$ is finite.
\begin{enumerate}[label=(\roman*),ref=\thetheorem(\roman*)]
\item\label[theorem]{cor:primesfour} For every $n\le7$, all subgroups $H_1,\dots,H_n$ of
$\Wf\times E$ and every prime $p\ge7$, the $2$-profile $\Prof_2(H)$ on the subsets of
$\{1,\dots,n\}$ is a $(2,p)$-profile. For $p=7$ there are finite-dimensional vector spaces $V_2$
over $\GF2$ and $V_7$ over $\GF7$ and subspaces $U_i\le V_2$ and $U'_i\le V_7$ with
$\Prof_2(H)(s)=\dim\sum_{i\in s}U_i+\dim\sum_{i\in s}U'_i$ for every $s\subseteq\{1,\dots,n\}$.
\item\label[theorem]{cor:rank} For $n$ and $H$ as in (i), the $2$-profile $\Prof_2(H)$ lies in
$\mathcal R_n$ and in the mixed-linear cone $\FFCone_n$.
\item\label[theorem]{thm:six} For every finite set $I$ with $|I|\le6$ and all subgroups
$(H_i)_{i\in I}$ of $\Wf\times E$ there are a $\GF2$-vector space structure on the abelian group
$(\GF2^4\times\GF2^4)\times E$, a bijection $f\colon\Wf\times E\to(\GF2^4\times\GF2^4)\times E$ and
subspaces $U_i$ of $(\GF2^4\times\GF2^4)\times E$ such that $f(x)\in U_i$ if and only if $x\in H_i$,
for every $i\in I$ and every $x\in\Wf\times E$.
\item\label[theorem]{cor:eightmin} For $i\in N=\{\sv A,\dots,\sv G,\sv X\}$ let $\widetilde K_i$ be
the subgroup of the elements $((a,b,c,d),e)$ of $\Wf\times E$ with $a=0$, $b=0$, $c=0$, $a+b=0$,
$a+c=0$, $b+c=0$, $a+b+c=0$, and $a-b=2c=0$, respectively. Then $\Prof_2(\widetilde K)$ lies
neither in $\LinCone_8$ nor in $\FFCone_8$. Thus eight is the least number of subgroups of
$\Wf\times E$ whose $2$-profile can lie outside either of the two cones.
\item Let $h$ be the $2$-profile of the seven subgroups $(\widetilde K_i)_{i\in\{\sv A,\dots,\sv G\}}$.
Then $h$ is a $(2,7)$-profile and not a $\GF2$-profile. It is not a rank function, and it is not
the $2$-profile of subspaces of a finite-dimensional vector space over a finite field. There are no
$\GF2$-vector space structure, bijection $f$ and subspaces $U_i$ as in (iii) for these seven
subgroups, so six is the largest number of subgroups for which (iii) holds.
\end{enumerate}
\end{theorem}
% Lean: R0355 (B0145/Verify.lean), Statements.FourFactorThresholds, Statements.GF2Linearizable4, Statements.Cube4, Statements.Bits4 (B0145/Statements/Main.lean), FourFactors.fourFactorThresholds (B0145/FourFactors/Main.lean), FourFactors.appendEquiv, FourFactors.eight_not_mem_closedCone (B0145/FourFactors/Eight.lean), thm_four, thm_main_i, thm_main_ii, thm_six, cor_rank4, kernels4_separated, eight_minimum4, seven_sharp4 (P0006Four/Theorems.lean), cor_primes4, seven_mixedAt, prime_models, int_models (P0006Four/Primes.lean), mixed_iff, mixed_cone, exists_rank_of_representable, exists_smul_of_representable, rankCone, closedConeOn, IsFiniteFieldProfileOn, IsRankFunctionOn, finiteField_cone_subset_rank_cone (P0006Four/Cones.lean), kernels4, logIndex_kernels4, seven_not_rank4, seven_not_binary4, seven_not_finiteField4, six_sharp4 (P0006Four/Kernels.lean)

For $n=0$ the profile in (i) and (ii) is the zero function, and these parts hold trivially. The first
sentence of part (i) with $p=7$ holds also for every finite index set $I$ with $|I|\le7$ in place of $\{1,\dots,n\}$. No
bijection $f$ as in (iii) is additive, since every element of $(\GF2^4\times\GF2^4)\times E$ has
order at most $2$ and $\Wf$ has elements of order $4$.
% Lean: thm_main_i, mixed_of_card, recoding_not_hom4 (P0006Four/Theorems.lean), mixed_iff (P0006Four/Cones.lean), FourFactors.logIndex_empty, FourFactors.representable_zero (B0145/FourFactors/Representable.lean)

For the groups $(\ZZ/4)^3\times E$ the field $\GF7$ can be replaced by $\GF q$ for every odd prime
$q$.

\begin{theorem}[every odd prime field]\label{thm:oddprimes}
Let $q$ be an odd prime, let $W=(\ZZ/4)^3$ and let $E$ be a finite abelian group with $2e=0$ for
every $e\in E$. For every $n\le7$ and all subgroups $H_1,\dots,H_n$ of $W\times E$, the $2$-profile
$\Prof_2(H)$ on the subsets of $\{1,\dots,n\}$ is a $(2,q)$-profile.
\end{theorem}
% Lean: R0112 (B0051/Verify.lean), Statements.OddPrimeSevenSubgroups, Statements.IsMixedRepresentableOver (B0051/Statements/Main.lean), odd_prime_seven_subgroups, at_most_seven_over, mixed_of_planeImages, rank_split, mixed_pull_over (B0051/Main.lean), thm_oddprimes, cor_oddprimes, mixedOver_iff, representable_add, zero_representable, cor_oddprimes_rank, exists_rank_of_representable, logIndex_prime_eq, inf_toAddSubgroup, dualAnnihilator_finset_inf (P0006Fields/Theorems.lean)

For $q=7$ this is \cref{prop:three-seven}, the three-factor form of \cref{thm:main}(i). By
\eqref{eq:dual} the profile $\Prof_2(H)$ in \cref{thm:oddprimes} is the sum of a rank function over
$\GF2$ and a rank function over $\GF q$, and the second summand cannot be dropped
(\cref{prop:seven-mixed}). The proof is given in \cref{sec:oddfields}.
% Lean: thm_oddprimes, cor_oddprimes_rank (P0006Fields/Theorems.lean), prop_seven_mixed_prod (P0006/SevenMixed.lean)

For odd primes $p$ the group $(\ZZ/p^2)^3$ takes the place of $W$, and seven subgroups can be
recoded at once.

\begin{theorem}[one bijection for seven subgroups when $p$ is odd]\label{thm:oddseven}
Let $p$ be an odd prime, let $I$ be a finite set with $|I|\le7$, let $E$ be an abelian group, not
necessarily finite, with $pe=0$ for every $e\in E$, and let $(H_i)_{i\in I}$ be subgroups of
$(\ZZ/p^2)^3\times E$. Then the following hold.
\begin{enumerate}[label=(\roman*),ref=\thetheorem(\roman*)]
\item There are a $\GF p$-vector space structure on $(\GF p^3\times\GF p^3)\times E$, a bijection
$f\colon(\ZZ/p^2)^3\times E\to(\GF p^3\times\GF p^3)\times E$ and subspaces $U_i$ of
$(\GF p^3\times\GF p^3)\times E$ with $f(H_i)=U_i$ for every $i\in I$.
\item If $E$ is finite, then $\Prof_p(H)$ is a $\GF p$-profile and $\Prof_2(H)=(\log_2p)\Prof_p(H)$.
Moreover $\Prof_2(H)$ lies in the mixed-linear cone $\FFCone_I$, and there are a
finite-dimensional $\GF p$-vector space $V$ and subspaces $(V_i)_{i\in I}$ of $V$ with
$\Prof_p(H)(s)=\dim\sum_{i\in s}V_i$ for every $s\subseteq I$.
\end{enumerate}
\end{theorem}
% Lean: R0113 (B0052/Verify.lean), Statements.SevenSubgroupLinearization, Statements.Linearizable, Statements.logIndex, Statements.IsRepresentable (B0052/Statements/Main.lean), sevenSubgroupLinearization, linearizable, isRepresentable_of_linearizable, logIndex_two (B0052/Main.lean), thm_oddseven, logIndex_eq_profile, isRepresentable_eq_isProfile, oddseven_space, oddseven_in_mixed, oddseven_rank (P0006/OddPrimes.lean), exists_smul_of_isProfile, exists_rank_of_isProfile (P0006/Cones.lean)

For $p=2$ part (i) fails: with $(\ZZ/2^2)^3$ identified with $W$ coordinatewise, the seven subgroups
$(K_i\times E)_i$ of \cref{prop:seven-mixed} admit no such bijection whenever $E$ is finite, while
\cref{prop:three-six} gives one for at most six subgroups of $W\times E$.
% Lean: cubeEquiv, not_linearizable_two (P0006/OddPrimes.lean), six_sharp (P0006/SevenMixed.lean)

Our proof of part (iv) of \cref{thm:main} uses the functional $T$ of \cref{def:T}: the
inequality $T\le0$ holds on $\LinCone_8$, and $T$ takes the value $1$ on the profile of the eight
subgroups (\cref{thm:escape}).
% Lean: thm_escape (P0006/Theorems.lean), kernels4_separated (P0006Four/Theorems.lean)

\subsection{The proof}

\paragraph{Three factors.}
Reduction modulo $2$ maps $W\times E$ onto $\Wb=(\ZZ/2)^3$, and the image $\Sh(H)$ of a subgroup
$H$, its shadow, is a subspace of $\Wb$. An element of $\ZZ/4$ has a low and a high binary digit,
and addition carries the product of the low digits into the high digit. For each plane $P_\nu$ of
$\Wb$ we correct the high digit by a function of the low digits and obtain a bijection $\kappa_\nu$
of $W\times E$ onto $\Wb\times\Wb\times E$, the chart of $P_\nu$. The carry term leaves the span of
its two arguments exactly when these span $P_\nu$ (\cref{lem:defect}), so every subgroup whose shadow
is not $P_\nu$ is mapped onto a subgroup. With at most six subgroups some plane is the shadow of
none of them, and its chart proves \cref{prop:three-six}. Mej\'{\i}a and Montoya give a criterion of
this kind for a single correcting function on a class-two $2$-group
\cite[Section~3.2, Proposition~2]{MejiaMontoya2026Two}, and Thomas, Markin and Oggier used a
subgroup-preserving bijection built from binary digits to represent dihedral $2$-groups by
elementary abelian $2$-groups \cite[Proposition~11]{ThomasMarkinOggier2012}. With seven subgroups
whose shadows are the seven planes we index them by the normals, the points of the Fano plane. If
for some pair the shadow of the intersection of the two subgroups misses the common nonzero element of
their planes, a chart modified by a shift shows that the profile is a $\GF2$-profile (\cref{prop:vacant}). Otherwise the order of the shadow of $H_s$ is determined by $s$ and by
the set of lines whose subgroups have a nonzero common shadow. Whenever the retained configuration
has a model over a field of order $q$, the profile splits into the binary profile of the kernel
subgroups and the $q$-profile of the seven planes in that model (\cref{prop:split}). We construct
suitable models over the fields of orders two and seven (\cref{prop:models}): integer vectors whose
determinants vanish exactly on the retained lines and are otherwise products of the primes $2$, $3$
and $5$ up to sign. \Cref{sec:oddfields} replaces $\GF7$ by $\GF q$ for odd $q$, with a six-line model
(\cref{lem:sixline}) and, when two or more lines are removed, a retraction of the kernel that splits
off a rank function realised over $\GF2$ or $\GF q$ in dimension six (\cref{prop:ranksix}).

\paragraph{Four factors.}
For $\Wf\times E$ the reduction modulo $2$ maps onto $V=\GF2^4$, and every shadow of order $4$ or
$8$ is one of fifty subspaces $P[j]$ of $V$ (\cref{lem:fiftyplanes}). A chart is now given by a map
$\alpha\colon V\to V$ with $\alpha(0)=0$ that corrects the high digits, and it maps every subgroup
whose shadow is compatible with $\alpha$ onto a subgroup (\cref{lem:fourchart}); a change of
coordinates of $V$ lifts to an automorphism of $\Wf\times E$ (\cref{lem:fourlift}). A finite
certificate shows that, after such a change, every set of at most six of the fifty indices has one
common chart, which gives \cref{thm:main}(iii), and every set of seven has one, or after a further
change has every shadow in the hyperplane $P[7]$ or containing $e_4$, or is one of two sets $F$ and
$D$ of seven indices (\cref{prop:fourcover}). In the hyperplane case the fourth cyclic factor splits
off and \cref{prop:three-seven} applies (\cref{prop:splitlast}). For $D$ the character dual family
lies in a group whose doubled group has order at most $8$, which is an image of $W\times E'$ with
$2E'=0$, and the profile returns from the dual (\cref{lem:dualfamily,prop:hyperplanes}). For $F$ the
family lies in $W\times\ZZ/4\times E$ and satisfies a digit condition (\cref{lem:fanocoords}). The
tail $\ZZ/4\times E$ of the reduction is not elementary abelian, so the three-factor analysis is
repeated with one more binary coordinate, a correction at the vacant pairs and a lifted model over
$\GF2$ or $\GF7$ (\cref{prop:fanomixed}). \Cref{thm:main}(iv) uses the
eight subgroups of \cref{sec:eight} with the fourth cyclic factor adjoined in full.

\paragraph{Odd $p$.}
For an odd prime $p$ and $E'$ with $pE'=0$, a map $\eta$ from $\GF p^3$ to $(\ZZ/p^2)^3$ with
$\eta(0)=0$ that reduces to the identity gives a bijection $\Phi_\eta$ of
$(\GF p^3\times\GF p^3)\times E'$ onto $(\ZZ/p^2)^3\times E'$ (\cref{def:splitmap}), and
$\Phi_\eta^{-1}(H)$ is a subgroup as soon as $(\eta(u)+\eta(v)-\eta(u+v),0)$ lies in $H$ for $u,v$
in the residue image of $H$ (\cref{lem:cocycle}). This holds for every $\eta$ when the residue image
is $\GF p^3$; when it lies in a line with normalised representative $r$, for a section of the form
$\eta(cr)=\operatorname{lift}(c)y(r)$, where $y(r)$ reduces to $r$; and for an $\eta$ adapted to a
lift of the normal when it is a plane. The normals of at most seven planes are lifted together by
removing at each step a point on at most two lines that carry at least three of the points
(\cref{lem:lift,lem:richpoint}). Such a point exists because the diagonal points of a complete
quadrangle are not collinear when $2\ne0$ (the quadrangle identity in the proof of
\cref{lem:richpoint}), and this is where $p$ is odd.

The results of this paper are formalised in Lean~4 with Mathlib.
\Cref{prop:three-six,prop:three-seven,thm:escape}, together with the lemmas behind them, form batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0017}{\texttt{B0017}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{cada2849}}, where
\cref{thm:escape,prop:three-seven} are the results \texttt{R0049} and \texttt{R0052}.
\Cref{thm:oddprimes}, together with the lemmas of \cref{sec:oddfields}, forms batch
\href{https://github.com/clareLab/math/tree/\revC/batches/B0051}{\texttt{B0051}} of the same
repository, at commit \href{https://github.com/clareLab/math/tree/\revC}{\texttt{94aa5418}}, where it
is the result \texttt{R0112}, and \cref{thm:oddseven} without the last sentence of its part (ii),
together with the lemmas of
\cref{sec:oddp}, forms batch
\href{https://github.com/clareLab/math/tree/\revD/batches/B0052}{\texttt{B0052}}, at commit
\href{https://github.com/clareLab/math/tree/\revD}{\texttt{dc5be9df}}, where it is the result
\texttt{R0113}. The first sentence of part (i) for $p=7$, part (iii) and the existence of eight
subgroups in part (iv) of \cref{thm:main}, together with the lemmas of \cref{sec:fourcharts,sec:fourdual,sec:fourfano}, are
proved in batch
\href{https://github.com/clareLab/math/tree/\revE/batches/B0145}{\texttt{B0145}} of the same
repository, at commit \href{https://github.com/clareLab/math/tree/\revE}{\texttt{cbc3b86c}}, where
they form the result \texttt{R0355}, whose statement is \texttt{Statements.FourFactorThresholds}.
The Lake project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0006/lean}{\texttt{papers/P0006/lean}} of
the repository of this paper \cite{li2026math} restates the theorems of the batches \texttt{B0017}
and \texttt{B0052} and proves further statements, among them \cref{prop:seven-mixed} and the last sentence of
\cref{thm:oddseven}(ii). The Lake project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0006/lean-fields}{\texttt{papers/P0006/lean-fields}}
restates \cref{thm:oddprimes} from batch \texttt{B0051} and proves the sum forms stated after it.
The Lake project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0006/lean-four}{\texttt{papers/P0006/lean-four}}
restates the first sentence of part (i) for $p=7$ and part (iii) of \cref{thm:main} from batch
\texttt{B0145} and proves the rest of part (i), its parts (ii), (iv) and (v), and, among others,
\cref{lem:patterns,cor:sixshadows,cor:quotients}. \Cref{app:lean} lists the
declarations of each numbered statement.

\section{Profiles, recoding and duality}\label{sec:prelim}

For an integer $p\ge2$ and a real $a>0$ we write $\log_pa=\ln a/\ln p$. We set $\log_1a=0$ for
$a>0$; the convention applies to every statement that allows $p=1$. For a finite set $N$ we
identify functions on the power set $2^N$ with vectors of $\RR^{2^N}$, which carries its Euclidean
topology. For a set $\mathcal G\subseteq\RR^{2^N}$, the \emph{closed cone generated by $\mathcal G$}
is the closure of the set of finite sums $\sum_ja_jg_j$ with real $a_j\ge0$ and $g_j\in\mathcal G$,
the empty sum included. A linear functional $f$ on $\RR^{2^N}$ is continuous, so $f\le0$ on the
closed cone generated by $\mathcal G$ as soon as $f\le0$ on $\mathcal G$.

\subsection{Rank functions and cones}

\begin{definition}[conditional and mutual terms]\label{def:terms}
For a function $h$ on $2^N$ and sets $U,U'\subseteq N$ we write $UU'=U\cup U'$,
\[
\hc{U}{U'}=h(UU')-h(U')\qquad\text{and}\qquad\Ih{U}{U'}=h(U)+h(U')-h(UU'),
\]
and singletons are written without braces.
\end{definition}
% Lean: Statements.score (B0017/Statements/Basic.lean)

\begin{definition}[linear rank functions]\label{def:lincone}
Let $N$ be a finite set. A \emph{linear rank function} on $N$ is a function $r$ on $2^N$ of the form
$r(s)=\dim_K\sum_{i\in s}V_i$, where $K$ is a division ring, $V$ is a finite-dimensional vector space
over $K$ and $(V_i)_{i\in N}$ are subspaces of $V$. We write $\LinCone_N$ for the closed cone
generated by all linear rank functions on $N$, the division ring being allowed to differ from one
generator to the next. For $N=\{1,\dots,n\}$ we write $\LinCone_n$. Relabelling coordinates
identifies the cones $\LinCone_N$ for all $N$ with $|N|=8$, and we write $\LinCone_8$ for any of them.
\end{definition}
% Lean: Statements.IsRankFunction, Statements.closedCone (B0017/Statements/Basic.lean), IsRankFunctionOn, closedConeOn, cone_nonpos, closedConeOn_relabel, cones_relabel (P0006/Cones.lean)

\subsection{Profiles}

\begin{definition}[profiles]\label{def:profile}
Let $\Gamma$ be a finite abelian group, $I$ a set, $(H_i)_{i\in I}$ subgroups of $\Gamma$ and
$p\ge1$ an integer. For a finite set $s\subseteq I$ put $H_s=\bigcap_{i\in s}H_i$, with
$H_\emptyset=\Gamma$. The \emph{$p$-profile} of the family is the function
\[
\Prof_p(H)(s)=\log_p[\Gamma:H_s]=\log_p|\Gamma|-\log_p|H_s|
\]
on the finite subsets of $I$. A function $h$ on the finite subsets of $I$ is a
\emph{$\ZZ/p$-profile} if there are a finite $\ZZ/p$-module $M$ and submodules $(U_i)_{i\in I}$ of
$M$ with $h=\Prof_p(U)$. For a prime $p$ we say \emph{$\GF p$-profile}, and then $M$ is a finite
$\GF p$-vector space and the $U_i$ are subspaces. For a prime $q$, a function $h$ is a
\emph{$(2,q)$-profile} if $h=f+g$ with $f$ a $\GF2$-profile and $g$ a $\GF q$-profile, either of
which may be zero.
\end{definition}
% Lean: Statements.profile, Statements.IsProfile, Statements.IsMixedProfile (B0017/Statements/Basic.lean), mixed_iff, isProfile_add, zero_isProfile, zmod_four_profile, coset_entropy (P0006/Cones.lean), Statements.IsMixedRepresentableOver (B0051/Statements/Main.lean), logIndex_eq_profile, isRepresentable_eq_isProfile (P0006/OddPrimes.lean), mixedOver_iff (P0006Fields/Theorems.lean)

The zero function is a $\ZZ/p$-profile, with $M=0$, and the sum of two $\ZZ/p$-profiles is a
$\ZZ/p$-profile, given by the products $U_i\times U'_i$. Hence $h$ is a $(2,q)$-profile if and only
if $h$ is a $\GF2$-profile, or $h=f+g$ with $f$ a $\GF2$-profile and $g$ a $\GF2$-profile or a
$\GF q$-profile.

For $q=4$ a $\ZZ/q$-profile, which comes from a module over the ring $\ZZ/q$, can differ from the
$q$-profile of subspaces of a vector space over the field with $q$ elements. The subgroup $2\ZZ/4$ of
$\ZZ/4$ gives a $\ZZ/4$-profile with value $1/2$, while the $4$-profile of subspaces of a
finite-dimensional vector space over the field with $4$ elements takes integer values. Only primes
occur in the $\GF p$-profiles of this paper, and \cref{prop:split}, which allows any finite field, is
applied with prime fields only.

Let $\Gamma$ be a finite abelian group, let $g$ be a uniform random element of $\Gamma$ and let $X_i$
be the coset $g+H_i$. The joint distribution of $(X_i)_{i\in s}$ is uniform on the cosets of $H_s$,
so the entropy in bits of $(X_i)_{i\in s}$ is $\Prof_2(H)(s)$. Chan and Yeung call these functions
group-characterisable \cite{ChanYeung2002}.

\begin{lemma}[membership patterns]\label{lem:patterns}
\begin{enumerate}[label=(\alph*)]
\item Let $X$, $Y$ and $I$ be finite sets and let $(H_i)_{i\in I}$ and $(U_i)_{i\in I}$ be subsets
of $X$ and of $Y$ with $|H_s|=|U_s|$ for every $s\subseteq I$, where $H_s=\bigcap_{i\in s}H_i$,
$U_s=\bigcap_{i\in s}U_i$, $H_\emptyset=X$ and $U_\emptyset=Y$. Then there is a bijection
$f\colon X\to Y$ with $f(H_i)=U_i$ for every $i\in I$.
\item Let $\Gamma$ be a finite abelian group whose order is a power of $2$, $I$ a finite set and
$(H_i)_{i\in I}$ subgroups of $\Gamma$ such that $\Prof_2(H)$ is a $\GF2$-profile. Then there are a
$\GF2$-vector space $M$ with $|M|=|\Gamma|$, a bijection $f\colon\Gamma\to M$ and subspaces $U_i$ of
$M$ such that $f(x)\in U_i$ if and only if $x\in H_i$, for every $i\in I$ and every $x\in\Gamma$.
\end{enumerate}
\end{lemma}
% Lean: exists_equiv_of_inter_card, recoding_of_representable (P0006Four/Patterns.lean)

\begin{proof}
(a) For $t\subseteq I$ let $X_t$ and $Y_t$ be the sets of $x\in X$, resp.\ $y\in Y$, that lie in
$H_i$, resp.\ $U_i$, exactly for $i\in t$. By inclusion and exclusion $|X_t|=|Y_t|$, and bijections
$X_t\to Y_t$ for all $t$ together give $f$. (b) Let $\Prof_2(H)=\Prof_2(U')$ for subspaces $U'_i$ of a finite $\GF2$-vector space $M'$. As
$[\Gamma:H_I]=[M':U'_I]$ and $|H_I|$ is a power of $2$, the space $M=M'/U'_I\times\GF2^k$ with
$2^k=|H_I|$ and the subspaces $U_i=U'_i/U'_I\times\GF2^k$ have the same $2$-profile and $|M|=|\Gamma|$.
Then $|H_s|=|\Gamma|\,2^{-\Prof_2(H)(s)}=|U_s|$ for every $s\subseteq I$, and (a) applies.
\end{proof}

Let $K$ be a finite field with $q$ elements, $M$ a finite-dimensional vector space over $K$ and
$(U_i)_{i\in I}$ subspaces, and let $U_i^0\le M^\ast$ be their annihilators in the dual space. For a
finite set $s$, the annihilator of $\bigcap_{i\in s}U_i$ is $\sum_{i\in s}U_i^0$, and the dimension
of a subspace plus that of its annihilator is $\dim M$. Since $\log_q|U|=\dim_KU$ and
$\log_2|U|=(\log_2q)\dim_KU$ for a subspace $U$, this gives
\begin{equation}\label{eq:dual}
\Prof_q(U)(s)=\dim_K\sum_{i\in s}U_i^0\qquad\text{and}\qquad
\Prof_2(U)(s)=(\log_2q)\dim_K\sum_{i\in s}U_i^0 .
\end{equation}
For every integer $p\ge2$ and every family $H$ of subgroups we have $\Prof_p(H)=\Prof_2(H)/\log_2p$.
For a prime $p$, the $p$-profile of subspaces of a $\GF p$-vector space is therefore the rank
function of their annihilators, $\Prof_p(U)(s)=\dim\sum_{i\in s}U_i^0$, so every $\GF p$-profile is
a linear rank function over $\GF p$.

\begin{definition}[finite-field and abelian cones]\label{def:cones}
Let $N$ be a finite set. We write $\FFCone_N$ for the closed cone generated by the functions
$\Prof_2(U)$, where $(U_i)_{i\in N}$ are subspaces of a finite-dimensional vector space over a
finite field, regarded as subgroups of its additive group, and $\AbCone_N$ for the closed cone
generated by the functions $\Prof_2(H)$, where $(H_i)_{i\in N}$ are subgroups of a finite abelian
group. For $N=\{1,\dots,n\}$ we write $\FFCone_n$ and $\AbCone_n$. Relabelling coordinates
identifies the cones $\FFCone_N$, and likewise the cones $\AbCone_N$, for all $N$ with $|N|=8$, and we
write $\FFCone_8$ and $\AbCone_8$ for any of them.
\end{definition}
% Lean: Statements.IsFiniteFieldProfile, Statements.IsAbelianProfile (B0017/Statements/Basic.lean), closedConeOn, IsFiniteFieldProfileOn, IsAbelianProfileOn, dualAnnihilator_finset_inf, profile_two_eq, profile_card_eq, profile_prime_eq, profile_eq_smul_profile_two, exists_rank_of_isProfile, rank_finiteField, rank_coset_entropy, IsFiniteFieldRankOn, finiteField_cone_eq_rank, finiteField_cone_subset_rank_cone, finiteField_cone_subset_abelian_cone, cones_relabel (P0006/Cones.lean)

The cone $\FFCone_N$ is the mixed-linear cone of the introduction, and $\AbCone_N$ is the abelian
cone, on the variables indexed by $N$. By \eqref{eq:dual}, every generator $\Prof_2(U)$ of
$\FFCone_n$ is $\log_2q$ times the linear rank function of the annihilators $U_i^0$, so
$\FFCone_n\subseteq\LinCone_n$. Conversely, for subspaces $(V_i)_{i\in\{1,\dots,n\}}$ of a
finite-dimensional vector space $V$ over a finite field, the rank function
$s\mapsto\dim\sum_{i\in s}V_i$ is a positive multiple of a generator of $\FFCone_n$, by
\eqref{eq:dual} applied to the annihilators $V_i^0\le V^\ast$. Hence $\FFCone_n$, and likewise
$\FFCone_N$ for every finite set $N$, is also the closed cone generated by the rank functions
$s\mapsto\dim_K\sum_{i\in s}V_i$ of subspaces of finite-dimensional vector spaces over finite
fields $K$.

\subsection{Duality}

Jafari and Khazaei construct the dual of an abelian secret sharing scheme from the kernel of the sum
map and its characters \cite[Proposition~8.2]{JafariKhazaei2019ePrint}, and Swartz, Wentworth-Nice
and Xue express the dual of the polymatroid of a subgroup of a product of finite groups through its
representations and show that the polymatroids of subgroups of products of a finite group are
closed under duality exactly when the group is abelian
\cite[Proposition~9.20 and Theorem~9.22]{SwartzWentworthNiceXue2024}. We use the character dual to
bound the order of the doubled dual group and to reduce the row $D$ of \cref{prop:fourcover} to
three factors (\cref{prop:hyperplanes}).

For a finite abelian group $A$ let $\widehat A$ be the group of characters of $A$, the homomorphisms
$\psi\colon A\to\mathbb{C}^\times$, with the pointwise product written as addition, and for a subgroup
$B\le A$ let $B^\perp=\{\psi\in\widehat A:\psi(b)=1\text{ for every }b\in B\}$, a subgroup of $\widehat A$.

\begin{lemma}[dual family]\label{lem:dualfamily}
\begin{enumerate}[label=(\alph*)]
\item Let $A$ be a finite abelian group and $B,C\le A$. Then $|B^\perp|\cdot|B|=|A|$ and
$(B+C)^\perp=B^\perp\cap C^\perp$. Moreover $|B+C|\cdot|B\cap C|=|B|\cdot|C|$.
\item Let $X$ be a finite abelian group, $N$ a finite set and $(H_i)_{i\in N}$ subgroups of $X$.
Put $Q=\prod_{i\in N}X/H_i$, let $d\colon X\to Q$ be the homomorphism with components the quotient
maps, $R=d(X)$, and $Q_s=\{q\in Q:q_i=0\text{ for }i\notin s\}$ for $s\subseteq N$. Let
$X'=R^\perp\le\widehat Q$ and $H'_i=X'\cap Q_{\{i\}}^\perp$ for $i\in N$. Then
$|H'_s|=|(R+Q_s)^\perp|$ for every $s\subseteq N$, where $H'_s=\bigcap_{i\in s}H'_i$ in $X'$.
\item For a finite set $N$ and a function $h$ on $2^N$ let
\[
h^\ast(s)=\sum_{i\in s}h(\{i\})+h(N\setminus s)-h(N)\qquad(s\subseteq N).
\]
In the situation of (b), $\Prof_p(H')=\Prof_p(H)^\ast$ for every integer $p\ge1$.
\item Let $N$ be a finite set and $p\ge1$ an integer. If $h$ is a $\ZZ/p$-profile on the subsets of
$N$, then so is $h^\ast$.
\item Let $N$ be a finite set. For $i\in N$ let $\delta_i$ be the function on $2^N$ with
$\delta_i(s)=1$ if $i\in s$ and $\delta_i(s)=0$ otherwise, and for a function $g$ on $2^N$ put
$\Delta_i(g)=g(N)-g(N\setminus\{i\})$. If $h,f,g$ are functions on $2^N$ with $h(\emptyset)=0$ and
$h^\ast=f+g$, then
\[
h=\sum_{i\in N}\Delta_i(h)\,\delta_i+f^\ast+g^\ast .
\]
\item For a finite set $N$ and natural numbers $(e_i)_{i\in N}$, the function
$s\mapsto\sum_{i\in s}e_i$ is a $\GF2$-profile.
\item Let $\Gamma$ be a finite abelian group whose order is a power of $2$ and $A\le B\le\Gamma$.
Then $\log_2[B:A]$ is a natural number. If $E$ is a finite abelian group with $2e=0$ for every
$e\in E$, then $|(\ZZ/4)^4\times E|$ is a power of $2$, and for every finite set $N$ and all
subgroups $(H_i)_{i\in N}$ of $(\ZZ/4)^4\times E$ every $\Delta_i(\Prof_2(H))$, $i\in N$, is a
natural number.
\item Let $E$ be a finite abelian group and, in the situation of (b), let $X=(\ZZ/4)^4\times E$ and
$N=\{1,\dots,7\}$. Then $|2X'|\cdot|R|=|R+2Q|$.
\end{enumerate}
\end{lemma}
% Lean: FourFactors.annihilator, FourFactors.annihilatorEquiv, FourFactors.card_addChar, FourFactors.card_annihilator, FourFactors.annihilator_sup, FourFactors.diagonal, FourFactors.supported, FourFactors.dualAmbient, FourFactors.dualFamily, FourFactors.dualFunction, FourFactors.mem_inf_dualFamily, FourFactors.card_inf_dualFamily, FourFactors.card_diagonal, FourFactors.sumMap, FourFactors.card_ker_sumMap, FourFactors.card_supported, FourFactors.card_sup, FourFactors.logIndex_dualFamily, FourFactors.card_range_mul (B0145/FourFactors/Dual.lean), FourFactors.exponent_addChar, FourFactors.representable_dual, FourFactors.dual_inversion, FourFactors.representable_indicator, FourFactors.representable_linear, FourFactors.representable_add, FourFactors.representable_zero (B0145/FourFactors/Representable.lean), FourFactors.card_power_of_two, FourFactors.index_natural, FourFactors.linear_term_natural, FourFactors.card_sup_mul_inf, FourFactors.dual_two_card (B0145/FourFactors/TypeThree.lean), atomOn, dropOn (P0006/Balancing.lean)

\begin{proof}
(a) A character trivial on $B$ is the same as a character of $A/B$, and a finite abelian group has
as many characters as elements. So $|B^\perp|=|A/B|$. A character trivial on $B$ and on $C$ is
trivial on every $b+c$, and conversely. The addition map $B\times C\to B+C$ is onto with kernel
$\{(b,-b):b\in B\cap C\}$, so $|B+C|\cdot|B\cap C|=|B|\cdot|C|$.

(b) Every $q\in Q_s$ is the sum of the elements of $Q_{\{i\}}$, $i\in s$, that agree with $q$ in the
coordinate $i$, and a character takes a sum to the product of its values. Hence $\psi\in X'$ lies
in $H'_s$ if and only if $\psi\in Q_s^\perp$, and $H'_s=R^\perp\cap Q_s^\perp=(R+Q_s)^\perp$ by (a).

(c) The kernel of $d$ is $H_N$, so $|R|\cdot|H_N|=|X|$. The homomorphism $X\times Q_s\to Q$,
$(x,q)\mapsto d(x)+q$, has image $R+Q_s$. Its kernel consists of the pairs $(x,-d(x))$ with
$d(x)\in Q_s$, that is, with $x\in H_{N\setminus s}$. As $|Q_s|=\prod_{i\in s}[X:H_i]$, we obtain
$|R+Q_s|\cdot|H_{N\setminus s}|=|X|\prod_{i\in s}[X:H_i]$. By (a) and (b),
\[
[X':H'_s]=\frac{|Q|/|R|}{|Q|/|R+Q_s|}=\frac{|R+Q_s|}{|R|}
=\frac{|H_N|}{|H_{N\setminus s}|}\prod_{i\in s}[X:H_i].
\]
Let $h=\Prof_p(H)$. Taking $\log_p$, and using $\log_p[X:H_i]=h(\{i\})$ and
$\log_p|H_N|-\log_p|H_{N\setminus s}|=h(N\setminus s)-h(N)$, gives $\Prof_p(H')(s)=h^\ast(s)$. For
$p=1$ both sides vanish.

(d) Let $h=\Prof_p(U)$ for submodules $(U_i)_{i\in N}$ of a finite $\ZZ/p$-module $M$. By (c), with
$X=M$, we have $h^\ast=\Prof_p(U')$ for the dual family $U'$ in $X'\le\widehat Q$, $Q=\prod_iM/U_i$.
Since $pQ=0$, every $\psi\in\widehat Q$ satisfies $(p\psi)(q)=\psi(pq)=1$, so $pX'=0$. A finite
abelian group killed by $p$ is a $\ZZ/p$-module whose subgroups are submodules, so $h^\ast$ is a
$\ZZ/p$-profile.

(e) Write $\Delta_i=\Delta_i(h)$. From the definition, $h^\ast(\{i\})=h(\{i\})-\Delta_i$,
$h^\ast(N\setminus s)=\sum_{i\notin s}h(\{i\})+h(s)-h(N)$ and, as $h(\emptyset)=0$,
$h^\ast(N)=\sum_{i\in N}h(\{i\})-h(N)$. The operation $^\ast$ is linear, so
\[
f^\ast(s)+g^\ast(s)=(h^\ast)^\ast(s)=\sum_{i\in s}h^\ast(\{i\})+h^\ast(N\setminus s)-h^\ast(N)=h(s)-\sum_{i\in s}\Delta_i,
\]
and $\sum_{i\in s}\Delta_i=\sum_{i\in N}\Delta_i\delta_i(s)$.

(f) For one index $i$ and $e\in\NN$, the subspaces $U_i=0$ and $U_j=\GF2^e$ for $j\neq i$ of $\GF2^e$
have the profile $e\,\delta_i$. Sums of $\GF2$-profiles are $\GF2$-profiles, and the zero function
is one.

(g) The orders of $A$ and $B$ divide $|\Gamma|$ and $|A|$ divides $|B|$, so $|B|/|A|$ is a power of
$2$. The group $E$ is a $\GF2$-vector space, so $|(\ZZ/4)^4\times E|=2^{8+\dim E}$. Finally
$\Delta_i(\Prof_2(H))=\log_2|H_{N\setminus\{i\}}|-\log_2|H_N|=\log_2[H_{N\setminus\{i\}}:H_N]$.

(h) Put $T=2Q$. Doubling $\psi\mapsto2\psi$ on $X'$ has kernel
$\{\psi\in X':\psi(2q)=1\text{ for every }q\}=X'\cap T^\perp=(R+T)^\perp$, by (a). Hence
$|2X'|\cdot|(R+T)^\perp|=|X'|$, and with $|X'|\cdot|R|=|Q|$ and $|(R+T)^\perp|\cdot|R+T|=|Q|$ we
obtain $|2X'|\cdot|R|=|R+T|$.
\end{proof}

\section{Three-factor charts and the Fano reduction}\label{sec:charts}

Throughout the rest of the paper $W=(\ZZ/4)^3$. In this section, except in \cref{sec:oddfields},
$E$ is an abelian group with $2e=0$ for every $e\in E$. In
\cref{sec:fourcharts,sec:fourdual,sec:fourfano,sec:four} the symbols of \cref{def:coords} are used
with $n=4$, and $W$ keeps its meaning.

\subsection{Digits and charts}

\begin{definition}[coordinates and charts]\label{def:coords}
Let $n\in\{3,4\}$, $W_n=(\ZZ/4)^n$ and $\Wb_n=\GF2^n$, and write $W=W_3$, $\Wb=\Wb_3$, $\Wf=W_4$ and
$V=\Wb_4$. Let $E$ be an abelian group. We write $u\in\Wb_n$ as $(u_1,\dots,u_n)$, let
$e_1,\dots,e_n$ be the standard basis, and identify $u$ with the integer
$c(u)=u_1+2u_2+\dots+2^{n-1}u_n$, so that addition in $\Wb_n$ is the bitwise exclusive or, written
$+$. The coordinatewise product $u\ast v$ is the bitwise conjunction, and the dot product
$u\cdot v=u_1v_1+\dots+u_nv_n\in\ZZ/2$ is the sum of the coordinates of $u\ast v$. Every $y\in\ZZ/4$
is written uniquely as $y=\Lo(y)+2\Hi(y)$ with $\Lo(y),\Hi(y)\in\{0,1\}$, read in $\ZZ/2$, and
$\Lo,\Hi\colon W_n\to\Wb_n$ act coordinatewise. For $u\in\Wb_n$ let $[u]\in W_n$ be the element
with coordinates $u_k\in\{0,1\}\subseteq\ZZ/4$ and $\iota(u)\in W_n$ the element with coordinates
$2u_k$. Let $\pi\colon W_n\times E\to\Wb_n$ be the map $\pi(y,e)=\Lo(y)$, for a subgroup
$H\le W_n\times E$ let $\Sh(H)=\pi(H)$ be its \emph{shadow}, and put
$\hat\iota(u)=(\iota(u),0)\in W_n\times E$. For a map $\alpha\colon\Wb_n\to\Wb_n$ put
\[
\theta_\alpha(u,v)=u\ast v+\alpha(u+v)+\alpha(u)+\alpha(v)\qquad(u,v\in\Wb_n),
\]
call a subgroup $P\le\Wb_n$ \emph{$\alpha$-compatible} if $\theta_\alpha(u,v)\in P$ for all
$u,v\in P$, and define the \emph{chart} $\kappa_\alpha\colon W_n\times E\to(\Wb_n\times\Wb_n)\times E$
by $\kappa_\alpha(y,e)=\bigl((\Lo y,\ \Hi y+\alpha(\Lo y)),e\bigr)$.

For $n=3$ and a nonzero $\nu\in\Wb$ let $P_\nu=\{x\in\Wb:\nu\cdot x=0\}$. These are the seven
subgroups of order $4$ of $\Wb$, the \emph{planes}, and $\nu$ is the \emph{normal} of $P_\nu$. Let
$\alpha_\nu\colon\Wb\to\Wb$ be the map that vanishes except at the following arguments:
\[
\alpha_1(6)=1,\quad \alpha_2(5)=2,\quad \alpha_3(6)=\alpha_3(7)=2,\quad \alpha_4(3)=4,\quad
\alpha_5(6)=2,\quad \alpha_5(7)=3,\quad \alpha_6(6)=2,
\]
and $\alpha_7=0$. We write $\theta_\nu=\theta_{\alpha_\nu}$, $\kappa_\nu=\kappa_{\alpha_\nu}$ and
$\chi_\nu(y)=(\Lo y,\ \Hi y+\alpha_\nu(\Lo y))$ for $y\in W$, so that
$\kappa_\nu=\chi_\nu\times\mathrm{id}_E$.
\end{definition}
% Lean: Threshold.low, Threshold.high, Threshold.up, Threshold.carry, Threshold.normal, Threshold.ortho, Threshold.plane, Threshold.adjust, Threshold.chart, Threshold.defect, Threshold.idx, Threshold.vec (B0017/Charts.lean), Threshold.proj, Threshold.shadow, Threshold.code (B0017/BinaryImage.lean), Threshold.lift (B0017/Toggle.lean), planes_subgroups (P0006/FanoPlane.lean), FourFactors.code (B0145/FourFactors/Subspaces.lean), FourFactors.lo, FourFactors.hi, FourFactors.low, FourFactors.high, FourFactors.lift, FourFactors.up, FourFactors.carry, FourFactors.proj, FourFactors.reduction, FourFactors.defect, FourFactors.Compatible, FourFactors.chartEquiv (B0145/FourFactors/Digits.lean), FourFactors.e0, FourFactors.e1, FourFactors.e2, FourFactors.e3 (B0145/FourFactors/Lift.lean)

\begin{lemma}[digits and charts]\label{lem:chart}
Let $n\in\{3,4\}$ and let $E$ be an abelian group.
\begin{enumerate}[label=(\alph*)]
\item For $y,y'\in W_n$ and $u,h\in\Wb_n$ we have $\Lo(y+y')=\Lo(y)+\Lo(y')$,
$\Hi(y+y')=\Hi(y)+\Hi(y')+\Lo(y)\ast\Lo(y')$, $\Hi(y+\iota h)=\Hi(y)+h$, $\Lo(\iota h)=0$,
$\iota(\Lo y)=2y$ and $\iota(u+h)=\iota(u)+\iota(h)$. The map $y\mapsto(\Lo y,\Hi y)$ is a
bijection $W_n\to\Wb_n\times\Wb_n$, and $\pi$ is a surjective homomorphism. For $n=4$ moreover
$\Lo([u]+\iota h)=u$, $\Hi([u]+\iota h)=h$ and $[\Lo y]+\iota(\Hi y)=y$.
\item Let $\alpha=\alpha_\nu$ for a nonzero $\nu\in\Wb$ if $n=3$, and let $\alpha\colon V\to V$ be any
map if $n=4$. Then $\kappa_\alpha$ is a bijection, and
\[
\kappa_\alpha\bigl(x+x'+\hat\iota\,\theta_\alpha(\pi x,\pi x')\bigr)=\kappa_\alpha(x)+\kappa_\alpha(x')
\qquad\text{for all }x,x'\in W_n\times E.
\]
For $n=3$ moreover $\chi_\nu(0)=0$ and $\chi_\nu\bigl(y+y'+\iota\,\theta_\nu(\Lo y,\Lo y')\bigr)=
\chi_\nu(y)+\chi_\nu(y')$ for all $y,y'\in W$.
\end{enumerate}
\end{lemma}
% Lean: Threshold.low_add, Threshold.high_add, Threshold.high_up, Threshold.low_up, Threshold.double, Threshold.twice, Threshold.chart_bijective, Threshold.chart_add (B0017/Charts.lean), Threshold.code (B0017/BinaryImage.lean), Threshold.lift (B0017/Toggle.lean), Threshold.proj_onto (B0017/ModelLog.lean), Threshold.coded_sum (B0017/Patch.lean), lem_digits, up_add, lem_chart (P0006/Charts.lean), FourFactors.low_add, FourFactors.high_add, FourFactors.high_add_up, FourFactors.low_up, FourFactors.double, FourFactors.up_add, FourFactors.low_lift_add_up, FourFactors.high_lift_add_up, FourFactors.lift_low_add_up_high, FourFactors.up_injective, FourFactors.chartEquiv, FourFactors.chartEquiv_add (B0145/FourFactors/Digits.lean), digits_bijective, proj_surjective (P0006Four/Planes.lean)

\begin{proof}
(a) In each coordinate this is the addition of two-digit binary numbers modulo $4$. The low digits
add modulo $2$, the high digit receives the carry $\Lo(y)\Lo(y')$, adding $2h$ changes only the high
digit, and $2y=2\Lo(y)$. Every element of $\ZZ/4$ is written uniquely as $\Lo(y)+2\Hi(y)$, which
gives the bijection and the last three identities, and $\pi$ is additive by the first identity and
onto because $\Lo([u])=u$.

(b) The map $\kappa_\alpha$ is $(\Lo,\Hi)\times\mathrm{id}_E$ followed by the bijection
$((u,w),e)\mapsto((u,w+\alpha(u)),e)$. Let $x=(y,e)$, $x'=(y',e')$, $u=\Lo y$, $u'=\Lo y'$ and
$t=\theta_\alpha(u,u')$. By (a), the first coordinate of $\kappa_\alpha(x+x'+\hat\iota t)$ is
$u+u'$, the second is
\[
\Hi y+\Hi y'+u\ast u'+t+\alpha(u+u')=(\Hi y+\alpha(u))+(\Hi y'+\alpha(u')),
\]
since every element of $\Wb_n$ has order at most $2$, and the third is $e+e'$. For $n=3$ the same
computation without the component in $E$ gives the identity for $\chi_\nu$, and $\alpha_\nu(0)=0$
gives $\chi_\nu(0)=0$.
\end{proof}

\subsection{The carry term}

\begin{lemma}[carry term]\label{lem:defect}
Let $\nu,u,v\in\Wb$ with $\nu\neq0$. Then $\theta_\nu(u,v)\notin\Spn{u,v}$ if and only if $u$ and
$v$ are nonzero and distinct, that is, linearly independent, and $\Spn{u,v}=P_\nu$. In that case
$\theta_\nu(u,v)\notin P_\nu$.
\end{lemma}
% Lean: Threshold.defect_plane (B0017/Charts.lean), lem_defect, defect_table, adjustSum, defectTable, planes_list (P0006/Charts.lean)

\begin{proof}
If $u=0$ then $\theta_\nu(0,v)=\alpha_\nu(v)+\alpha_\nu(0)+\alpha_\nu(v)=0$, and the case $v=0$ is
the same. If $u=v$ then $\theta_\nu(u,u)=u\ast u+\alpha_\nu(0)=u$. In these cases
$\theta_\nu(u,v)\in\Spn{u,v}$.

Let $u,v$ be independent and $P=\Spn{u,v}=\{0,u,v,u+v\}$, a subgroup of order $4$, so that
$P=P_\mu$ for exactly one $\mu$. Since $u\ast(u+v)=u+u\ast v$ and $v\ast(u+v)=v+u\ast v$, the class
of $u\ast v$ in $\Wb/P\cong\ZZ/2$ is the same for the three pairs of distinct nonzero elements of
$P$, and we call it $\varepsilon(P)$. The sum $A_\nu(P)=\alpha_\nu(u)+\alpha_\nu(v)+\alpha_\nu(u+v)$
is the sum of $\alpha_\nu$ over $P\setminus\{0\}$, and we write $a_\nu(P)$ for its class in $\Wb/P$.
Then $\theta_\nu(u,v)\notin P$ if and only if $\varepsilon(P)+a_\nu(P)=1$.

The planes are
\begin{gather*}
P_1=\{0,2,4,6\},\quad P_2=\{0,1,4,5\},\quad P_3=\{0,3,4,7\},\quad P_4=\{0,1,2,3\},\\
P_5=\{0,2,5,7\},\quad P_6=\{0,1,6,7\},\quad P_7=\{0,3,5,6\}.
\end{gather*}
For the first two listed nonzero
elements the product $u\ast v$ is $0$ in the planes $P_1,\dots,P_6$, and in $P_7$ it is
$3\ast5=1\notin P_7$. So $\varepsilon(P)=1$ exactly for $P=P_7$.

If $\alpha_\nu$ vanishes on $P\setminus\{0\}$ then $a_\nu(P)=0$. \Cref{tab:defect} lists, for each
$\nu$, the planes that meet the support of $\alpha_\nu$ in a nonzero element, together with
$A_\nu(P)$ and whether it lies in $P$. For $\nu\neq7$, the nonzero classes $a_\nu(P)$ occur exactly
at $P_\nu$ and $P_7$. For $\nu=7$, all the classes vanish. Since $\varepsilon$ is supported on
$P_7$, the sum $\varepsilon(P)+a_\nu(P)$ is supported precisely on $P_\nu$. Hence $P_\nu$ is the
unique plane with $\varepsilon(P)+a_\nu(P)=1$. If
$\theta_\nu(u,v)\notin\Spn{u,v}$, then $u$ and $v$ are independent by the first paragraph and
$\Spn{u,v}=P_\nu$ by what was just shown. Conversely, if $u$ and $v$ are independent and
$\Spn{u,v}=P_\nu$, then $\varepsilon(P_\nu)+a_\nu(P_\nu)=1$, so $\theta_\nu(u,v)\notin P_\nu=\Spn{u,v}$.
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{The planes that meet the support of $\alpha_\nu$, with the value $A_\nu(P)$ and whether
it lies in $P$.}\label{tab:defect}
\begin{tabular}{@{}cllll@{}}
\toprule
$\nu$ & $P_1,P_2,P_3$ & $P_4,P_5,P_6$ & $P_7$ & $P$ with $\varepsilon(P)+a_\nu(P)=1$\\
\midrule
$1$ & $P_1$: $1\notin P_1$ & $P_6$: $1\in P_6$ & $1\notin P_7$ & $P_1$\\
$2$ & $P_2$: $2\notin P_2$ & $P_5$: $2\in P_5$ & $2\notin P_7$ & $P_2$\\
$3$ & $P_1$: $2\in P_1$, $P_3$: $2\notin P_3$ & $P_5$: $2\in P_5$, $P_6$: $0\in P_6$ & $2\notin P_7$ & $P_3$\\
$4$ & $P_3$: $4\in P_3$ & $P_4$: $4\notin P_4$ & $4\notin P_7$ & $P_4$\\
$5$ & $P_1$: $2\in P_1$, $P_3$: $3\in P_3$ & $P_5$: $3\notin P_5$, $P_6$: $1\in P_6$ & $2\notin P_7$ & $P_5$\\
$6$ & $P_1$: $2\in P_1$ & $P_6$: $2\notin P_6$ & $2\notin P_7$ & $P_6$\\
$7$ & none & none & none & $P_7$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{At most six subgroups}

\begin{proposition}[one recoding for at most six subgroups of $W\times E$]\label{prop:three-six}
Let $I$ be a finite set with $|I|\le6$, let $E$ be an abelian group, not necessarily finite, with
$2e=0$ for every $e\in E$, and let $(H_i)_{i\in I}$ be subgroups of $W\times E$. Then there are a
bijection $f\colon W\times E\to(\ZZ/2)^6\times E$ and subgroups $U_i$ of $(\ZZ/2)^6\times E$ with
$f(H_i)=U_i$ for every $i\in I$.
\end{proposition}
% Lean: SixRecode_holds (B0017/Verify.lean), Statements.SixRecode (B0017/Statements/Main.lean), Statements.BinaryRecoding (B0017/Statements/Basic.lean), Threshold.at_most_six, Threshold.missing (B0017/SixSubgroups.lean), Threshold.double_mem, Threshold.repair, Threshold.code, Threshold.binary, Threshold.code_mem (B0017/BinaryImage.lean), thm_six (P0006/Theorems.lean), binary_space, recoding_not_hom (P0006/Charts.lean)

\begin{proof}
The seven planes $P_\nu$ are pairwise distinct. If every plane were the shadow of some $H_i$,
choosing such an index for each plane would give an injection of a set of seven elements into $I$,
which contradicts $|I|\le6$. So some $P_\nu$ is the shadow of no $H_i$; we fix it.

Let $H\le W\times E$ with $\Sh(H)\neq P_\nu$. We show that $\kappa_\nu(H)$ is a subgroup of
$(\Wb\times\Wb)\times E$. First, $\hat\iota(u)\in H$ for every $u\in\Sh(H)$: take $x=(y,e)\in H$
with $\Lo y=u$; then $x+x=(2y,2e)=(\iota u,0)$ by \cref{lem:chart}(a). Second,
$\theta_\nu(u,v)\in\Sh(H)$ for all $u,v\in\Sh(H)$: otherwise $\theta_\nu(u,v)\notin\Spn{u,v}$, since
$\Spn{u,v}\le\Sh(H)$, so $\Spn{u,v}=P_\nu\le\Sh(H)$ by \cref{lem:defect}, and as $P_\nu$ has index
$2$ and $\Sh(H)$ misses $\theta_\nu(u,v)$, this gives $\Sh(H)=P_\nu$, a contradiction. Now
$\kappa_\nu(H)$ contains $\kappa_\nu(0)=0$, and for $x,x'\in H$ the two steps give
$\hat\iota\,\theta_\nu(\pi x,\pi x')\in H$, so that
$\kappa_\nu(x)+\kappa_\nu(x')=\kappa_\nu(x+x'+\hat\iota\,\theta_\nu(\pi x,\pi x'))\in\kappa_\nu(H)$ by
\cref{lem:chart}(b). Every element of $(\Wb\times\Wb)\times E$ is its own negative.

The group $(\Wb\times\Wb)\times E$ has exponent $2$, so it is a $\GF2$-vector space in a unique way,
and its subgroups are exactly its subspaces. By \cref{lem:chart}(b), $\kappa_\nu$ is a bijection, and
we take $f=\kappa_\nu$ and $U_i=\kappa_\nu(H_i)$, identifying $\Wb\times\Wb$ with $(\ZZ/2)^6$.
\end{proof}

No bijection $W\times E\to(\Wb\times\Wb)\times E$ is a homomorphism, since the element
$((1,0,0),0)$ of $W\times E$ has a nonzero double while every element of the target has order at
most $2$.

With at most two cyclic factors of order four there is no bound on the number of subgroups: if $E$
is finite with $2e=0$ for every $e\in E$, then for every set $I$ and every family $(H_i)_{i\in I}$ of
subgroups of $(\ZZ/4)^2\times E$ the profile $\Prof_2(H)$ is a $\GF2$-profile. Indeed, inserting
the full group $\ZZ/4$ as third coordinate gives subgroups of $W\times E$ with the same $2$-profile
whose shadows contain $e_3$, hence differ from $P_4$, and the proof of \cref{prop:three-six} with
$\nu=4$ applies to all of them.
% Lean: two_factor_profile (P0006/Charts.lean)

\subsection{The Fano plane of shadows}\label{sec:seven}

We identify the seven planes with their normals, the nonzero elements $1,\dots,7$ of $\Wb$, and call
these the \emph{labels}. The \emph{lines} are the triples $\{x,y,x+y\}$ of distinct labels, namely
\[
\{1,2,3\},\quad\{1,4,5\},\quad\{1,6,7\},\quad\{2,4,6\},\quad\{2,5,7\},\quad\{3,4,7\},\quad\{3,5,6\}.
\]
For distinct labels $x,y$ let $\ell(x,y)=\{x,y,x+y\}$, and let $w(x,y)$ be the unique nonzero element
of $P_x\cap P_y$.

\begin{definition}[aligned families and retention]\label{def:aligned}
Let $E$ be an abelian group. A family $(H_x)_x$ of subgroups of $W\times E$ indexed by the labels is
\emph{aligned} if $\Sh(H_x)=P_x$ for every label $x$. It has \emph{full pairs} if
$w(x,y)\in\Sh(H_x\cap H_y)$ for all labels $x\neq y$. For an aligned family $H$, its
\emph{retention} is the function $\rho$ on lines with $\rho(\ell)=1$ if $\Sh(\bigcap_{z\in\ell}H_z)\neq0$
and $\rho(\ell)=0$ otherwise. For a function $\rho$ on the lines with values in $\{0,1\}$, labels
$x\neq y$ and a label $z$ we say that $z$ is \emph{$\rho$-accepted by $(x,y)$} if $z\in\{x,y\}$, or if
$z\in\ell(x,y)$ and $\rho(\ell(x,y))=1$.
\end{definition}
% Lean: Threshold.Aligned, Threshold.FullPairs, Threshold.retained (B0017/Shadows.lean), Threshold.Accept (B0017/FanoPlane.lean), retained_iff_shadow_ne_bot (P0006/FanoPlane.lean)

\begin{definition}[models]\label{def:model}
Let $\rho$ be a function on the seven lines with values in $\{0,1\}$ and let $\mathbb{F}$ be a field. A
\emph{$\rho$-model over $\mathbb{F}$} is a map $v$ from the labels to $\mathbb{F}^3$, $x\mapsto v_x$, such that for all
labels $x\neq y$ and $z$, the determinant $\det(v_x,v_y,v_z)$ vanishes if and only if $z$ is
$\rho$-accepted by $(x,y)$. For a label $x$ let $Z_x=\{\xi\in \mathbb{F}^3:v_x\cdot\xi=0\}$, where $\cdot$
denotes the standard dot product of $\mathbb{F}^3$.
\end{definition}
% Lean: Threshold.Triple, Threshold.det, Threshold.Model, Threshold.zeros (B0017/PlaneModel.lean), model_iff (P0006/Models.lean)

Equivalently, for three distinct labels $x,y,z$ the determinant $\det(v_x,v_y,v_z)$ vanishes if and
only if $\{x,y,z\}$ is a line $\ell$ with $\rho(\ell)=1$.

For a function $\rho$ on the lines with values in $\{0,1\}$ and a set $s$ of labels put
\[
r_\rho(s)=\begin{cases}|s|&\text{if }|s|\le1,\\
2&\text{if }|s|=2,\text{ or }|s|\ge2\text{ and }s\subseteq\ell\text{ for a line }\ell\text{ with }\rho(\ell)=1,\\
3&\text{otherwise,}\end{cases}
\]
so that $r_\rho(s)\le3$, and write $r_1$ for $r_\rho$ with $\rho=1$ on every line.

\begin{lemma}[Fano plane]\label{lem:fano}
Let $x\neq y$ be labels and $\rho$ a function on the lines with values in $\{0,1\}$. Then the
following hold.
\begin{enumerate}[label=(\alph*)]
\item We have $|P_x|=4$, $P_x\neq P_y$ and $P_x\cap P_y=\{0,w(x,y)\}$.
\item For a label $z$, $w(x,y)\in P_z$ if and only if $z\in\ell(x,y)$. Hence
$\bigcap_{z\in\ell(x,y)}P_z=\{0,w(x,y)\}$.
\item There is a label outside $\ell(x,y)$, there is an element $t\in P_x\setminus P_y$, and if
$t,t'\notin P_y$ then $t+t'\in P_y$.
\item Let $s$ be a set of labels with $x,y\in s$. Every $z\in s$ is $\rho$-accepted by $(x,y)$ if and
only if $|s|=2$ or $s\subseteq\ell$ for a line $\ell$ with $\rho(\ell)=1$. Let $E$ be an abelian
group and $H$ an aligned family of subgroups of $W\times E$ with full pairs and retention $\rho$.
Then $|\Sh(H_s)|=2$ if every $z\in s$ is $\rho$-accepted by $(x,y)$ and $|\Sh(H_s)|=1$ otherwise,
$|\Sh(H_\emptyset)|=8$ and $|\Sh(H_{\{x\}})|=4$, and $|\Sh(H_t)|=2^{3-r_\rho(t)}$ for every set $t$ of
labels.
\item Let $v$ be a $\rho$-model over a finite field $\mathbb{F}$ with $q$ elements and $s$ a set of
labels with $x,y\in s$. Then $|Z_x|=q^2$ and $|Z_x\cap Z_y|=q$, and $|Z_s|=|\bigcap_{z\in s}Z_z|$ is
$q$ if every $z\in s$ is $\rho$-accepted by $(x,y)$ and $1$ otherwise.
\item For every set $s$ of labels, the set $\{u\in\Wb:u\in P_z\text{ for every }z\in s\}$ has
$2^{3-r_1(s)}$ elements.
\end{enumerate}
\end{lemma}
% Lean: Threshold.point, Threshold.on_line, Threshold.on_both, Threshold.plane_size, Threshold.line_size, Threshold.third, Threshold.outside (B0017/FanoPlane.lean), Threshold.distinct (B0017/Charts.lean), Threshold.transverse, Threshold.parallel (B0017/Patch.lean), Threshold.projected, Threshold.retained_iff, Threshold.shadow_card (B0017/Shadows.lean), Threshold.top_shadow (B0017/ModelLog.lean), Threshold.Model.basis, Threshold.Model.follows, Threshold.collapse, Threshold.coords, Threshold.cramer (B0017/PlaneModel.lean), Threshold.Model.one, Threshold.Model.pair, Threshold.Model.size (B0017/ModelCount.lean), lem_fano, lines_list, lem_shadowsize (P0006/FanoPlane.lean), fanoRank, fanoRank_le, inPairClosure_iff, point_unique, plane_meet_card, projImage_rank (B0051/FanoRank.lean), rankSum (B0051/IntegerCertificates.lean)

\begin{proof}
(a) The plane $P_x$ is the kernel of the nonzero functional $u\mapsto x\cdot u$, and two such kernels
coincide only for equal functionals over $\GF2$. The intersection $P_x\cap P_y$ is the kernel of two
independent functionals on $\Wb$ and has order $2$.

(b) The element $w=w(x,y)$ satisfies $x\cdot w=y\cdot w=0$, hence $(x+y)\cdot w=0$. The set of labels
$z$ with $z\cdot w=0$ is $P_w\setminus\{0\}$, which has three elements, so it equals $\ell(x,y)$. The
second assertion follows with (a).

(c) Four labels lie outside $\ell(x,y)$, the planes $P_x\neq P_y$ have the same order, and $P_y$ has
index $2$.

(d) Suppose that every $z\in s$ is accepted. If some $z\in s$ differs from $x$ and $y$, then
$z\in\ell(x,y)$ and $\rho(\ell(x,y))=1$, so $s\subseteq\ell(x,y)$; otherwise $s=\{x,y\}$. Conversely,
if $|s|=2$ then $s=\{x,y\}$, and if $s\subseteq\ell$ with $\rho(\ell)=1$, then $\ell=\ell(x,y)$,
since two distinct labels lie on exactly one line, and every $z\in s$ is accepted.

Now let $H$ be as stated. The shadow of $H_\emptyset=W\times E$ is $\Wb$ because $\pi$ is onto, and
that of $H_{\{x\}}$ is $P_x$. Let $w=w(x,y)$ and $\ell=\ell(x,y)$. Since
$\Sh(H_s)\le\bigcap_{z\in s}P_z\le P_x\cap P_y=\{0,w\}$, it suffices to show that $w\in\Sh(H_s)$ if
and only if every $z\in s$ is accepted. Suppose that $w\in\Sh(H_s)$ and $z\in s\setminus\{x,y\}$.
Then $w\in P_z$, so $z\in\ell$ by (b) and $\ell=\{x,y,z\}\subseteq s$. Thus
$H_s\le\bigcap_{z'\in\ell}H_{z'}$, the shadow of the latter is not $0$, and $\rho(\ell)=1$.
Conversely, suppose that every $z\in s$ is accepted. If $\rho(\ell)=1$ then $s\subseteq\ell$ and
$\bigcap_{z'\in\ell}H_{z'}\le H_s$; the shadow of $\bigcap_{z'\in\ell}H_{z'}$ is a nonzero subgroup of
$\bigcap_{z'\in\ell}P_{z'}=\{0,w\}$ by (b), so it contains $w$, and $w\in\Sh(H_s)$. If $\rho(\ell)=0$
then $s=\{x,y\}$, and $w\in\Sh(H_x\cap H_y)$ by full pairs. Finally $8=2^{3-r_\rho(\emptyset)}$,
$4=2^{3-r_\rho(\{x\})}$, and for $|t|\ge2$ what was shown, applied to two distinct elements of $t$
in place of $x,y$, together with the first assertion of (d), says that the shadow has order
$2$ exactly when $r_\rho(t)=2$, and order $1$ exactly when $r_\rho(t)=3$.

(e) By (c) some label $z$ is not accepted by $(x,y)$, so $\det(v_x,v_y,v_z)\neq0$. Then
$v_x,v_y$ are independent, and $\xi\mapsto(v_x\cdot\xi,v_y\cdot\xi,v_z\cdot\xi)$ is a bijection
$\mathbb{F}^3\to\mathbb{F}^3$. This gives $|Z_x|=q^2$ and $|Z_x\cap Z_y|=q$. If every $z\in s$ is
accepted, then $\det(v_x,v_y,v_z)=0$, so $v_z$ is a linear combination of $v_x$ and $v_y$ and
$Z_x\cap Z_y\le Z_z$, hence $Z_s=Z_x\cap Z_y$. If some $z\in s$ is not accepted, then $v_x,v_y,v_z$
is a basis and $Z_s\le Z_x\cap Z_y\cap Z_z=0$.

(f) For $s=\emptyset$ the set is $\Wb$, with $8$ elements, and for $s=\{x\}$ it is $P_x$, with $4$.
For $|s|\ge2$ and $x\neq y$ in $s$ the set lies in $P_x\cap P_y=\{0,w(x,y)\}$, and by (b) it contains
$w(x,y)$ exactly when $s\subseteq\ell(x,y)$, which by (d) with $\rho=1$ is the case $r_1(s)=2$.
\end{proof}

For an aligned family, $\Sh(\bigcap_{z\in\ell}H_z)\le\bigcap_{z\in\ell}P_z=\{0,w\}$ by
\cref{lem:fano}(b), where $w$ is the common nonzero element. So $\rho(\ell)=1$ if and only if
$w\in\Sh(\bigcap_{z\in\ell}H_z)$.

\subsection{Rank-three models}

For nine sets $R$ of lines, \cref{tab:models} gives integer vectors that can be checked by hand.
In each row, with $v_1=(1,0,0)$, $v_2=(0,1,0)$ and $v_4=(0,0,1)$ and with $\rho(\ell)=1$ exactly for
the kept lines $\ell\in R$, the determinant $\det(v_x,v_y,v_z)$ vanishes for all labels $x\neq y$
and $z$ such that $z$ is $\rho$-accepted by $(x,y)$, and is otherwise a nonzero integer whose prime
factors lie in $\{2,3,5\}$, so that the reductions modulo every prime $p\ge7$ form a $\rho$-model
over $\GF p$. The rows are the sets of no line, one line, two lines, three lines through a common
label, three lines without a common label, and the complements of the last four.

\begin{table}[ht]
\centering
\small
\caption{Integer models. The lines are written as strings of labels, and in every row
$v_1=(1,0,0)$, $v_2=(0,1,0)$ and $v_4=(0,0,1)$.}\label{tab:models}
\begin{tabular}{@{}lllll@{}}
\toprule
Kept lines $R$ & $v_3$ & $v_5$ & $v_6$ & $v_7$\\
\midrule
none & $(-1,-1,-1)$ & $(-1,1,2)$ & $(-1,2,1)$ & $(1,2,3)$\\
$123$ & $(-1,-1,0)$ & $(-1,1,-1)$ & $(-1,2,1)$ & $(-1,3,2)$\\
$123,145$ & $(-1,-1,0)$ & $(-1,0,-1)$ & $(-1,1,1)$ & $(1,2,3)$\\
$123,145,167$ & $(-1,-1,0)$ & $(-1,0,-1)$ & $(-1,1,1)$ & $(-1,2,2)$\\
$123,145,246$ & $(-1,-1,0)$ & $(-1,0,-1)$ & $(0,-1,-1)$ & $(-1,1,3)$\\
$246,257,347,356$ & $(-1,-1,-1)$ & $(-1,1,3)$ & $(0,1,2)$ & $(-1,-1,3)$\\
$167,257,347,356$ & $(-1,-1,-1)$ & $(-1,3,1)$ & $(3,-1,1)$ & $(-1,-1,1)$\\
$167,246,257,347,356$ & $(-1,-1,-1)$ & $(1,3,-1)$ & $(0,-1,1)$ & $(-1,-1,1)$\\
all lines except $123$ & $(-1,-1,-1)$ & $(2,0,1)$ & $(0,2,1)$ & $(2,2,1)$\\
\bottomrule
\end{tabular}
\end{table}

A \emph{collineation} is a permutation $\sigma$ of the labels that maps every line onto a line. For a
function $\rho$ on the lines and a collineation $\sigma$ let $\rho^\sigma$ be the function on the lines
with $\rho^\sigma(\ell)=\rho(\sigma(\ell))$. An \emph{integer $\rho$-model} is a map $v$ from the labels to
$\ZZ^3$ such that for all labels $x\neq y$ and $z$ the determinant $\det(v_x,v_y,v_z)$ vanishes if
$z$ is $\rho$-accepted by $(x,y)$ and is otherwise a nonzero integer whose prime factors lie in
$\{2,3,5\}$, and such that the reductions of the $v_x$ modulo every prime $p\ge7$ form a
$\rho$-model over $\GF p$.

\begin{lemma}[collineations]\label{lem:collineations}
Let $\rho$ be a function on the seven lines with values in $\{0,1\}$. Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item If $\rho\neq1$ on some line, there are a collineation $\sigma$ and a row of \cref{tab:models},
with set of kept lines $R$, such that for every line $\ell$ we have $\rho(\ell)=1$ if and only if
$\sigma(\ell)\in R$.
\item Let $\sigma$ be a collineation. For labels $x\neq y$ and $z$, the label $z$ is
$\rho^\sigma$-accepted by $(x,y)$ if and only if $\sigma(z)$ is $\rho$-accepted by $(\sigma(x),\sigma(y))$.
\item Let $\sigma$ be a collineation and $v$ an integer $\rho$-model. Then $x\mapsto v_{\sigma(x)}$ is an
integer $\rho^\sigma$-model, and the set of values $\det(v_{\sigma(x)},v_{\sigma(y)},v_{\sigma(z)})$ over all
labels $x,y,z$ equals the set of values $\det(v_x,v_y,v_z)$.
\item If $\rho\neq1$ on some line, there are a row of \cref{tab:models}, with vectors
$v_1,\dots,v_7$, and a permutation $\sigma$ of the labels such that $x\mapsto v_{\sigma(x)}$ is an integer
$\rho$-model and every nonzero determinant $\det(v_{\sigma(x)},v_{\sigma(y)},v_{\sigma(z)})$ divides $240$.
\end{enumerate}
\end{lemma}
% Lean: exists_collineation_tableKeep, collineationWords, tableCollineation, tableRow, accept_comp, IsIntegerModel.comp, exists_tableColumns_model, tableColumns_dvd (P0006/Collineations.lean), IsIntegerModel, tab_models, tableColumns, tableKeep (P0006/Models.lean)

\begin{proof}
(a) For each of the $127$ sets $R'$ of lines other than the set of all lines, a computation exhibits a
collineation that maps $R'$ onto the set of kept lines of a row of \cref{tab:models}. Applied to
$R'=\rho^{-1}(1)$, it gives (a).
(b) Two distinct labels lie on exactly one line, so $\sigma$ maps $\ell(x,y)$ onto $\ell(\sigma(x),\sigma(y))$,
and $\rho^\sigma(\ell(x,y))=\rho(\ell(\sigma(x),\sigma(y)))$. As $\sigma$ is injective, $z\in\{x,y\}$ if and only
if $\sigma(z)\in\{\sigma(x),\sigma(y)\}$, and $z\in\ell(x,y)$ if and only if $\sigma(z)\in\ell(\sigma(x),\sigma(y))$.
(c) The labels $\sigma(x)\neq\sigma(y)$ and $\sigma(z)$ satisfy the conditions for $v$, and (b) translates them
into the conditions for $x\mapsto v_{\sigma(x)}$ and $\rho^\sigma$. The reductions modulo $p$ are treated in
the same way. The two sets of determinants agree because $\sigma$ is a bijection.
(d) Take $\sigma$ and the row with set $R$ given by (a), and let $\rho'$ be the function with
$\rho'(\ell)=1$ exactly for $\ell\in R$, so that $\rho=\rho'^\sigma$. The vectors of the row form an
integer $\rho'$-model, as stated above, and their nonzero determinants divide $240$, which is checked
for the nine rows. By (c), $x\mapsto v_{\sigma(x)}$ is an integer $\rho$-model with the same
determinants.
\end{proof}

\begin{proposition}[existence of models]\label{prop:models}
If $\rho=1$ on every line, the map that sends $x$ to its binary digits $(x_1,x_2,x_3)\in\GF2^3$ is a
$\rho$-model over $\GF2$. For every other $\rho$ there are integer vectors $v_x\in\ZZ^3$ such that,
for all labels $x\neq y$ and $z$, the determinant $\det(v_x,v_y,v_z)$ vanishes if $z$ is
$\rho$-accepted by $(x,y)$ and is otherwise a nonzero integer whose prime factors lie in
$\{2,3,5\}$. Their reductions modulo any prime $p\ge7$ form a $\rho$-model over $\GF p$, in
particular over $\GF7$.
\end{proposition}
% Lean: Threshold.full_model, Threshold.partial_models, Threshold.models, Threshold.words, Threshold.columns (B0017/FanoModels.lean), Threshold.Sorted, Threshold.Sorted.checked (B0017/SortedTriples.lean), prop_models, IsIntegerModel, IntModel.isIntegerModel, int_models, intColumns, prime_models, tab_models, tableColumns, tableKeep (P0006/Models.lean), exists_tableColumns_model (P0006/Collineations.lean)

\begin{proof}
For $\rho=1$, three distinct nonzero vectors of $\GF2^3$ are dependent if and only if they add up to
$0$, which means that they form a line. For every other $\rho$, \cref{lem:collineations}(d) gives an
integer $\rho$-model, which has the stated properties.
\end{proof}

\subsection{Splitting off the shadows}

\begin{proposition}[splitting]\label{prop:split}
Let $E$ be finite, let $H$ be aligned with full pairs and retention $\rho$, and let $v$ be a
$\rho$-model over a finite field $\mathbb{F}$ with $q$ elements. Let $G_0=\ker\pi=\{(y,e):\Lo y=0\}$. Then for
every set $s$ of labels
\[
\Prof_2(H)(s)=\Prof_2(H\cap G_0)(s)+\Prof_q(Z)(s),
\]
where $H\cap G_0=(H_x\cap G_0)_x$ is a family of subgroups of $G_0$ and $Z=(Z_x)_x$ a family of
subgroups of $\mathbb{F}^3$. The first summand is a $\GF2$-profile, and the second is a $\GF q$-profile when
$q$ is prime.
\end{proposition}
% Lean: Threshold.ground, Threshold.kernel_card, Threshold.ground_card, Threshold.ground_exponent, Threshold.ground_log, Threshold.split_profile (B0017/KernelSplit.lean), Threshold.corresponding, Threshold.model_log, Threshold.units_pow (B0017/ModelLog.lean), Threshold.of_exponent (B0017/SevenSubgroups.lean), prop_split (P0006/Models.lean)

\begin{proof}
For a subgroup $L\le W\times E$ we have $|L|=|\pi(L)|\cdot|L\cap\ker\pi|$. With $L=H_s$ this gives
$|H_s|=|\Sh(H_s)|\cdot|(H\cap G_0)_s|$. By \cref{lem:fano}(d) and (e), for every $s$ there is
$j\in\{0,1,2,3\}$ with $|\Sh(H_s)|=2^j$ and $|Z_s|=q^j$. Here $j=3$ for $s=\emptyset$, $j=2$ for
$|s|=1$, and for $|s|\ge2$ the same acceptance condition decides between $j=1$ and $j=0$. Hence
$\log_2|H_s|=\log_q|Z_s|+\log_2|(H\cap G_0)_s|$. For $s=\emptyset$ this reads
$\log_2|W\times E|=3+\log_2|G_0|$, and subtracting gives the identity. The group $G_0$ has exponent
$2$, because $2y=\iota\Lo y=0$ and $2e=0$ for $(y,e)\in G_0$, and $\mathbb{F}^3$ is a $\GF q$-vector space in
which each $Z_x$ is a subspace.
\end{proof}

\subsection{A vacant pair}

\begin{proposition}[a vacant pair]\label{prop:vacant}
Let $E$ be finite and let $H$ be aligned without full pairs. Then there are subgroups $U_x$ of
$(\Wb\times\Wb)\times E$, indexed by the labels, with $|H_s|=|U_s|$ for every set $s$ of labels, and
$\Prof_2(H)$ is a $\GF2$-profile.
\end{proposition}
% Lean: Threshold.vacant (B0017/MissingPair.lean), Threshold.replacement, Threshold.replacement_mem, Threshold.transverse, Threshold.parallel, Threshold.patch, Threshold.coded_sum (B0017/Patch.lean), Threshold.bump, Threshold.shift, Threshold.proj_shift, Threshold.shift_twice, Threshold.shift_mem, Threshold.shift_swap, Threshold.errorAt, Threshold.corrected, Threshold.shift_add (B0017/Toggle.lean), Threshold.double_mem, Threshold.binary, Threshold.code_mem (B0017/BinaryImage.lean), Threshold.binary_of_counts, Threshold.recoding_profile (B0017/SevenSubgroups.lean), cor_recode (P0006/Charts.lean)

\begin{proof}
We first introduce shifts. For $w,t\in\Wb$ let $b_{w,t}\colon\Wb\to\Wb$ be the map with
$b_{w,t}(w)=t$ and $b_{w,t}(u)=0$ for $u\neq w$, and let $\lambda_{w,t}(g)=g+\hat\iota\,b_{w,t}(\pi g)$
for $g\in W\times E$. Since $\pi\hat\iota=0$ and $b_{w,t}+b_{w,t}=0$, we have
$\pi\circ\lambda_{w,t}=\pi$ and $\lambda_{w,t}\circ\lambda_{w,t}=\mathrm{id}$, and since
$b_{w,t}+b_{w,t'}=b_{w,t+t'}$, also $\lambda_{w,t}\circ\lambda_{w,t'}=\lambda_{w,t+t'}$. Let
$L\le W\times E$.
\begin{enumerate}[label=(S\arabic*)]
\item If $w\notin\Sh(L)$ or $t\in\Sh(L)$, then $\lambda_{w,t}(g)\in L$ if and only if $g\in L$.
Indeed, let $g\in L$. If $\pi g=w$ then $w\in\Sh(L)$, so $t\in\Sh(L)$ and $\hat\iota(t)\in L$ by the
doubling step in the proof of \cref{prop:three-six} ($x+x=(\iota\,\Lo y,0)$ for $x=(y,e)$), whence
$\lambda_{w,t}(g)\in L$. Otherwise $\lambda_{w,t}(g)=g$. The converse follows because
$\lambda_{w,t}$ is an involution.
\item If $t+t'\in\Sh(L)$, then $\lambda_{w,t}(\lambda_{w,t'}(g))\in L$ if and only if $g\in L$, by
(S1) for $\lambda_{w,t+t'}$.
\item If $\Sh(L)=P_\nu$, $w\neq0$, $w\in P_\nu$ and $t\notin P_\nu$, then
$\{c:\lambda_{w,t}(\kappa_\nu^{-1}c)\in L\}$ is a subgroup of $(\Wb\times\Wb)\times E$.
\end{enumerate}
For (S3), put $\bar\theta(u,v)=b_{w,t}(u)+b_{w,t}(v)+\theta_\nu(u,v)+b_{w,t}(u+v)$ for
$u,v\in P_\nu$. If $u$ and $v$ are independent, then $\{u,v,u+v\}=P_\nu\setminus\{0\}$ contains $w$
exactly once, so the three terms $b_{w,t}$ add up to $t\notin P_\nu$, while
$\theta_\nu(u,v)\notin P_\nu$ by \cref{lem:defect}; as $P_\nu$ has index $2$, $\bar\theta(u,v)\in P_\nu$.
If $u$ and $v$ are dependent, the multiset $\{u,v,u+v\}$ is $\{0,x,x\}$ for some $x$, so the terms
$b_{w,t}$ cancel, since $b_{w,t}(0)=0$ as $w\neq0$, and $\theta_\nu(u,v)\in\Spn{u,v}\le P_\nu$ by
\cref{lem:defect}. So $\bar\theta(u,v)\in P_\nu$ in all cases. Now $\lambda_{w,t}(0)=0$ and
$\kappa_\nu(0)=0$. Let $g,g'\in W\times E$ with $\lambda_{w,t}(g),\lambda_{w,t}(g')\in L$. Then
$\pi g,\pi g'\in P_\nu$. By \cref{lem:chart}(b), $\kappa_\nu(g)+\kappa_\nu(g')=\kappa_\nu(g'')$ with
$g''=g+g'+\hat\iota\,\theta_\nu(\pi g,\pi g')$, and as $\pi g''=\pi g+\pi g'$,
\[
\lambda_{w,t}(g'')=\lambda_{w,t}(g)+\lambda_{w,t}(g')+\hat\iota\,\bar\theta(\pi g,\pi g').
\]
Here $\hat\iota\,\bar\theta(\pi g,\pi g')\in L$ by the doubling step, as $\bar\theta(\pi g,\pi g')\in
P_\nu=\Sh(L)$, so $\lambda_{w,t}(g'')\in L$. Every element of the target is its own negative.

Choose labels $x\neq y$ with $w=w(x,y)\notin\Sh(H_x\cap H_y)$, and let $z=x+y$ be the third label of
$\ell=\ell(x,y)$, so that $w\in P_z$ and $w\neq0$. Choose $t\in P_x\setminus P_z$ and
$t'\in P_y\setminus P_z$ by \cref{lem:fano}(c). Put
\[
U_z=\{c:\lambda_{w,t}(\kappa_z^{-1}c)\in H_z\}\qquad\text{and}\qquad U_j=\kappa_z(H_j)\quad\text{for labels }j\neq z.
\]
These are subgroups by (S3), as $\Sh(H_z)=P_z$, and by the binary-image step in the proof of
\cref{prop:three-six}, as $\Sh(H_j)=P_j\neq P_z$. Note that $\kappa_z(g)\in U_z$ if and only if
$\lambda_{w,t}(g)\in H_z$, and $\kappa_z(g)\in U_j$ if and only if $g\in H_j$ for $j\neq z$. Fix $s$.
We give a bijection $H_s\to U_s$ in three cases.

Case $x,y\in s$. We claim that $\kappa_z$ maps $H_s$ onto $U_s$. Let $g$ lie in $H_j$ for all
$j\in s\setminus\{z\}$. Then $g\in H_x\cap H_y$, so $\pi g\neq w$ and $\lambda_{w,t}(g)=g$. For such $g$
the conditions $g\in H_z$ and $\kappa_z(g)\in U_z$ therefore agree, and the claim follows.

Case $y\in s$ and $x\notin s$. We claim that $g\mapsto\kappa_z(\lambda_{w,t'}(g))$ maps $H_s$ onto
$U_s$. If $z\in s$, then $\kappa_z(\lambda_{w,t'}(g))\in U_z$ if and only if
$\lambda_{w,t}(\lambda_{w,t'}(g))\in H_z$, which holds if and only if $g\in H_z$ by (S2), because
$t+t'\in P_z=\Sh(H_z)$ by \cref{lem:fano}(c). For $j\in s\setminus\{z\}$, the element
$\kappa_z(\lambda_{w,t'}(g))$ lies in $U_j$ if and only if $\lambda_{w,t'}(g)\in H_j$, which holds if
and only if $g\in H_j$ by (S1), provided that $w\notin P_j$ or $t'\in P_j$. If $w\in P_j$, then
$j\in\ell=\{x,y,z\}$ by \cref{lem:fano}(b), so $j=y$, and $t'\in P_y$.

Case $y\notin s$. The same argument applies to $g\mapsto\kappa_z(\lambda_{w,t}(g))$. Now
$\lambda_{w,t}\circ\lambda_{w,t}=\mathrm{id}$ handles the label $z$, and if $j\in s\setminus\{z\}$ with
$w\in P_j$ then $j=x$ and $t\in P_x$.

Each of these ambient bijections restricts to a bijection $H_s\to U_s$, which gives $|H_s|=|U_s|$,
and for $s=\emptyset$ this is $|W\times E|=|(\Wb\times\Wb)\times E|$. Since equal intersection
orders give equal profiles, $\Prof_2(H)=\Prof_2(U)$, and this is a $\GF2$-profile because the finite
group $(\Wb\times\Wb)\times E$ of exponent $2$ is a $\GF2$-vector space whose subgroups are subspaces.
\end{proof}

\subsection{Seven subgroups of three factors}

The following proposition is used in \cref{sec:fourdual}, and the case analysis of its proof is
repeated in \cref{sec:fourfano}.

\begin{proposition}[seven subgroups of three factors]\label{prop:three-seven}
Let $W=(\ZZ/4)^3$ and let $E$ be a finite abelian group with $2e=0$ for every $e\in E$. For every
finite set $I$ with at most seven elements and every family $(H_i)_{i\in I}$ of subgroups of
$W\times E$, the $2$-profile $\Prof_2(H)$ on the subsets of $I$ is a $(2,7)$-profile.
\end{proposition}
% Lean: Threshold.at_most_seven, Threshold.linear_pull, Threshold.mixed_pull, Threshold.recoding_profile, Threshold.binary_of_counts (B0017/SevenSubgroups.lean), Threshold.missing (B0017/SixSubgroups.lean), cor_recode (P0006/Charts.lean)

\begin{proof}
Let $I$ be a finite set with $|I|\le7$ and let $(H_i)_{i\in I}$ be subgroups of $W\times E$. The
following cases are exhaustive, since each split is into a property and its negation.

Case A, some plane $P_\nu$ is the shadow of no $H_i$. As in the proof of \cref{prop:three-six}, the
single bijection $\kappa_\nu$ maps every $H_i$ onto a subgroup $U_i$ of $(\Wb\times\Wb)\times E$.
Then $|H_s|=|U_s|$ for every finite $s\subseteq I$, and since equal intersection orders give equal
profiles, $\Prof_2(H)=\Prof_2(U)$ is a $\GF2$-profile.

Case B, every plane is a shadow. Choosing for each plane $P_x$ an index $i(x)$ with
$\Sh(H_{i(x)})=P_x$ gives an injection from the seven labels into $I$, which is a bijection
since $|I|\le7$. The $2$-profile of the relabelled family at $s$ is $\Prof_2(H)$ at the image of
$s$, since both are computed from the same intersection, and relabelling the index set by a
bijection $\psi\colon J\to I$ carries $\ZZ/p$-profiles and $(2,7)$-profiles to profiles of the same
kind (replace $U_i$ by $U_{\psi(j)}$). So we may assume that $H=(H_x)_x$ is aligned.

Case B1, $H$ does not have full pairs. By \cref{prop:vacant}, $\Prof_2(H)$ is a $\GF2$-profile.

Case B2, $H$ has full pairs. Let $\rho$ be its retention. By \cref{prop:models} there is a
$\rho$-model over $\GF2$ if $\rho=1$ on every line and over $\GF7$ otherwise, and \cref{prop:split}
writes $\Prof_2(H)=f+g$ with $f$ a $\GF2$-profile and $g$ a $\GF2$-profile or a $\GF7$-profile,
respectively.
\end{proof}

\subsection{Seven subgroups that need the second summand}

The second summand in \cref{prop:three-seven} cannot be dropped. Let $\varphi_{\sv A},\dots,\varphi_{\sv G}$
be the first seven homomorphisms of \cref{def:witness}, given by $a$, $b$, $c$, $a+b$, $a+c$, $b+c$ and
$a+b+c$, and let $K_i=\ker\varphi_i\le W$ for $i\in\{\sv A,\dots,\sv G\}$.

\begin{proposition}[seven subgroups that need the second summand]\label{prop:seven-mixed}
Let $E'$ be a finite abelian group.
\begin{enumerate}[label=(\roman*)]
\item The $2$-profile of the seven subgroups $(K_i)_{i\in\{\sv A,\dots,\sv G\}}$ of $W$ is not a
$\GF2$-profile, and the $2$-profile of the seven subgroups $(K_i\times E')_i$ of $W\times E'$ is not a
$\GF2$-profile either.
\item There are no division ring $K$, finite-dimensional vector space $V$ over $K$ and subspaces
$(V_i)_{i\in\{\sv A,\dots,\sv G\}}$ of $V$ such that the $2$-profile of the seven subgroups
$(K_i\times E')_i$ of $W\times E'$ is the function $s\mapsto\dim_K\sum_{i\in s}V_i$.
\end{enumerate}
\end{proposition}
% Lean: prop_seven_mixed, prop_seven_mixed_prod, seven_two_characteristics, seven_not_rank_two, six_sharp, seven_not_rank, le_of_finrank_sup_eq, inf_eq_bot_of_finrank_sup_eq, eq_zero_and_eq_zero_of_add_add_eq_zero, le_sup_of_fano_incidences_of_two_eq_zero, le_sup_of_nonfano_incidences, profile_prod_top, profile_kernels_castSucc (P0006/SevenMixed.lean)

\begin{proof}
Since $\bigcap_{i\in s}(K_i\times E')=(\bigcap_{i\in s}K_i)\times E'$ and $|W\times E'|=|W|\,|E'|$, the
two profiles of (i) are equal, and we call this function $h$. By \cref{def:witness}, $h(s)$ is the
binary logarithm of the number of values of $(\varphi_i)_{i\in s}$ on $W$, and these seven
homomorphisms take values in $\ZZ/4\times0$. We use the following values. Each form is onto $\ZZ/4$,
so $h(i)=2$ for every $i$. The pairs $\sv{AB}$, $\sv{AC}$, $\sv{BC}$, $\sv{AD}$, $\sv{BD}$,
$\sv{AE}$, $\sv{CE}$, $\sv{CD}$, $\sv{BE}$, $\sv{AF}$, $\sv{AG}$ and $\sv{DE}$ have value $4$, since in
each case setting one of $a,b,c$ to $0$ leaves two forms that take all pairs of values. The forms
$a,b,c$, and likewise $b,c,a+b,a+c$, determine $(a,b,c)$, so $h(\sv{ABC})=h(\sv{BCDE})=6$. In the
triples $\sv{ABD}$, $\sv{ACE}$, $\sv{BCF}$, $\sv{CDG}$, $\sv{BEG}$ and $\sv{AFG}$ the third form is the
sum of the first two, so these triples have value $4$. Finally $(a,b,c)\mapsto(a+b,a+c,b+c)$ has
kernel $\{(a,-a,-a):2a=0\}$ of order $2$, so $h(\sv{DEF})=5$.

(i) By \eqref{eq:dual}, a $\GF2$-profile is the rank function over $\GF2$ of the annihilators of
the subspaces, so (i) is the case $K=\GF2$ of (ii).

(ii) Suppose that $h(s)=\dim_K\sum_{i\in s}V_i$ for every $s$. Then $\dim V_i=2$ for every $i$. A
pair $ij$ of value $4=\dim V_i+\dim V_j$ gives $V_i\cap V_j=0$, and $h(\sv{ABC})=6$ gives
$(V_{\sv A}+V_{\sv B})\cap V_{\sv C}=0$, so the sum $S=V_{\sv A}+V_{\sv B}+V_{\sv C}$ is direct. A
triple $ijk$ of value $4$ whose pair $ij$ has value $4$ gives $V_k\le V_i+V_j$. This yields
\[
V_{\sv D}\le V_{\sv A}+V_{\sv B},\quad V_{\sv E}\le V_{\sv A}+V_{\sv C},\quad
V_{\sv F}\le V_{\sv B}+V_{\sv C},\quad V_{\sv G}\le V_{\sv C}+V_{\sv D},\quad
V_{\sv G}\le V_{\sv B}+V_{\sv E},\quad V_{\sv G}\le V_{\sv A}+V_{\sv F},
\]
and, from the triples $\sv{ABD}$ and $\sv{ACE}$ read with the pairs $\sv{BD}$, $\sv{AD}$, $\sv{CE}$
and $\sv{AE}$, also $V_{\sv A}\le V_{\sv B}+V_{\sv D}$, $V_{\sv B}\le V_{\sv A}+V_{\sv D}$,
$V_{\sv A}\le V_{\sv C}+V_{\sv E}$, $V_{\sv C}\le V_{\sv A}+V_{\sv E}$ and, from $\sv{AFG}$ with
$\sv{AG}$, $V_{\sv F}\le V_{\sv A}+V_{\sv G}$.

Suppose that $2=0$ in $K$, and let $f\in V_{\sv F}$. Write $f=x_{\sv A}+g$ with
$x_{\sv A}\in V_{\sv A}$ and $g\in V_{\sv G}$, and $g=x_{\sv C}+d=x_{\sv B}+e$ with
$x_{\sv C}\in V_{\sv C}$, $d\in V_{\sv D}$, $x_{\sv B}\in V_{\sv B}$ and $e\in V_{\sv E}$. Write
$d=d_{\sv A}+d_{\sv B}$ and $e=e_{\sv A}+e_{\sv C}$ with components in the summands indicated by the
indices. Comparing components of $x_{\sv C}+d_{\sv A}+d_{\sv B}=x_{\sv B}+e_{\sv A}+e_{\sv C}$ in the
direct sum $S$ gives $d_{\sv A}=e_{\sv A}$, $d_{\sv B}=x_{\sv B}$ and $x_{\sv C}=e_{\sv C}$. The
component of $f=x_{\sv A}+d_{\sv A}+d_{\sv B}+x_{\sv C}$ in $V_{\sv A}$ vanishes, since
$f\in V_{\sv B}+V_{\sv C}$, so $f=d_{\sv B}+e_{\sv C}$. Since $2=0$,
$d+e=2d_{\sv A}+d_{\sv B}+e_{\sv C}=f$. Hence $V_{\sv F}\le V_{\sv D}+V_{\sv E}$, and
$\dim(V_{\sv D}+V_{\sv E}+V_{\sv F})=h(\sv{DE})=4$, while $h(\sv{DEF})=5$.

Suppose that $2\neq0$ in $K$. The subspaces $V_{\sv C}+V_{\sv D}$ and $V_{\sv B}+V_{\sv E}$ have
dimension $4$ and their sum has dimension $h(\sv{BCDE})=6$, so their intersection has dimension
$2=\dim V_{\sv G}$, and it contains $V_{\sv G}$. Hence
$(V_{\sv C}+V_{\sv D})\cap(V_{\sv B}+V_{\sv E})=V_{\sv G}$. Let $a\in V_{\sv A}$ and write
$a=b+d=c+e$ with $b\in V_{\sv B}$, $d\in V_{\sv D}$, $c\in V_{\sv C}$ and $e\in V_{\sv E}$. Then
$d-c=e-b$ lies in $V_{\sv G}\le V_{\sv A}+V_{\sv F}$, so $d-c=a'+f$ with $a'\in V_{\sv A}$ and
$f\in V_{\sv F}$, and $f=b'+c'$ with $b'\in V_{\sv B}$ and $c'\in V_{\sv C}$. Then
$(a'-a)+(b'+b)+(c'+c)=(a'+f-(d-c))+(b'+c'-f)-(a-(b+d))=0$, so $a'=a$ in the direct sum $S$ and
$f=d-c-a$. Hence $2a=a+(c+e)=d+e-f\in V_{\sv D}+V_{\sv E}+V_{\sv F}$, and as $2$ is invertible in
$K$, $a\in V_{\sv D}+V_{\sv E}+V_{\sv F}$. So $V_{\sv A}\le V_{\sv D}+V_{\sv E}+V_{\sv F}$, and then
$V_{\sv B}\le V_{\sv A}+V_{\sv D}$ and $V_{\sv C}\le V_{\sv A}+V_{\sv E}$ lie in
$V_{\sv D}+V_{\sv E}+V_{\sv F}$ as well, so $6=h(\sv{ABC})\le\dim(V_{\sv D}+V_{\sv E}+V_{\sv F})=
h(\sv{DEF})=5$, a contradiction.
\end{proof}

The configuration is the one of \cite[Section~6]{BlasiakKleinbergLubetzky2011}. For a vector space
$V=V_1\oplus V_2\oplus V_3$ over a field and a subspace $Y$ complementary to each sum of two
summands, Blasiak, Kleinberg and Lubetzky show that $\pi_{12}(Y)+\pi_{13}(Y)+\pi_{23}(Y)$ has
dimension $2\dim Y$ in characteristic $2$ and $3\dim Y$ otherwise, where $\pi_{jk}$ is the
projection onto $V_j\oplus V_k$ \cite[Lemma~6.2]{BlasiakKleinbergLubetzky2011}. Their conditional
even-characteristic inequality for seven subspaces indexed by the nonzero vectors of $\{0,1\}^3$
rests on this lemma \cite[Lemma~6.3]{BlasiakKleinbergLubetzky2011}, and its odd-characteristic
counterpart is \cite[Lemma~6.5]{BlasiakKleinbergLubetzky2011}.

Let $E$ be finite with $2E=0$ and take $E'=E$. The $2$-profile of $(K_i\times E)_i$ is the
sum of a $\GF2$-profile and a $\GF7$-profile, it is not a $\GF2$-profile, and it is not the
$2$-profile of any family of subspaces of a finite-dimensional vector space over a finite field.
Indeed, suppose that it were the $2$-profile of subspaces $U_i$ of a finite-dimensional vector space
$M$ over a finite field with $q$ elements. Its value $2$ at $\{\sv A\}$ gives $|M|=4\,|U_{\sv A}|$, so
$q^d=4$ with $d=\dim M-\dim U_{\sv A}\ge1$. Hence $q$ divides $4$, so $4=0$ and therefore $2=0$ in
the field, and $2x=0$ for every $x\in M$. Restricting scalars to $\GF2$ preserves the additive
subgroups $U_i$ and their indices, so the profile would be a $\GF2$-profile, contradicting
\cref{prop:seven-mixed}(i). By \cref{prop:seven-mixed}(ii), the profile is not the rank function of
seven subspaces of a finite-dimensional vector space over any division ring. A
bijection as in \cref{prop:three-six} for the seven subgroups $(K_i\times E)_i$ would give equal
intersection orders and hence, as equal intersection orders give equal profiles, a $\GF2$-profile,
contradicting \cref{prop:seven-mixed}(i); so six is the largest number of subgroups for which
\cref{prop:three-six} holds. For $\Wf\times E$ the statements of this paragraph up to this point,
with \cref{thm:six} in place of \cref{prop:three-six}, are \cref{thm:main}(v). For $W\times E$, by
\cref{thm:oddprimes} the prime $7$ can be replaced by any odd prime $q$, and by
\cref{prop:seven-mixed}(i) not by $2$. These seven observations form the subfamily of the example
that omits $\sv X$. For an odd prime $p$ and an abelian group $F$ with $pF=0$, by contrast, each
family of at most seven subgroups of $(\ZZ/p^2)^3\times F$ is mapped onto subspaces of
$(\GF p^3\times\GF p^3)\times F$ by one bijection (\cref{thm:oddseven}).
% Lean: seven_two_characteristics, seven_not_rank, six_sharp (P0006/SevenMixed.lean), thm_oddprimes (P0006Fields/Theorems.lean), Threshold.recoding_profile, Threshold.binary_of_counts (B0017/SevenSubgroups.lean), cor_recode (P0006/Charts.lean)

\subsection{Every odd prime field}\label{sec:oddfields}

In this subsection $E$ is an abelian group whose hypotheses are stated in each result,
$G_0=\ker\pi=\{(y,e)\in W\times E:\Lo y=0\}$ as in \cref{prop:split}, which has exponent $2$ if
$2E=0$, $\hat\iota$ is regarded as a homomorphism $\Wb\to G_0$, and $H\cap G_0$ is the family
$(H_x\cap G_0)_x$. Only Case~B2 of the proof of \cref{prop:three-seven} with $\rho(\ell)=0$ for
some line needs a new argument.

\subsubsection{One removed line}

For a line $\ell$ let $\rho_\ell$ be the function on the lines with $\rho_\ell(\ell)=0$ and
$\rho_\ell(\ell')=1$ for every line $\ell'\neq\ell$. Let $v_1,\dots,v_7\in\ZZ^3$ be $(0,1,1)$,
$(1,0,1)$, $(1,1,0)$, $(0,0,1)$, $(0,1,0)$, $(1,0,0)$, $(1,1,1)$. For a line $\ell$ let $\sigma_\ell$ be
the collineation with $(\sigma_\ell(1),\dots,\sigma_\ell(7))$ equal to $(1,2,3,4,5,6,7)$,
$(1,4,5,2,3,6,7)$, $(1,4,5,6,7,2,3)$, $(4,1,5,2,6,3,7)$, $(4,1,5,6,2,7,3)$, $(4,5,1,2,6,7,3)$ and
$(4,5,1,6,2,3,7)$ for $\ell=123$, $145$, $167$, $246$, $257$, $347$ and $356$, respectively; it maps
$\ell$ onto $123$. Put $v^\ell_x=v_{\sigma_\ell(x)}$.

\begin{lemma}[six-line models]\label{lem:sixline}
Let $\ell$ be a line.
\begin{enumerate}[label=(\alph*)]
\item For all labels $x<y<z$, the determinant $\det(v^\ell_x,v^\ell_y,v^\ell_z)$ vanishes if and
only if $z$ is $\rho_\ell$-accepted by $(x,y)$, and its absolute value is at most $2$.
\item For every prime $q\neq2$, the reductions of $v^\ell_1,\dots,v^\ell_7$ modulo $q$ form a
$\rho_\ell$-model over $\GF q$.
\end{enumerate}
\end{lemma}
% Lean: sixLineVectors, intDet, six_line_dets, castTriple, det_cast, cast_eq_zero, six_line_model (B0051/SixLineModels.lean), accept_comp (P0006/Collineations.lean)

\begin{proof}
(a) For $\ell=123$ this is a computation of the $35$ determinants with $x<y<z$: $z$ is
$\rho_{123}$-accepted by $(x,y)$ if and only if $\{x,y,z\}$ is a line other than $123$. As the
determinant is alternating and vanishes when two arguments agree, $\det(v_x,v_y,v_z)$ vanishes for
all labels $x\neq y$ and $z$ exactly when $z$ is $\rho_{123}$-accepted by $(x,y)$. For a line $\ell$,
$\rho_{123}^{\sigma_\ell}=\rho_\ell$, since $\sigma_\ell$ maps $\ell$ and no other line onto $123$, and
$\det(v^\ell_x,v^\ell_y,v^\ell_z)=\det(v_{\sigma_\ell(x)},v_{\sigma_\ell(y)},v_{\sigma_\ell(z)})$. By
\cref{lem:collineations}(b) this vanishes if and only if $z$ is $\rho_\ell$-accepted by $(x,y)$, for
all labels $x\neq y$ and $z$, and its absolute value is one of those for $\ell=123$.
(b) The determinant of the reductions is the reduction of the integer determinant, and a prime
$q\ge3$ divides no nonzero integer of absolute value at most $2$. By the proof of (a), for all labels
$x\neq y$ and $z$ the reduced determinant vanishes if and only if $z$ is $\rho_\ell$-accepted by
$(x,y)$.
\end{proof}

\subsubsection{Sections and retractions}

\begin{lemma}[sections]\label{lem:section}
Let $E$ be a finite abelian group with $2e=0$ for every $e\in E$, let $H$ be aligned, and let
$\zeta\colon\Wb\to G_0$ be a map with $\zeta(0)=0$ such that
\[
\hat\iota(u\ast v)+\zeta(u)+\zeta(v)+\zeta(u+v)\in H_x\cap G_0
\qquad\text{for every label }x\text{ and all }u,v\in P_x .
\]
Then $\Prof_2(H)$ is a $\GF2$-profile.
\end{lemma}
% Lean: embed, low_embed, embed_add, up_twice, kernelLift, kernel_twice, sectionEquiv, sectionEquiv_symm_apply, proj_sectionEquiv_symm, sectionEquiv_symm_add, sectionSubgroup, binary_of_section (B0051/Sections.lean)

\begin{proof}
Let $\psi\colon\Wb\to W$ send $u$ to the element of $W$ whose coordinates are the
coordinates $0$ or $1$ of $u$, read in $\ZZ/4$. Then $\Lo(\psi u)=u$, and
$\psi(u)+\psi(v)=\psi(u+v)+\iota(u\ast v)$ for all $u,v\in\Wb$, by the
addition of binary digits in \cref{lem:chart}(a). Define
\[
S\colon W\times E\to\Wb\times G_0,\qquad S(g)=\bigl(\pi g,\ g-(\psi(\pi g),0)+\zeta(\pi g)\bigr),
\]
whose second coordinate lies in $G_0$ because $\pi(g-(\psi(\pi g),0))=0$, and
$S'\colon\Wb\times G_0\to W\times E$, $S'(v,k)=(\psi(v),0)+k+\zeta(v)$. Since $G_0$ has exponent
$2$ and $\pi$ vanishes on $G_0$, the maps $S$ and $S'$ are inverse to each other. For
$y=(y_1,y_2)$ and $z=(z_1,z_2)$ in $\Wb\times G_0$ we have
\[
S'(y+z)=S'(y)+S'(z)+c(y_1,z_1),\qquad c(u,v)=\hat\iota(u\ast v)+\zeta(u)+\zeta(v)+\zeta(u+v),
\]
since $(\psi y_1,0)+(\psi z_1,0)=(\psi(y_1+z_1),0)+\hat\iota(y_1\ast z_1)$ and
$\hat\iota(y_1\ast z_1)$, $\zeta(y_1)$ and $\zeta(z_1)$ have order at most $2$.

For a label $x$ let $U_x=\{y\in\Wb\times G_0:S'(y)\in H_x\}$. It contains $0$, since
$\psi(0)=0$ and $\zeta(0)=0$. If $y,z\in U_x$, then $y_1=\pi S'(y)$ and $z_1=\pi S'(z)$ lie in
$\Sh(H_x)=P_x$, so $c(y_1,z_1)\in H_x$ by hypothesis and $S'(y+z)\in H_x$. As $\Wb\times G_0$ has
exponent $2$, $U_x$ is a subgroup. The bijection $S$ maps $H_x$ onto $U_x$ for every $x$, hence $H_s$
onto $U_s$ for every $s$ and $W\times E$ onto $\Wb\times G_0$, so $\Prof_2(H)=\Prof_2(U)$. A finite
group of exponent $2$ is a $\GF2$-vector space whose subgroups are subspaces.
\end{proof}

For the next proof we use the basis $(b_x,b'_x)$ of $P_x$ given, in the notation of
\cref{def:coords}, by
\begin{gather*}
(b_1,b'_1)=(2,4),\quad (b_2,b'_2)=(1,4),\quad (b_3,b'_3)=(3,4),\quad (b_4,b'_4)=(1,2),\\
(b_5,b'_5)=(2,5),\quad (b_6,b'_6)=(1,6),\quad (b_7,b'_7)=(3,5).
\end{gather*}
For a label $w$, the labels $x$ with $w\in P_x$ form the line $\{x:x\cdot w=0\}$ by
\cref{lem:fano}(b), and every line arises in this way from exactly one label $w$, its common
element.

\begin{proposition}[binary or retraction]\label{prop:dichotomy}
Let $E$ be a finite abelian group with $2e=0$ for every $e\in E$ and let $H$ be aligned. Then
$\Prof_2(H)$ is a $\GF2$-profile, or there is a homomorphism $\varpi\colon G_0\to\Wb$ with
$\varpi(\hat\iota(u))=u$ for every $u\in\Wb$ and $\varpi(k)\in P_x$ for every label $x$ and every
$k\in H_x\cap G_0$.
\end{proposition}
% Lean: solvable_or_separated (B0051/Duality.lean), binary_or_retraction, lift_mem, pairing, ortho_iff, pairing_add, pairing_off, pairing_unique, pairing_exists, scalar_dichotomy, off_plane, labelOf, basisPair, plane_triples, carry_self, carry_zero (B0051/Retraction.lean)

\begin{proof}
The group $G_0$ has exponent $2$, so it is a $\GF2$-vector space, and $K_x=H_x\cap G_0$ is a
subspace for every label $x$. If $u\in P_x=\Sh(H_x)$, choose $g=(y,e)\in H_x$ with $\Lo y=u$; then
$g+g=(\iota\,\Lo y,0)=\hat\iota(u)$, so $\hat\iota(u)\in K_x$.
% Lean: Threshold.double_mem (B0017/BinaryImage.lean)
Let $L$ be the linear map of $G_0^7$, indexed by the labels, with
$(L\gamma')_x=\sum_w\gamma'_w$, the sum over the three labels $w\in P_x$, and let
$t_x=\hat\iota(b_x\ast b'_x)$. Let $S$ be the sum of the image of $L$ and the subspace
$\prod_xK_x$ of $G_0^7$. Either $t\in S$, or there is a linear map $f\colon G_0^7\to\GF2$ that
vanishes on $S$ with $f(t)\neq0$.
% Lean: solvable_or_separated (B0051/Duality.lean)

Suppose first that $t\in S$, so that $t_x-(L\gamma')_x\in K_x$ for every $x$ for some
$\gamma'\in G_0^7$. Put $\zeta(0)=0$ and $\zeta(u)=\gamma'_u$
for $u\neq0$, and let $c(u,v)=\hat\iota(u\ast v)+\zeta(u)+\zeta(v)+\zeta(u+v)$. Let $x$ be a label
and $u,v\in P_x$. If $u=0$ then $c(u,v)=\zeta(v)+\zeta(v)=0$, and likewise if $v=0$. If $u=v$
then $c(u,v)=\hat\iota(u)$, since $u\ast u=u$, and this lies in $K_x$. Otherwise $u$, $v$ and
$u+v$ are the three nonzero elements of $P_x$, so $\zeta(u)+\zeta(v)+\zeta(u+v)=(L\gamma')_x$, and
\[
c(u,v)=\hat\iota\bigl(u\ast v+b_x\ast b'_x\bigr)+\bigl(t_x+(L\gamma')_x\bigr).
\]
A computation for the seven labels shows that $u\ast v+b_x\ast b'_x\in P_x$ for any two distinct
nonzero $u,v\in P_x$. So the first term lies in $K_x$, and the second is $t_x-(L\gamma')_x\in K_x$,
as $G_0$ has exponent $2$. Hence $\zeta$ satisfies the hypothesis of \cref{lem:section}, and
$\Prof_2(H)$ is a $\GF2$-profile.

Suppose now that $f$ is as in the second alternative. For a label $x$ let
$\lambda_x\colon G_0\to\GF2$ be $\lambda_x(k)=f(\delta_xk)$, where $\delta_xk$ has $k$ in the
coordinate $x$ and $0$ elsewhere. Then $\lambda_x$ vanishes on $K_x$, and
$\sum_x\lambda_x(t_x)=f(t)\neq0$. For a label $w$ and $k\in G_0$, the element $L(\delta_wk)$ has $k$
in the coordinates $x$ with $w\in P_x$ and $0$ elsewhere, so $f(L(\delta_wk))=0$ gives
$\sum_{x\in\ell}\lambda_x(k)=0$ for every line $\ell$ and every $k\in G_0$. For each label $x$ choose
$w_x\notin P_x$ and put $a_x=\lambda_x(\hat\iota(w_x))$. Then
$\lambda_x(\hat\iota(u))=a_x\,(x\cdot u)$ for every $u\in\Wb$: for $u\in P_x$ both sides vanish,
and for $u\notin P_x$ we have $u+w_x\in P_x$, since $P_x$ has index $2$, so
$\lambda_x(\hat\iota(u))=\lambda_x(\hat\iota(w_x))=a_x$ and $x\cdot u=1$. Hence
$\sum_{x\in\ell}a_x\,(x\cdot u)=0$ for every line $\ell$ and every $u\in\Wb$. A computation over the
$128$ functions $a$ from the labels to $\GF2$ shows that this forces $a=0$ or $a=1$ on every label.
If $a=0$, then $\lambda_x(t_x)=0$ for every $x$, which contradicts $\sum_x\lambda_x(t_x)\neq0$. So
$a=1$ and $\lambda_x(\hat\iota(u))=x\cdot u$ for all $x$ and $u$.

A computation shows that a function $g$ from the labels to $\GF2$ with $\sum_{x\in\ell}g(x)=0$ for
every line $\ell$ is of the form $g(x)=x\cdot v$ for some $v\in\Wb$, and $v$ is unique, since the
labels span $\Wb$. For $k\in G_0$ let $\varpi(k)$ be the element $v$ with $\lambda_x(k)=x\cdot v$ for
every $x$. By the uniqueness and the additivity of the $\lambda_x$, the map $\varpi$ is a
homomorphism, and $\varpi(\hat\iota(u))=u$ because $\lambda_x(\hat\iota(u))=x\cdot u$. For
$k\in K_x$ we have $x\cdot\varpi(k)=\lambda_x(k)=0$, that is, $\varpi(k)\in P_x$.
\end{proof}

\begin{lemma}[splitting off the Fano rank function]\label{lem:kernelsplit}
Let $E$ be a finite abelian group with $2e=0$ for every $e\in E$, let $H$ be aligned and let
$\varpi$ be as in \cref{prop:dichotomy}. Then for every set $s$ of labels
\[
\Prof_2(H\cap G_0)(s)=r_1(s)+\Prof_2(H\cap\ker\varpi)(s),
\]
where $H\cap\ker\varpi$ is the family of the subgroups $H_x\cap G_0\cap\ker\varpi$ of $\ker\varpi$.
\end{lemma}
% Lean: kernel_profile_split (B0051/Retraction.lean), logIndex_add_of_card, logIndex_of_card (B0051/LogIndex.lean)

\begin{proof}
Write $K_s=\bigcap_{x\in s}(H_x\cap G_0)$ and $K'_s=K_s\cap\ker\varpi$, and let $Q_s$ be the set of
$v\in\Wb$ with $v\in P_x$ for every $x\in s$. The map $k\mapsto(\varpi(k),\,k-\hat\iota(\varpi(k)))$
is a bijection $K_s\to Q_s\times K'_s$ with inverse $(v,k')\mapsto\hat\iota(v)+k'$. Indeed
$\varpi(k)\in Q_s$ by the choice of $\varpi$, $\hat\iota(v)\in K_s$ for $v\in Q_s$ as in the proof of
\cref{prop:dichotomy}, so $k-\hat\iota(\varpi(k))$ lies in $K_s$, and it lies in $\ker\varpi$ since
$\varpi\hat\iota$ is the identity. By \cref{lem:fano}(f), $|K_s|=2^{3-r_1(s)}|K'_s|$. For
$s=\emptyset$ this reads $|G_0|=8\,|\ker\varpi|$, and taking logarithms gives the identity.
\end{proof}

\subsubsection{Rank functions in dimension six}

\begin{table}[ht]
\centering
\small
\caption{Representatives $\rho_0,\dots,\rho_7$ of the functions $\rho$ with $\rho(\ell)=0$ for at
least two lines $\ell$, given by the lines with $\rho_j(\ell)=1$, and the field over which
$r_{\rho_j}+r_1$ is realised in the proof of \cref{prop:ranksix}. For $j\ge4$ the last column lists
the offsets $o^j_1,\dots,o^j_7\in\Wb$ in the notation of \cref{def:coords}.}\label{tab:orbits}
\begin{tabular}{@{}clll@{}}
\toprule
$j$ & lines with $\rho_j=1$ & field & data\\
\midrule
$0$ & none & $\GF q$ & \cref{tab:ranksix}\\
$1$ & $123,145$ & $\GF q$ & \cref{tab:ranksix}\\
$2$ & $246,257,347,356$ & $\GF q$ & \cref{tab:ranksix}\\
$3$ & $167,257,347,356$ & $\GF q$ & \cref{tab:ranksix}\\
$4$ & $123$ & $\GF2$ & $0,0,0,0,2,3,1$\\
$5$ & $123,145,167$ & $\GF2$ & $0,0,0,0,0,1,1$\\
$6$ & $123,145,246$ & $\GF2$ & $0,0,0,0,0,2,1$\\
$7$ & all lines except $123,145$ & $\GF2$ & $0,0,4,0,2,0,0$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\small
\caption{Integer vectors $Y_{x,0},Y_{x,1}\in\ZZ^6$ for $\rho_0,\dots,\rho_3$ and $x=3,5,6$. For the
other labels they do not depend on $j$: with $e_1,\dots,e_6$ the standard basis,
$Y_{1,c}=e_{1+c}$, $Y_{2,c}=e_{3+c}$, $Y_{4,c}=e_{5+c}$ for $c=0,1$, $Y_{7,0}=e_1+e_3+e_5$ and
$Y_{7,1}=e_2+e_4+e_6$.}\label{tab:ranksix}
\begin{tabular}{@{}cccccc@{}}
\toprule
$x$ & & $\rho_0$ & $\rho_1$ & $\rho_2$ & $\rho_3$\\
\midrule
$3$ & $Y_{3,0}$ & $(1,0,0,1,0,0)$ & $(1,0,0,1,0,0)$ & $(1,0,1,0,0,0)$ & $(1,0,1,0,0,0)$\\
    & $Y_{3,1}$ & $(0,1,1,0,0,2)$ & $(0,1,1,0,0,0)$ & $(0,1,0,1,0,2)$ & $(0,1,0,1,0,2)$\\
$5$ & $Y_{5,0}$ & $(1,0,0,0,0,1)$ & $(1,0,0,0,0,-1)$ & $(1,0,0,1,1,0)$ & $(1,0,0,1,1,0)$\\
    & $Y_{5,1}$ & $(0,1,0,2,1,0)$ & $(0,1,0,0,1,2)$ & $(0,1,0,0,0,1)$ & $(0,1,0,0,0,1)$\\
$6$ & $Y_{6,0}$ & $(1,1,1,0,0,1)$ & $(0,0,1,0,0,-1)$ & $(0,0,1,0,-1,1)$ & $(2,1,1,0,1,0)$\\
    & $Y_{6,1}$ & $(1,1,0,1,1,0)$ & $(2,2,0,1,1,2)$ & $(0,0,0,1,0,1)$ & $(0,0,0,1,0,1)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[rank functions in dimension six]\label{prop:ranksix}
Let $q$ be a prime with $q\neq2$ and let $\rho$ be a function on the lines with values in $\{0,1\}$
such that $\rho(\ell)=0$ for at least two lines $\ell$. Then the function $r_\rho+r_1$ on the sets
of labels is a $\GF2$-profile or a $\GF q$-profile.
\end{proposition}
% Lean: rankSum_representable, orbit_representable, representable_of_certificates, rankSum_map, bitsOf_surjective (B0051/RankRepresentations.lean), fanoRank_map (B0051/FanoRank.lean), pointMap, lineMap, representative, collineation, pointMap_injective, lineMap_surjective, image_line, orbit_cover (B0051/Collineations.lean), orbitRepresentative, rankSum_le, IsRankCertificate, kernelSet, two_unit, card_of_certificate, fanoRank_large, fanoRank_triangle, triangle_inside (B0051/IntegerCertificates.lean), card_common_kernel, card_vanishing, card_upper, card_lower, sum_comb, sum_regroup (B0051/KernelCard.lean), offset, binaryForm, binary_counts, binary_representable (B0051/BinaryModels.lean), Uniform.model, Uniform.certificates (B0051/Uniform.lean), TwoLines.model, TwoLines.certificates (B0051/TwoLines.lean), PencilComplement.model, PencilComplement.certificates (B0051/PencilComplement.lean), TriangleComplement.model, TriangleComplement.certificates (B0051/TriangleComplement.lean)

\begin{proof}
We use the notation $\rho^\sigma$ of \cref{lem:collineations}.

We first reduce to eight functions. A computation gives $52$ collineations such that for every
$\rho$ with $\rho(\ell)=0$ for at least two lines there are a collineation $\sigma$ among them and a
function $\rho_j$ of \cref{tab:orbits} with $\rho=\rho_j^\sigma$. For a collineation $\sigma$, a function
$\rho'$ on the lines and a set $s$ of labels we have $|\sigma(s)|=|s|$, and $\sigma(s)\subseteq\sigma(\ell)$
if and only if $s\subseteq\ell$, while every line is $\sigma(\ell)$ for a line $\ell$. Hence
$r_{\rho'}(\sigma(s))=r_{\rho'^\sigma}(s)$, and in particular $r_1(\sigma(s))=r_1(s)$. So
$(r_\rho+r_1)(s)=(r_{\rho_j}+r_1)(\sigma(s))$ for every $s$, and it suffices to treat $\rho=\rho_j$ for
$j=0,\dots,7$, as relabelling the index set by a bijection carries $\ZZ/p$-profiles to
$\ZZ/p$-profiles (replace $U_x$ by $U_{\sigma(x)}$).
% Lean: Threshold.linear_pull (B0017/SevenSubgroups.lean)

Let $j\in\{4,5,6,7\}$ and let $o^j_x$ be the offsets of
\cref{tab:orbits}. For a label $x$ let $U_x\le\Wb\times\Wb$ be the kernel of the homomorphism
$(m_1,m_2)\mapsto(x\cdot m_1+o^j_x\cdot m_2,\ x\cdot m_2)$ to $\GF2^2$. A computation over the
$4\cdot128$ cases shows that $|U_s|=2^{6-(r_{\rho_j}+r_1)(s)}$ for every set $s$ of labels. As
$|\Wb\times\Wb|=2^6$, this gives $\Prof_2(U)=r_{\rho_j}+r_1$, a $\GF2$-profile.

For $\rho_0,\dots,\rho_3$ we use a count of common kernels. Let $R$ be a finite commutative ring, $J$ a finite set,
$A_t\in R^6$ for $t\in J$, $0\le r\le6$, $P$ and $D$ matrices in $R^{6\times6}$ with rows
$P_1,\dots,P_6$, vectors $C_t\in R^6$ for $t\in J$ and $e$ a unit of $R$, and write
$m\cdot a=\sum_km_ka_k$. Suppose that (1) $P_i\cdot A_t=0$ for all $i>r$ and $t\in J$, (2)
$\sum_kP_{ik}D_{ki'}=\delta_{ii'}$ for all $i,i'>r$, and (3)
$\sum_{t\in J}(P_i\cdot A_t)\,C_{ti'}=e\,\delta_{ii'}$ for all $i,i'\le r$. Then
$N=\{m\in R^6:m\cdot A_t=0\text{ for every }t\in J\}$ has $|R|^{6-r}$ elements. Indeed, for $y\in R^6$
with $y_i=0$ for $i\le r$ the vector $\phi(y)=\sum_iy_iP_i$ lies in $N$ by (1), and
$\sum_k\phi(y)_kD_{ki'}=y_{i'}$ for $i'>r$ by (2), so $\phi$ is injective and $|N|\ge|R|^{6-r}$. Let
$g\colon R^6\to R^6$ be the additive map with $g(m)_{i'}=\sum_{t\in J}(m\cdot A_t)C_{ti'}$ for $i'\le r$
and $g(m)_{i'}=0$ for $i'>r$. It vanishes on $N$, and for $z\in R^6$ with $z_i=0$ for $i>r$ the
vector $\phi'(z)=\sum_ie^{-1}z_iP_i$ satisfies $g(\phi'(z))=z$ by (3). Hence $(m,z)\mapsto m+\phi'(z)$
is injective on pairs of such $z$ and $m\in N$, as $g$ recovers $z$ from $m+\phi'(z)$. So
$|N|\,|R|^r\le|R|^6$, and $|N|=|R|^{6-r}$.

Now let $j\in\{0,1,2,3\}$, let $Y_{x,0},Y_{x,1}\in\ZZ^6$ be the
vectors of \cref{tab:ranksix} for $\rho_j$, and for a label $x$ let
\[
U_x=\{m\in\GF q^6:m\cdot Y_{x,0}=m\cdot Y_{x,1}=0\},
\]
where the entries of $Y_{x,c}$ are read modulo $q$. For each of the $64$ sets $s$ of at most three
labels, a computation gives integer matrices $P$ and $D$, integer vectors $C_{x,c}$ and an
exponent $a(s)\ge0$ such that (1) to (3) hold over $\ZZ$ for the vectors $A_{(x,c)}=Y_{x,c}$ with
$(x,c)\in s\times\{0,1\}$, with $r=(r_{\rho_j}+r_1)(s)$ and $e=2^{a(s)}$. Reduced modulo $q$, they
hold over $\GF q$, where $2^{a(s)}$ is a unit because $q\neq2$, and the count gives
$|U_s|=q^{6-(r_{\rho_j}+r_1)(s)}$. A set $s$ of at least four labels lies on no line, since lines
have three labels, so $r_{\rho_j}(s)=r_1(s)=3$. A computation shows that it contains a set $s'$ of
three labels that lies on no line, and then $r_{\rho_j}(s')=r_1(s')=3$, so $U_{s'}=0$ by what was just
shown, and $U_s\le U_{s'}$ gives $|U_s|=1=q^{6-(r_{\rho_j}+r_1)(s)}$. As $|\GF q^6|=q^6$, we obtain
$\Prof_q(U)=r_{\rho_j}+r_1$, a $\GF q$-profile.
\end{proof}

\subsubsection{Proof of \texorpdfstring{\cref{thm:oddprimes}}{the theorem for odd primes}}

\begin{proof}[Proof of \cref{thm:oddprimes}]
Let $q$ be an odd prime, $E$ a finite abelian group with $2e=0$ for every $e\in E$, $n\le7$ and
$H_1,\dots,H_n$ subgroups of $W\times E$. We follow the proof of \cref{prop:three-seven}. In Case~A the
profile is a $\GF2$-profile. In Case~B we may assume that $H$ is aligned, since relabelling the
index set by a bijection carries $(2,q)$-profiles to $(2,q)$-profiles with the same proof as for
$(2,7)$-profiles.
% Lean: mixed_pull_over (B0051/Main.lean)
In Case~B1 the profile is a $\GF2$-profile by \cref{prop:vacant}. In Case~B2 let $\rho$ be the
retention of $H$ and let $f=\Prof_2(H\cap G_0)$, a $\GF2$-profile as $G_0$ has exponent $2$.

If $\rho=1$ on every line, \cref{prop:models} gives a $\rho$-model over $\GF2$, and
\cref{prop:split} writes $\Prof_2(H)=f+g$ with $g$ a $\GF2$-profile.

If $\rho(\ell)=0$ for exactly one line $\ell$, then $\rho=\rho_\ell$, \cref{lem:sixline}(b) gives a
$\rho$-model over $\GF q$, and \cref{prop:split} writes $\Prof_2(H)=f+g$ with $g$ a
$\GF q$-profile.

If $\rho(\ell)=0$ for at least two lines, we apply \cref{prop:dichotomy}. If $\Prof_2(H)$ is a
$\GF2$-profile we are done. Otherwise let $\varpi$ be as there. For every set $s$ of labels,
$|H_s|=|\Sh(H_s)|\cdot|(H\cap G_0)_s|$ as in the proof of \cref{prop:split}, and
$|\Sh(H_s)|=2^{3-r_\rho(s)}$ by \cref{lem:fano}(d). Taking logarithms as in the proof of
\cref{lem:kernelsplit}, $\Prof_2(H)=r_\rho+\Prof_2(H\cap G_0)$, and \cref{lem:kernelsplit} gives
\[
\Prof_2(H)=\Prof_2(H\cap\ker\varpi)+(r_\rho+r_1).
\]
The group $\ker\varpi\le G_0$ has exponent $2$, so the first summand is a $\GF2$-profile, and by
\cref{prop:ranksix} the second is a $\GF2$-profile or a $\GF q$-profile. In every case
$\Prof_2(H)$ is a $(2,q)$-profile.
\end{proof}

\section{Four-factor classification}\label{sec:fourcharts}

In this section we use \cref{def:coords} with $n=4$, so that $\Wf=(\ZZ/4)^4$ and $V=\GF2^4$, and we
put $G=\Wf\times E$, where $E$ is an abelian group. The hypothesis $2e=0$ for every $e\in E$ and the
finiteness of $E$ are stated in each result that uses them.

The proof of \cref{prop:three-six} rests on two properties of $(\ZZ/4)^3$: the carry term of a
chart leaves the span of its two arguments only when these span one particular plane
(\cref{lem:defect}), and there are only seven planes, so that the shadows of at most six subgroups miss at least one of them.
With four copies the reduction modulo $2$ has $35$ subgroups of order $4$, and the coordinatewise
carry $(e_1+e_2)\ast(e_1+e_3)$ does not lie in $\{0,e_1+e_2,e_1+e_3,e_2+e_3\}$.
% Lean: card_subgroups, four_copies (P0006/SubgroupCount.lean)
We therefore allow an arbitrary correction $\alpha$ of the high digits, and we replace the count of
planes by a finite certificate on the subgroups of order $4$ and $8$ of $V$, taken up to a linear
change of coordinates.

\subsection{Charts}

\begin{lemma}[charts on four factors]\label{lem:fourchart}
Let $\alpha\colon V\to V$ be a map.
\begin{enumerate}[label=(\roman*)]
\item The chart $\kappa_\alpha$ is a bijection with inverse
$((u,h),e)\mapsto([u]+\iota(h+\alpha(u)),e)$.
\item For all $u,v\in V$ we have $\theta_\alpha(u,v)=\theta_\alpha(v,u)$. If $\alpha(0)=0$, then
$\theta_\alpha(0,v)=0$ and $\theta_\alpha(u,u)=u$ for all $u,v\in V$, and every subgroup $P\le V$
with $|P|\le2$ is $\alpha$-compatible. The subgroup $V$ is $\alpha$-compatible.
\item Suppose that $2e=0$ for every $e\in E$, and let $H\le G$. Then $\hat\iota(u)\in H$ for every
$u\in\Sh(H)$. If moreover $\alpha(0)=0$ and $\Sh(H)$ is $\alpha$-compatible, then $\kappa_\alpha(H)$
is a subgroup of $(V\times V)\times E$.
\item Suppose that $2e=0$ for every $e\in E$ and $\alpha(0)=0$, let $I$ be a set and let
$(H_i)_{i\in I}$ be subgroups of $G$ such that $\Sh(H_i)$ is $\alpha$-compatible for every $i\in I$.
Then there are a $\GF2$-vector space structure on $(V\times V)\times E$, a bijection
$f\colon G\to(V\times V)\times E$ and subspaces $U_i$ of $(V\times V)\times E$ such that
$f(x)\in U_i$ if and only if $x\in H_i$, for every $i\in I$ and every $x\in G$.
\end{enumerate}
\end{lemma}
% Lean: FourFactors.chartEquiv, FourFactors.double_mem, FourFactors.chartImage, FourFactors.linearizable_of_compatible (B0145/FourFactors/Digits.lean), FourFactors.compatible_top, FourFactors.compatible_of_card_le_two, FourFactors.defect_comm, FourFactors.defect_self, FourFactors.defect_zero_left (B0145/FourFactors/Subspaces.lean)

\begin{proof}
(i) By \cref{lem:chart}(a), $\Lo([u]+\iota h')=u$ and $\Hi([u]+\iota h')=h'$ for $u,h'\in V$, so the
given map followed by $\kappa_\alpha$ sends $((u,h),e)$ to $((u,h+\alpha(u)+\alpha(u)),e)=((u,h),e)$;
and since $[\Lo y]+\iota(\Hi y)=y$, it is also a left inverse.

(ii) This follows from the definition: $\theta_\alpha(0,v)=\alpha(v)+\alpha(0)+\alpha(v)$ and
$\theta_\alpha(u,u)=u+\alpha(0)+\alpha(u)+\alpha(u)$. If $|P|\le2$, any two elements $u,v\in P$
satisfy $u=0$, $v=0$ or $u=v$, so $\theta_\alpha(u,v)\in\{0,u,v\}\subseteq P$.

(iii) Take $x=(y,e)\in H$ with $\Lo y=u$. Then $x+x=(2y,2e)=(\iota u,0)=\hat\iota(u)$ lies in
$H$ by \cref{lem:chart}(a). The image $\kappa_\alpha(H)$ contains $\kappa_\alpha(0)=((0,\alpha(0)),0)=0$.
For $x,x'\in H$ we have $\pi x,\pi x'\in\Sh(H)$, hence $\theta_\alpha(\pi x,\pi x')\in\Sh(H)$ by
compatibility and $\hat\iota\,\theta_\alpha(\pi x,\pi x')\in H$, so that
$\kappa_\alpha(x)+\kappa_\alpha(x')\in\kappa_\alpha(H)$ by \cref{lem:chart}(b). Every element of
$(V\times V)\times E$ is its own negative, so $\kappa_\alpha(H)$ is a subgroup.

(iv) The group $(V\times V)\times E$ has exponent $2$, so it is a $\GF2$-vector space under its
addition and its subgroups are its subspaces. Take $f=\kappa_\alpha$ and $U_i=\kappa_\alpha(H_i)$, which
are subgroups by (iii); the equivalence holds because $\kappa_\alpha$ is injective.
\end{proof}

\subsection{Changes of coordinates}

\begin{lemma}[lifting a change of basis]\label{lem:fourlift}
Let $A$ be an additive automorphism of $V$, that is, an element of $\mathrm{GL}(V)$. Let
$A^\circ\colon\Wf\to\Wf$ be the map $A^\circ(y)=\sum_{k=1}^4y_k[Ae_k]$, where $y_k\in\ZZ/4$ acts on
$\Wf$ by multiplication, and let $\hat A=A^\circ\times\mathrm{id}_E\colon G\to G$. For $H\le G$
we write $\hat AH=\hat A(H)$.
\begin{enumerate}[label=(\roman*)]
\item The map $\hat A$ is an additive automorphism of $G$ with $\pi(\hat Ax)=A(\pi x)$ for
every $x\in G$. Consequently $\Sh(\hat AH)=A(\Sh H)$, and $\hat Ax\in \hat AH$ if and only if
$x\in H$, for every $H\le G$ and $x\in G$.
\item Let $I$ be a set and $(H_i)_{i\in I}$ subgroups of $G$. If there are a $\GF2$-vector space
structure on $(V\times V)\times E$, a bijection $f\colon G\to(V\times V)\times E$ and subspaces
$U_i$ with $f(x)\in U_i\Leftrightarrow x\in \hat AH_i$ for all $i$ and $x$, then there are such a structure, a bijection and subspaces with $x\in H_i$ in place of $x\in\hat AH_i$.
\item Let $\Gamma,\Gamma'$ be finite abelian groups, $\varepsilon\colon\Gamma\to\Gamma'$ an additive
isomorphism, $p\ge1$ an integer, $I$ a set and $(H_i)_{i\in I}$ subgroups of $\Gamma$. Then
$\Prof_p(\varepsilon(H))=\Prof_p(H)$, where $\varepsilon(H)=(\varepsilon(H_i))_{i\in I}$.
\item Let $E$ be finite, $n\in\NN$ and $H_1,\dots,H_n$ subgroups of $G$. If
$\Prof_2(\hat AH_1,\dots,\hat AH_n)$ is a $(2,7)$-profile, then so is $\Prof_2(H)$. If
$\tau\colon\{1,\dots,7\}\to\{1,\dots,n\}$ is a bijection and $\Prof_2(H_{\tau(1)},\dots,H_{\tau(7)})$
is a $(2,7)$-profile, then so is $\Prof_2(H)$.
\end{enumerate}
\end{lemma}
% Lean: FourFactors.liftEquiv, FourFactors.autEquiv, FourFactors.proj_autEquiv, FourFactors.transport, FourFactors.reduction_transport, FourFactors.mem_transport, FourFactors.linearizable_of_transport, FourFactors.logIndex_map (B0145/FourFactors/Lift.lean), FourFactors.mixed_transport, FourFactors.mixed_relabel (B0145/FourFactors/Assembly.lean)

\begin{proof}
The map $A^\circ$ is additive. For $a\in\ZZ/4$, $b\in\{0,1\}$ and $c\in V$ we have
$\Lo(a[c])=\Lo(a)c$ and $2b[c]=\iota(bc)$ in each coordinate. Hence
$\Lo(A^\circ y)=\sum_k\Lo(y_k)Ae_k=A(\Lo y)$ and $A^\circ(\iota v)=\iota(Av)$ for $y\in\Wf$ and $v\in V$.
If $A^\circ y=0$, then $A(\Lo y)=0$, so $\Lo y=0$ and $y=\iota(\Hi y)$ by \cref{lem:chart}(a); then
$\iota(A\Hi y)=0$, and as $\iota$ and $A$ are injective, $\Hi y=0$ and
$y=0$. So $A^\circ$ is injective, hence bijective because $\Wf$ is finite, and $\hat A$ is an
additive automorphism of $G$, also when $E$ is infinite. The identity $\pi\circ\hat A=A\circ\pi$
gives $\Sh(\hat AH)=\pi(\hat AH)=A(\pi H)$, and injectivity of $\hat A$ gives the
membership equivalence. Part (ii) follows from (i): the same structure, the bijection $f\circ\hat A$ and the same $U_i$
serve, since $f(\hat Ax)\in U_i$ if and only if $\hat Ax\in \hat AH_i$.

For (iii), $\varepsilon$ restricts to a bijection from $H_s$ onto $\bigcap_{i\in s}\varepsilon(H_i)$ for every finite
$s\subseteq I$, and $|\Gamma|=|\Gamma'|$, so both profiles take the same values. The first
assertion of (iv) is (iii) for $\varepsilon=\hat A$ and $p=2$. For the second, the profile of
$(H_{\tau(k)})_k$ at $\tau^{-1}(s)$ equals $\Prof_2(H)(s)$ for every $s\subseteq\{1,\dots,n\}$.
If $\Prof_2(H_{\tau(1)},\dots,H_{\tau(7)})$ is $\Prof_2(U)$, or $\Prof_2(U)+\Prof_q(U')$ with
$q\in\{2,7\}$, for subspaces $U_k$, $U'_k$, then the families $(U_{\tau^{-1}(i)})_i$ and
$(U'_{\tau^{-1}(i)})_i$ represent $\Prof_2(H)$ in the same way, since relabelling the index set by a
bijection carries $\ZZ/p$-profiles and $(2,7)$-profiles to profiles of the same kind.
\end{proof}

\subsection{The fifty subspaces}

We code $v\in V$ by the integer $c(v)=v_1+2v_2+4v_3+8v_4\in\{0,\dots,15\}$ of \cref{def:coords}, so
that addition in $V$ is the bitwise exclusive or and $\ast$ is the bitwise conjunction, and a subset
$S\subseteq V$ by its \emph{mask} $\sum_{v\in S}2^{c(v)}$, a $16$-bit integer. We write
$P[0],\dots,P[49]$ for the subgroups of $V$ of order $4$ or $8$, counting from $0$ in increasing
order of their masks (\cref{lem:fiftyplanes}(i), (iii)).

\begin{lemma}[the fifty subspaces]\label{lem:fiftyplanes}
\begin{enumerate}[label=(\roman*)]
\item Each $P[j]$ is a subgroup of $V$, and $P[j]\neq P[j']$ for $j\neq j'$.
\item For each $j$, either $P[j]=\{0,u,v,u+v\}$ for some nonzero $u\neq v$ in $V$, or
$P[j]=\{0,u,v,u+v,w,u+w,v+w,u+v+w\}$ for some nonzero $u\neq v$ and some
$w\notin\{0,u,v,u+v\}$.
\item Every subgroup $P\le V$ satisfies $|P|\le2$, $|P|=4$, $|P|=8$ or $P=V$. The group $V$ has
$35$ subgroups of order $4$ and $15$ of order $8$, and every subgroup of order $4$ or $8$ equals
$P[j]$ for some $j$.
\item For every $A\in\mathrm{GL}(V)$ and every $j$ there is a unique index $Aj$ with
$P[Aj]=A(P[j])$, and $(BA)j=B(Aj)$ and $A^{-1}(Aj)=j$ for $A,B\in\mathrm{GL}(V)$.
\item Let $I$ be a set, $(H_i)_{i\in I}$ subgroups of $G$, and
$Y(H)=\{j:\Sh(H_i)=P[j]\text{ for some }i\in I\}$. If $I$ is finite, then $|Y(H)|\le|I|$.
\item Let $(d_1,\dots,d_7)=(7,14,24,25,31,32,34)$. Then $P[d_i]=\{v\in V:n_i\cdot v=0\}$ for
$(n_1,\dots,n_7)=(e_4,e_3,e_2,e_2+e_3+e_4,e_1,e_1+e_3+e_4,e_1+e_2+e_4)$, so that $|P[d_i]|=8$ and
every element of $P[7]$ has fourth coordinate $0$; moreover $P[27]=\Spn{e_1+e_2+e_3,e_1+e_4}$,
$P[28]=\Spn{e_3,e_2+e_4}$ and $P[30]=\Spn{e_2,e_3+e_4}$; and
$2^{|J|}\cdot\bigl|\bigcap_{i\in J}P[d_i]\bigr|\le128$ for every $J\subseteq\{1,\dots,7\}$, where the
intersection over $J=\emptyset$ is $V$.
\end{enumerate}
\end{lemma}
% Lean: FourFactors.planes, FourFactors.code, FourFactors.maskOf, FourFactors.sub, FourFactors.sub_injective, FourFactors.planes_distinct, FourFactors.sub_spanned, FourFactors.eq_sub_of_card, FourFactors.card_cases, FourFactors.act, FourFactors.sub_act, FourFactors.act_eq, FourFactors.act_trans, FourFactors.act_symm, FourFactors.code_add, FourFactors.code_carry, FourFactors.mem_sub (B0145/FourFactors/Subspaces.lean), FourFactors.fanoIndices (B0145/FourFactors/Assembly.lean), FourFactors.hyperplanes, FourFactors.card_sub, FourFactors.hyperplanes_card, FourFactors.hyperplanes_bound (B0145/FourFactors/TypeThree.lean), FourFactors.low_mem_seven (B0145/FourFactors/TypeOne.lean), FourFactors.reductionIndices, FourFactors.mem_reductionIndices, FourFactors.card_reductionIndices (B0145/FourFactors/Six.lean), card_subgroups, four_copies (P0006/SubgroupCount.lean), planes_ordered, card_order_eight, hyperplane_normals, fano_planes (P0006Four/Planes.lean)

\begin{proof}
The order of a subgroup $P\le V$ divides $|V|=16$. If $|P|=4$, choose $u\in P\setminus\{0\}$ and
$v\in P\setminus\{0,u\}$; the four elements $0,u,v,u+v$ of $P$ are distinct, so they are all of $P$.
If $|P|=8$, choose further $w\in P\setminus\{0,u,v,u+v\}$; the eight sums of subsets of $\{u,v,w\}$
are distinct elements of $P$, so they are all of $P$. Conversely, each set of these two forms is
closed under addition and contains $0$, hence is a subgroup, since every element of $V$ is its own
negative. An ordered pair $(u,v)$ as in (ii) can be chosen in $15\cdot14$ ways, and each subgroup of
order $4$ arises from $3\cdot2$ of them, which gives $35$ subgroups of order $4$. A subgroup of
order $8$ is the kernel of exactly one nonzero linear form $V\to\GF2$, and the kernel of each of the
$15$ nonzero forms has order $8$. Parts (i), (ii) and (iii) follow from the definition of $P[j]$.

For (iv), write $P[j]$ as in (ii). Then $A(P[j])$ is the corresponding set for $Au,Av$ (and $Aw$),
which satisfy the same conditions because $A$ is injective and additive, so $A(P[j])=P[j']$ for
some $j'$ by (iii), and $j'$ is unique by (i). The identities $(BA)j=B(Aj)$ and
$A^{-1}(Aj)=j$ follow from uniqueness, since $(BA)(P[j])=B(A(P[j]))$. For (v), choose for every
$i$ with $\Sh(H_i)\in\{P[0],\dots,P[49]\}$ the unique $j$ with $\Sh(H_i)=P[j]$, and $0$ for the
other $i$. The image of this map contains $Y(H)$ and has at most $|I|$ elements.

Part (vi) is a finite check over the fifty masks, the sixteen elements of $V$ and the $128$ sets $J$.
\end{proof}

\subsection{The finite cover}

A set $Z\subseteq\{0,\dots,49\}$ is \emph{chartable} if there is a map $\alpha\colon V\to V$ with
$\alpha(0)=0$ such that $P[j]$ is $\alpha$-compatible for every $j\in Z$. For $A\in\mathrm{GL}(V)$ we
write $AZ=\{Aj:j\in Z\}$. Put
\[
F=\{7,14,24,25,27,28,30\},\qquad D=\{7,14,24,25,31,32,34\}.
\]

\begin{proposition}[cover and alternatives]\label{prop:fourcover}
\begin{enumerate}[label=(\roman*)]
\item For every $Z\subseteq\{0,\dots,49\}$ with $|Z|\le6$ there is $A\in\mathrm{GL}(V)$ such that
$AZ$ is chartable.
\item For every $Z\subseteq\{0,\dots,49\}$ with $|Z|=7$ there is $A\in\mathrm{GL}(V)$ such that at
least one of the following holds:
\begin{enumerate}[label=(\alph*)]
\item $AZ$ is chartable;
\item there is $B\in\mathrm{GL}(V)$ such that for every $j\in AZ$ the subspace $B(P[j])$ is
contained in $P[7]$ or contains $e_4$;
\item $AZ=F$;
\item $AZ=D$.
\end{enumerate}
\end{enumerate}
\end{proposition}
% Lean: FourFactors.CertificateValid, FourFactors.cover_all, FourFactors.small_chartable, FourFactors.seven_cases (B0145/FourFactors/Classify.lean), FourFactors.certificateValid (B0145/FourFactors/CertificateCheck.lean), FourFactors.repCount, FourFactors.rep, FourFactors.repValid, FourFactors.card_rep, FourFactors.coverValid, FourFactors.coverValid_sound, FourFactors.entry_sound, FourFactors.mem_map_columnEquiv, FourFactors.chartValid, FourFactors.compatible_of_pairsValid, FourFactors.sevenValid, FourFactors.normalForm_sound, FourFactors.Chartable, FourFactors.NormalFormSeven, FourFactors.fanoWord, FourFactors.hyperplaneWord, FourFactors.chart_sound, FourFactors.seven_sound (B0145/FourFactors/Certificate.lean), FourFactors.fanoIndices, FourFactors.wordSet_fano, FourFactors.wordSet_hyperplanes (B0145/FourFactors/Assembly.lean), FourFactors.hyperplanes (B0145/FourFactors/TypeThree.lean)

\begin{proof}
The proof is a finite certificate together with an induction on $|Z|$. Let $N_0,\dots,N_7$ be the
numbers
\[
1,\quad 2,\quad 5,\quad 18,\quad 73,\quad 311,\quad 1447,\quad 6924 .
\]
The certificate consists of the following data, and each stated property of the data is verified by
a finite computation.
\begin{enumerate}[label=(C\arabic*)]
\item Rows. Put $R_{0,0}=\emptyset$. For $1\le k\le7$ and $r<N_k$ the row $R_{k,r}$ is a subset of
$\{0,\dots,49\}$ with $k$ elements, given by its elements in strictly increasing order.
\item Extensions. For $1\le k\le7$, every $x<N_{k-1}$ and every $j\in\{0,\dots,49\}\setminus
R_{k-1,x}$, an index $r<N_k$ and an element $A\in\mathrm{GL}(V)$ with
$A(R_{k-1,x}\cup\{j\})=R_{k,r}$, where $A$ acts on indices as in \cref{lem:fiftyplanes}(iv).
\item Charts. For every $r<N_6$ a map $\alpha\colon V\to V$ with $\alpha(0)=0$ such that $P[t]$ is
$\alpha$-compatible for every $t\in R_{6,r}$.
\item Tags. For every $r<N_7$ a tag in $\{0,1,2,3\}$. Tag $0$ comes with a map $\alpha$ as in (C3)
for $R_{7,r}$; tag $1$ comes with $B\in\mathrm{GL}(V)$ such that for every $t\in R_{7,r}$ the
subspace $B(P[t])$ is contained in $P[7]$ or contains $e_4$; tag $2$ means $R_{7,r}=F$ and tag $3$
means $R_{7,r}=D$.
\end{enumerate}
In (C3) and in tag $0$ of (C4), compatibility is verified for the pairs $b<a'$ of codes of elements
of $P[t]$, which together with the symmetry of $\theta_\alpha$ and the identity
$\theta_\alpha(u,u)=u$ of \cref{lem:fourchart}(ii) cover all pairs of elements of $P[t]$. In (C2)
the map $A$ is verified to be invertible by checking that it vanishes at no nonzero vector, and
$A(P[t])=P[t']$ by comparing masks.
The tag is $0$ for $6912$ rows, $1$ for $10$ rows, $2$ for one row and $3$ for one row. None of the
twelve rows $R_{7,r}$ with nonzero tag is chartable: a map $\alpha$ as in (C3) satisfies
$n\cdot\theta_\alpha(u,v)=0$ for $t\in R_{7,r}$, $u,v\in P[t]$ and $n\in V$ with $n\cdot w=0$ for $w\in P[t]$,
and for each such row the sum of at most fourteen of these equations has no term in $\alpha$ and
constant term $1$.
% Lean: tag_counts, tagged_not_chartable (P0006Four/Tags.lean)

Next we show by induction on $k\le7$ that every $Z\subseteq\{0,\dots,49\}$ with $|Z|=k$
is $A(R_{k,r})$ for some $r<N_k$ and $A\in\mathrm{GL}(V)$. For $k=0$ take $R_{0,0}=\emptyset$. If
$|Z|=k+1$, choose $s\in Z$ and, by induction, $x<N_k$ and $A$ with $Z\setminus\{s\}=A(R_{k,x})$. Then
$j=A^{-1}s$ is not in $R_{k,x}$, since $s\notin Z\setminus\{s\}$, and (C2) gives $r<N_{k+1}$ and $B$
with $B(R_{k,x}\cup\{j\})=R_{k+1,r}$. Hence $Z=A(R_{k,x}\cup\{j\})=AB^{-1}(R_{k+1,r})$ by
\cref{lem:fiftyplanes}(iv).

For (i), enlarge $Z$ to a set $Z'\supseteq Z$ of six indices, which is possible
because there are fifty, and write $Z'=B(R_{6,r})$. Then $B^{-1}Z\subseteq R_{6,r}$, which is chartable
by (C3), and a set contained in a chartable set is chartable, so $A=B^{-1}$ works. For (ii), write
$Z=B(R_{7,r})$ and put $A=B^{-1}$, so that $AZ=R_{7,r}$. By (C4), the tag $0$ gives (a), the tag $1$
gives (b), and the tags $2$ and $3$ give (c) and (d).
\end{proof}

\subsection{At most six shadows}

\begin{corollary}[six shadows suffice]\label{cor:sixshadows}
Let $E$ be an abelian group with $2e=0$ for every $e\in E$, let $I$ be a set and let
$(H_i)_{i\in I}$ be subgroups of $G$ with $|Y(H)|\le6$ (\cref{lem:fiftyplanes}(v)). Then there are a
$\GF2$-vector space structure on $(V\times V)\times E$, a bijection $f\colon G\to(V\times V)\times E$
and subspaces $U_i$ of $(V\times V)\times E$ such that $f(x)\in U_i$ if and only if $x\in H_i$, for
every $i\in I$ and every $x\in G$.
\end{corollary}
% Lean: cor_sixshadows (P0006Four/Theorems.lean), FourFactors.linearizable_of_chartable, FourFactors.compatible_map, FourFactors.six_linearizable (B0145/FourFactors/Six.lean)

\begin{proof}
\Cref{prop:fourcover}(i) gives $A\in\mathrm{GL}(V)$ and a map $\alpha$ with $\alpha(0)=0$
such that $P[j]$ is $\alpha$-compatible for every $j\in AY(H)$. We claim that
$\Sh(\hat AH_i)=A(\Sh H_i)$, which holds by \cref{lem:fourlift}(i), is $\alpha$-compatible for every
$i$. By \cref{lem:fiftyplanes}(iii) there are three cases. If $|\Sh H_i|\le2$, then
$|A(\Sh H_i)|\le2$, and if $\Sh H_i=V$, then $A(\Sh H_i)=V$; both are $\alpha$-compatible by
\cref{lem:fourchart}(ii). Otherwise $\Sh H_i=P[j]$ with $j\in Y(H)$, and $A(P[j])=P[Aj]$ with
$Aj\in AY(H)$. By \cref{lem:fourchart}(iv) the family $(\hat AH_i)_{i\in I}$ has the required
structure, bijection and subspaces, and \cref{lem:fourlift}(ii) transfers them to $(H_i)_{i\in I}$.
\end{proof}

When $E$ is finite, a structure, a bijection $f$ and subspaces $U_i$ as in \cref{cor:sixshadows} give
$\Prof_2(H)=\Prof_2(U)$, since $f$ restricts to a bijection from $H_s$ onto $U_s$ for every finite
$s\subseteq I$, the empty set included; so $\Prof_2(H)$ is a $\GF2$-profile, and there are a
finite-dimensional $\GF2$-vector space $M$ and subspaces $U'_i\le M$ with
$\Prof_2(H)(s)=\dim\sum_{i\in s}U'_i$ for every finite $s\subseteq I$.
% Lean: recode_profile, cor_recode4 (P0006Four/Theorems.lean), FourFactors.representable_of_linearizable (B0145/FourFactors/Six.lean)

\begin{proof}[Proof of \cref{thm:main}(iii)]
Let $I$ be finite with $|I|\le6$. Then $|Y(H)|\le|I|\le6$ by \cref{lem:fiftyplanes}(v), and
\cref{cor:sixshadows} gives the structure, the bijection and the subspaces, with $\GF2^4=V$.
\end{proof}
% Lean: FourFactors.six_linearizable, FourFactors.card_reductionIndices (B0145/FourFactors/Six.lean), thm_six (P0006Four/Theorems.lean)

\section{The split-coordinate and dual reductions}\label{sec:fourdual}

In this section $E$ is a finite abelian group with $2e=0$ for every $e\in E$, $G=\Wf\times E$, and
the notation of \cref{sec:fourcharts} is in force. We write an element of $G$ as $(y,z,e)$ with
$y\in W=(\ZZ/4)^3$ the first three cyclic coordinates and $z\in\ZZ/4$ the fourth, so that the
fourth coordinate of $\pi(y,z,e)$ is $\Lo z$. The two cases of \cref{prop:fourcover} treated here
are reduced to \cref{prop:three-seven}.

\subsection{Splitting the last coordinate}

\begin{proposition}[splitting the last coordinate]\label{prop:splitlast}
Let $E$ be a finite abelian group with $2e=0$ for every $e\in E$, let $I$ be a finite set with
$|I|\le7$, and let $(H_i)_{i\in I}$ be subgroups of $\Wf\times E$ such that, for every $i\in I$,
$\Sh(H_i)\le P[7]$ or $e_4\in\Sh(H_i)$. Then $\Prof_2(H)$ is a $(2,7)$-profile.
\end{proposition}
% Lean: FourFactors.splitEquiv, FourFactors.splitEquiv_symm_add, FourFactors.low_mem_seven, FourFactors.split_add_mem, FourFactors.four_smul_eq_zero, FourFactors.splitImage, FourFactors.mem_splitImage, FourFactors.normalForm_mixed (B0145/FourFactors/TypeOne.lean), FourFactors.double, FourFactors.double_mem (B0145/FourFactors/Digits.lean)

\begin{proof}
Let $E'=\ZZ/2\times E\times\ZZ/2$, an abelian group with $2e'=0$ for every $e'\in E'$, and let
\[
\sigma\colon\Wf\times E\to W\times E',\qquad \sigma(y,z,e)=\bigl(y,(\Hi z,e,\Lo z)\bigr).
\]
It is a bijection, with inverse $(y,(b,e,a))\mapsto(y,a+2b,e)$ for $a,b\in\{0,1\}$, since every
$z\in\ZZ/4$ is $\Lo z+2\Hi z$. For $x=(y,z,e)$ and $x'=(y',z',e')$ the digit identities
$\Lo(z+z')=\Lo z+\Lo z'$ and $\Hi(z+z')=\Hi z+\Hi z'+\Lo z\Lo z'$ give
\[
\sigma^{-1}\bigl(\sigma(x)+\sigma(x')\bigr)=x+x'+\bigl((0,0,0,2\Lo z\Lo z'),0\bigr).
\]
Let $H=H_i$ and $x,x'\in H$. If $\Lo z\Lo z'=0$, the right-hand side is $x+x'\in H$. Otherwise
$\Lo z=1$, so the fourth coordinate of $\pi(x)\in\Sh(H)$ is $1$. Every element of $P[7]$ has fourth
coordinate $0$, so $\Sh(H)\not\le P[7]$ and therefore $e_4\in\Sh(H)$. The correction is
$((0,0,0,2),0)=\hat\iota(e_4)$, which lies in $H$ by \cref{lem:fourchart}(iii), and again the right-hand side
lies in $H$. Hence $\sigma(H)$ is closed under addition. It contains $\sigma(0)=0$, and it contains
$-w=w+w+w$ with $w$, because $4(W\times E')=0$. So every $\sigma(H_i)$ is a subgroup of $W\times E'$.

Since $\sigma$ is a bijection, $\sigma(H_s)=\bigcap_{i\in s}\sigma(H_i)$, so $|H_s|=|\sigma(H)_s|$ for every
$s\subseteq I$, and $|\Wf\times E|=|W\times E'|$. Hence $\Prof_2(H)=\Prof_2(\sigma(H))$, and
\cref{prop:three-seven}, applied to the at most seven subgroups $\sigma(H_i)$ of $W\times E'$, shows
that this is a $(2,7)$-profile.
\end{proof}

\subsection{The row \texorpdfstring{$D$}{D}}

For the row $D$ we pass to the character dual family of \cref{lem:dualfamily}, whose ambient group
turns out to have a double of order at most $8$ and is therefore covered by $W\times F'$ with
$2F'=0$.

\begin{proposition}[the row $D$]\label{prop:hyperplanes}
Let $E$ be a finite abelian group with $2e=0$ for every $e\in E$, let
$(d_1,\dots,d_7)=(7,14,24,25,31,32,34)$, and let $H_1,\dots,H_7$ be subgroups of $G=\Wf\times E$ with
$\Sh(H_i)=P[d_i]$ for every $i$. Let $X'$ be the group of \cref{lem:dualfamily}(b) for $X=G$ and
$N=\{1,\dots,7\}$. Then $|2X'|\le8$, and $\Prof_2(H)$ is a $(2,7)$-profile.
\end{proposition}
% Lean: FourFactors.hyperplanes, FourFactors.card_sub, FourFactors.hyperplanes_card, FourFactors.hyperplanes_bound, FourFactors.doubling, FourFactors.two_smul_quotient, FourFactors.card_power_of_two, FourFactors.index_natural, FourFactors.linear_term_natural, FourFactors.card_sup_mul_inf, FourFactors.layer, FourFactors.layers, FourFactors.card_layer, FourFactors.card_layers, FourFactors.mem_ker_layers, FourFactors.ker_layer_cases, FourFactors.layers_bound, FourFactors.lift_add_self, FourFactors.layers_le, FourFactors.twos_le, FourFactors.dual_two_card, FourFactors.two_dual_bound, FourFactors.four_smul_zero, FourFactors.hyperplane_mixed (B0145/FourFactors/TypeThree.lean), FourFactors.card_V (B0145/FourFactors/Subspaces.lean), FourFactors.lift2, FourFactors.exists_cover, FourFactors.card_comap, FourFactors.logIndex_comap, FourFactors.mixed_of_cover (B0145/FourFactors/Cover.lean), FourFactors.card_range_mul (B0145/FourFactors/Dual.lean), FourFactors.exponent_addChar, FourFactors.representable_indicator, FourFactors.representable_linear, FourFactors.representable_add (B0145/FourFactors/Representable.lean)

\begin{proof}
We use $Q$, $d$, $R$ and $X'=R^\perp$ of \cref{lem:dualfamily}, and put $T=2Q$. By
\cref{lem:dualfamily}(h) and (a), $|2X'|\cdot|R|=|R+T|$ and $|R+T|\cdot|R\cap T|=|R|\cdot|T|$, so
$|2X'|\cdot|R\cap T|=|T|$.

Let $L_i\colon V\to G/H_i$, $L_i(v)=\hat\iota(v)+H_i$, and $L=(L_i)_i\colon V\to Q$,
so that $L=d\circ\hat\iota$. Since $[v]+[v]=\iota(v)$, we have $L(v)=2\,d([v],0)$, so
$L(V)\le R\cap T$. For $q\in Q$ and $g=(w,e)\in G$ with $q_i=g+H_i$, we have
$2q_i=2g+H_i=\hat\iota(\pi g)+H_i$, because $2w=\iota(\Lo w)$ and $2e=0$. So
$T\le\prod_iL_i(V)$. Together,
\[
|2X'|\cdot|L(V)|\le|2X'|\cdot|R\cap T|=|T|\le\prod_{i=1}^7|L_i(V)|.
\]

By \cref{lem:fourchart}(iii), $\hat\iota(u)\in H_i$ for $u\in\Sh(H_i)=P[d_i]$, so
$P[d_i]\le\ker L_i$. By \cref{lem:fiftyplanes}(vi), $|P[d_i]|=8$, so $\ker L_i$, a subgroup of $V$ of order dividing $16$ that contains $P[d_i]$, is $P[d_i]$ or $V$.
Let $J=\{i:\ker L_i\neq V\}$. Since $|L_i(V)|\cdot|\ker L_i|=16$, we get $|L_i(V)|=2$ for $i\in J$ and
$|L_i(V)|=1$ otherwise, and $\ker L=\bigcap_{i\in J}P[d_i]$. By \cref{lem:fiftyplanes}(vi),
$2^{|J|}\cdot|\ker L|\le128$. Since $|L(V)|\cdot|\ker L|=|V|=16$, multiplying the inequality $|2X'|\cdot|L(V)|\le\prod_i|L_i(V)|=2^{|J|}$
by $|\ker L|$ gives $16\,|2X'|\le2^{|J|}\cdot|\ker L|\le128$, so $|2X'|\le8$.

It remains to return to three factors. We have $4G=0$, hence $4Q=0$, and every $\psi\in X'$
satisfies $(4\psi)(q)=\psi(4q)=1$, so $4X'=0$. The group $2X'$ is a $\GF2$-vector space of
dimension $m\le3$. Choose $y_1,\dots,y_m\in X'$ such that $2y_1,\dots,2y_m$ is a basis of $2X'$,
and let $F'=\{t\in X':2t=0\}$. Then $\tau\colon W\times F'\to X'$,
$\tau(a,t)=\sum_{j=1}^ma_jy_j+t$, is a surjective homomorphism: for $x\in X'$ write
$2x=\sum_jc_j\,2y_j$ with $c_j\in\GF2$ and let $a_j\in\{0,1\}\subseteq\ZZ/4$ represent $c_j$ for
$j\le m$ and $a_j=0$ for $j>m$; then $x-\sum_ja_jy_j\in F'$. For a surjective homomorphism
$\tau$ of finite abelian groups and a subgroup $K$ of its target,
$|\tau^{-1}(K)|=|K|\cdot|\ker\tau|$, and preimages commute with intersections, so the families
$(\tau^{-1}(H'_i))_i$ and $(H'_i)_i$ have the same $2$-profile. By \cref{prop:three-seven},
applied to the seven subgroups $\tau^{-1}(H'_i)$ of $W\times F'$, it is a $(2,7)$-profile. By
\cref{lem:dualfamily}(c) this profile is $h^\ast$, where $h=\Prof_2(H)$. So $h^\ast=f+g$ with $f$
a $\GF2$-profile and $g$ a $\GF7$-profile, and \cref{lem:dualfamily}(e) gives
\[
h=\Bigl(\sum_{i=1}^7\Delta_i(h)\,\delta_i+f^\ast\Bigr)+g^\ast .
\]
By \cref{lem:dualfamily}(g) the numbers $\Delta_i(h)$ are natural, so $\sum_i\Delta_i(h)\delta_i$
is a $\GF2$-profile by \cref{lem:dualfamily}(f). By \cref{lem:dualfamily}(d), $f^\ast$ is a
$\GF2$-profile and $g^\ast$ a $\GF7$-profile. A sum of two $\GF2$-profiles is a $\GF2$-profile
(\cref{sec:prelim}), so $h$ is a $(2,7)$-profile.
\end{proof}

\section{The exceptional Fano configuration}\label{sec:fourfano}

This section treats the row $F$ of \cref{prop:fourcover}. After a change of coordinates the
first cyclic factor of $\Wf$ becomes an extra coordinate, and the case analysis of the proof of
\cref{prop:three-seven} is repeated with one extra binary coordinate.

The labels $1,\dots,7$, the lines, the planes $P_x$, the elements $w(x,y)$ and the lines
$\ell(x,y)$ are those of \cref{sec:seven}. Let $L=\{3,5,6\}$, the line of the labels $x$ with
$x\cdot7=0$, so that $\ell(x,y)=L$ if and only if $w(x,y)=7$. For a set $s$ of labels put
$P_s=\bigcap_{x\in s}P_x$, with $P_\emptyset=\Wb$. Define $\varphi_x\colon\Wb\to\GF2$ by
$\varphi_3(u)=u_1+u_3$ and $\varphi_x=0$ for $x\neq3$. Each $\varphi_x$ is linear.

Except in \cref{lem:liftedmodel}, $E$ is an abelian group with $2e=0$ for every $e\in E$. We write the elements of
$W\times\ZZ/4\times E$ as triples $(y,z,e)$ and apply the map $\pi(y,z,e)=\Lo y$, shadows, aligned
families, retention, acceptance and models of \cref{def:coords,def:aligned,def:model} with the tail
$\ZZ/4\times E$ in place of $E$. None of these definitions involves the tail, and parts (a) to (c),
(e) and (f) of \cref{lem:fano} do not involve the group at all. For an aligned family $(H_x)_x$, two labels $x\neq y$
form a \emph{vacant pair} if $w(x,y)\notin\Sh(H_x\cap H_y)$, so that $H$ has full pairs if and
only if no pair is vacant. As in \cref{def:profile}, $H_s=\bigcap_{x\in s}H_x$.

\subsection{Coordinates}

\begin{lemma}[coordinates of the Fano row]\label{lem:fanocoords}
A family $(H_x)_x$ of subgroups of $W\times\ZZ/4\times E$ indexed by the labels satisfies the
\emph{digit condition} if the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\Sh(H_x)=P_x$ for every label $x$.
\item $(0,2,0)\in H_x$ for every label $x\notin L$.
\item $\Lo z=\varphi_x(\Lo y)$ for every label $x\in L$ and every $(y,z,e)\in H_x$.
\end{enumerate}
Let $(f_1,\dots,f_7)=(7,14,24,25,27,28,30)$ and let $H_1,\dots,H_7$ be subgroups of $\Wf\times E$
with $\Sh(H_r)=P[f_r]$ for $r=1,\dots,7$, the shadow being that of \cref{def:coords} for $n=4$. Let $\eta\colon\Wf\times E\to W\times\ZZ/4\times E$ be the
isomorphism $((a_1,a_2,a_3,a_4),e)\mapsto((a_2,a_3,a_4),a_1,e)$ and let $\sigma$ be the permutation
of the labels with $(\sigma(1),\dots,\sigma(7))=(3,2,5,1,6,7,4)$. Then the family
$(\eta(H_{\sigma(x)}))_x$ satisfies the digit condition.
\end{lemma}
% Lean: Fano.Ambient (B0145/Fano/Coordinates.lean), Fano.phi, Fano.DigitCondition (B0145/Fano/DigitCondition.lean), FourFactors.labelEquiv, FourFactors.reorder, FourFactors.fano_table, FourFactors.up_e0, FourFactors.digitCondition_of_fano (B0145/FourFactors/FanoCase.lean), FourFactors.fanoIndices (B0145/FourFactors/Assembly.lean)

\begin{proof}
Write $v\in V$ as $(v_1,u)$ with $u=(v_2,v_3,v_4)\in\Wb$, and write $u$ as an integer
as in \cref{def:coords}. For $x=1,\dots,7$ the subspace $P[f_{\sigma(x)}]$ is $P[24]$, $P[14]$,
$P[27]$, $P[7]$, $P[28]$, $P[30]$, $P[25]$. A check of the sixteen elements of $V$ for each $x$ gives
\[
P[f_{\sigma(x)}]=\{(c,u):u\in P_x,\ \text{and }c=\varphi_x(u)\text{ if }x\in L\}
\]
for every label $x$. Let $x$ be a label and
$g=((a_1,a_2,a_3,a_4),e)\in H_{\sigma(x)}$ with low digits $(c,u)$. Then $\eta(g)$ has
$\Lo y=u$ and $\Lo z=c$. Hence the shadow of $\eta(H_{\sigma(x)})$ is the image of
$P[f_{\sigma(x)}]$ under $(c,u)\mapsto u$, which is $P_x$, and for $x\in L$ every element of
$\eta(H_{\sigma(x)})$ satisfies $\Lo z=c=\varphi_x(\Lo y)$. For $x\notin L$ the vector $(1,0)$ lies
in $P[f_{\sigma(x)}]$, so some $g=(a,e)\in H_{\sigma(x)}$ has low digits $(1,0,0,0)$. Since
$2a_r=2\Lo(a_r)$ in $\ZZ/4$ and $2e=0$, we get $2g=((2,0,0,0),0)\in H_{\sigma(x)}$ and
$\eta(2g)=(0,2,0)$.
\end{proof}

\subsection{Binary coordinates on the kernel}

\begin{lemma}[binary coordinates on the kernel]\label{lem:fanokernel}
Let $M_0=(\Wb\times\GF2\times\GF2)\times E$, let $d(u,c)=((u,0,c),0)\in M_0$ for $u\in\Wb$ and
$c\in\GF2$, let $\delta=d(0,1)$, and let $\Psi\colon W\times\ZZ/4\times E\to\Wb\times M_0$ be the map
$\Psi(y,z,e)=(\Lo y,((\Hi y,\Lo z,\Hi z),e))$. Let $(H_x)_x$ be subgroups of
$W\times\ZZ/4\times E$ indexed by the labels and put $U_x=\{\zeta\in M_0:\Psi^{-1}(0,\zeta)\in H_x\}$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item The map $\Psi$ is a bijection. For $g=(y,z,e)$ and $g'=(y',z',e')$ we have
$\Psi(g+g')=\Psi(g)+\Psi(g')+(0,d(\Lo y\ast\Lo y',\Lo z\Lo z'))$, moreover
$\Psi(g+g)=(0,d(\Lo y,\Lo z))$ and $\Psi(0,2,0)=(0,\delta)$.
\item Each $U_x$ is a subgroup of $M_0$, a group of exponent $2$, hence a $\GF2$-subspace. If $E$
is finite, then $|H_s|=|\Sh(H_s)|\,|U_s|$ for every set $s$ of labels.
\item Suppose that $H$ satisfies the digit condition and let $x$ be a label. Then $d(m,c)\in U_x$
for all $m\in P_x$ and $c\in\GF2$ with $c=\varphi_x(m)$ in case $x\in L$; in particular
$\delta\in U_x$ if $x\notin L$. For $u\in\Wb$, $\zeta\in M_0$ and $m\in U_x$ we have
$\Psi^{-1}(u,\zeta+m)\in H_x$ if and only if $\Psi^{-1}(u,\zeta)\in H_x$. If
$\Psi^{-1}(u,\zeta)\in H_x$ and $\Psi^{-1}(v,\zeta')\in H_x$, then
\[
\Psi^{-1}\bigl(u+v,\ \zeta+\zeta'+D_x(u,v)\bigr)\in H_x,\qquad
D_x(u,v)=d\bigl(u\ast v,\ \varphi_x(u)\varphi_x(v)\bigr).
\]
\item If $E$ is finite and $H$ is aligned with full pairs, then $\Prof_2(H)$ is a
$(2,7)$-profile.
\end{enumerate}
\end{lemma}
% Lean: Fano.Digits, Fano.digitVec, Fano.digitsEquiv, Fano.digitsEquiv_add, Fano.digitsEquiv_double, Fano.digitsEquiv_delta, Fano.kerEquiv, Fano.carryCompatible, Fano.U, Fano.mem_U, Fano.card_split, Fano.full_mixed (B0145/Fano/Coordinates.lean), Fano.delta_mem, Fano.plane_mem, Fano.min_mem, Fano.shift_iff, Fano.digits_add_mem (B0145/Fano/DigitCondition.lean)

\begin{proof}
(a) By \cref{lem:chart}(a) the digits determine $y$ and $z$, and every pair of digits occurs, so
$\Psi$ is a bijection. Low digits add, and by \cref{lem:chart}(a) the high digits of $y+y'$ and
$z+z'$ receive the carries $\Lo y\ast\Lo y'$ and $\Lo z\Lo z'$, which are the two possibly nonzero components
of $d(\Lo y\ast\Lo y',\Lo z\Lo z')$. The group $\Wb\times M_0$ has exponent $2$, and $u\ast u=u$,
$a^2=a$ in $\GF2$, which gives $\Psi(g+g)$. Finally $\Lo2=0$ and $\Hi2=1$ in $\ZZ/4$.

(b) The map $\Psi$ sends $\ker\pi=\{(y,z,e):\Lo y=0\}$ bijectively onto $\{0\}\times M_0$. Clearly
$0\in U_x$. Let $\zeta,\zeta'\in U_x$, put $g=\Psi^{-1}(0,\zeta)$ and $g'=\Psi^{-1}(0,\zeta')$, and let
$a,b$ be the low digits of their $\ZZ/4$-coordinates. By (a),
$\Psi(g+g')=(0,\zeta+\zeta'+d(0,ab))$. If $ab=0$, then $\zeta+\zeta'\in U_x$. If $ab=1$, then $a=1$
and $\Psi(g+g)=(0,\delta)$, whose $\ZZ/4$-coordinate has low digit $0$, so (a) gives
$\Psi(g+g'+(g+g))=(0,\zeta+\zeta')$ with $g+g'+2g\in H_x$. Negatives are automatic in exponent $2$. For the count, the restriction of $\pi$ to $H_s$
has image $\Sh(H_s)$ and kernel $H_s\cap\ker\pi$, and $\Psi$ maps $H_s\cap\ker\pi$ onto
$\{0\}\times U_s$.

(c) Let $m\in P_x$. By alignment some $g\in H_x$ has $\Lo y=m$, and by (a)
$\Psi(g+g)=(0,d(m,\Lo z))$, so $d(m,\Lo z)\in U_x$, where $\Lo z=\varphi_x(m)$ if $x\in L$. If
$x\notin L$, then $\delta\in U_x$ by (a), since $(0,2,0)\in H_x$, and adding $\delta$ changes the
last entry of $d(m,c)$. For the translation let $g=\Psi^{-1}(u,\zeta)\in H_x$ and
$g'=\Psi^{-1}(0,m)\in H_x$. By (a), $\Psi(g+g')=(u,\zeta+m+d(0,a\,b'))$, where $a$ and $b'$ are the
low digits of the $\ZZ/4$-coordinates of $g$ and $g'$. If $x\in L$, then $b'=\varphi_x(0)=0$. If
$x\notin L$ and $ab'=1$, we add $(0,2,0)\in H_x$, which by (a) adds $(0,\delta)$, because the low
digits of $(0,2,0)$ vanish. In both cases $\Psi^{-1}(u,\zeta+m)\in H_x$. The converse follows by
applying this to $\zeta+m$ and $m$, since $m+m=0$. For the sum, (a) gives
$\Psi(g+g')=(u+v,\zeta+\zeta'+d(u\ast v,ab))$ for $g=\Psi^{-1}(u,\zeta)$ and
$g'=\Psi^{-1}(v,\zeta')$, with $a,b$ the low digits of their $\ZZ/4$-coordinates. If $x\in L$, then
$a=\varphi_x(u)$ and $b=\varphi_x(v)$. If $x\notin L$, then $\varphi_x=0$ and
$d(u\ast v,ab)=D_x(u,v)+d(0,ab)$ with $d(0,ab)\in\{0,\delta\}\subseteq U_x$, and the translation
applies.

(d) Let $\rho$ be the retention of $H$. By \cref{prop:models} there is a $\rho$-model $v$ over a
field $\mathbb{F}$ with $q\in\{2,7\}$ elements. \Cref{lem:fano}(d), applied with $\ZZ/4\times E$
in place of $E$, and \cref{lem:fano}(e) give for every $s$ an integer $j_s$ with $|\Sh(H_s)|=2^{j_s}$ and
$|Z_s|=q^{j_s}$, where $j_\emptyset=3$. By (b), $\log_2|H_s|=\log_q|Z_s|+\log_2|U_s|$ for every
$s$, and subtracting from the value at $s=\emptyset$ gives $\Prof_2(H)=\Prof_2(U)+\Prof_q(Z)$. The
first summand is a $\GF2$-profile, as $M_0$ is finite of exponent $2$, and the second is a
$\GF q$-profile.
\end{proof}

\subsection{A vacant pair}

\begin{lemma}[correction at a vacant pair]\label{lem:vacancy}
For a label $x$ let $a_x,b_x\in P_x$ be given as integers by
\[
(a_1,\dots,a_7)=(2,1,3,1,2,1,3),\qquad(b_1,\dots,b_7)=(4,4,4,2,5,6,5),
\]
and put $\tau_x=D_x(a_x,b_x)$. For $\beta\colon\Wb\to M_0$ put
$S_x\beta=\sum_{0\neq u\in P_x}\beta(u)$. Let $H$ satisfy the digit condition, let $k$ be a label,
$w\in\Wb$ nonzero, $t\in M_0$ and $\beta\colon\Wb\to M_0$ with $\beta(0)=0$. For a label $x$ let
$\varepsilon_x\colon\Wb\to M_0$ be the map with $\varepsilon_k(w)=t$ and $\varepsilon_x(u)=0$ for
$(x,u)\neq(k,w)$, and put $\gamma_x=\beta+\varepsilon_x$ and $t_k=t$, $t_x=0$ for $x\neq k$.
\begin{enumerate}[label=(\alph*)]
\item If $w\in P_k$ and $S_x\beta+t_x+\tau_x\in U_x$ for every label $x$, then
\[
\gamma_x(u)+\gamma_x(v)+\gamma_x(u+v)+D_x(u,v)\in U_x\qquad\text{for every label $x$ and all }u,v\in P_x.
\]
\item Let $E$ be finite and let $i,j$ be labels with $i\neq k$ and $j\neq k$ such that every label
$x$ with $w\in P_x$ is one of $i,j,k$, and $w\notin\Sh(H_i\cap H_j)$. If the conclusion of (a)
holds and $t=\zeta_i+\zeta_k=\zeta_j+\zeta'_k$ with $\zeta_i\in U_i$, $\zeta_j\in U_j$ and
$\zeta_k,\zeta'_k\in U_k$, then $\Prof_2(H)$ is a $\GF2$-profile.
\end{enumerate}
\end{lemma}
% Lean: Fano.planeSum (B0145/Fano/Duality.lean), Fano.basisA, Fano.basisB, Fano.target (B0145/Fano/Obstruction.lean), Fano.carry_shift, Fano.cocycle_mem (B0145/Fano/Dichotomy.lean), Fano.bump, Fano.cocycle, Fano.graphGroup, Fano.card_digits, Fano.card_toggle, Fano.card_bump, Fano.card_graph, Fano.representable_of_cocycle (B0145/Fano/Graph.lean)

\begin{proof}
(a) Write $c(u,v)$ for the element in question. Since $\beta(0)=0$ and $w\neq0$, $\gamma_x(0)=0$,
and $D_x(0,v)=D_x(u,0)=0$ as $\varphi_x(0)=0$. Hence $c(0,v)=c(u,0)=0$. For $u=v$ we get
$c(u,u)=D_x(u,u)=d(u,\varphi_x(u))\in U_x$ by \cref{lem:fanokernel}(c), since $u\ast u=u$. Let
$u,v$ be nonzero and distinct. Then $\{u,v,u+v\}=P_x\setminus\{0\}$, so the three values of $\beta$
add up to $S_x\beta$, and those of $\varepsilon_x$ add up to $t_x$, because $w$ is a nonzero element of
$P_k$. Hence
\[
c(u,v)=\bigl(S_x\beta+t_x+\tau_x\bigr)+\bigl(D_x(u,v)+\tau_x\bigr),
\]
and the first summand lies in $U_x$. The listed $a=a_x$ and $b=b_x$ are distinct nonzero elements
of $P_x$, so $\{u,v\}$ is one of $\{a,b\}$, $\{a,a+b\}$, $\{b,a+b\}$. From $a\ast(a+b)=a+a\ast b$,
$b\ast(a+b)=b+a\ast b$, the linearity of $\varphi_x$ and $\varphi_x(a)^2=\varphi_x(a)$ we get
$D_x(u,v)+\tau_x=d(m,\varphi_x(m))$ with $m=0$, $a$ or $b$ respectively. This lies in $U_x$ by
\cref{lem:fanokernel}(c).

(b) Put $N_x=\{(u,\zeta)\in\Wb\times M_0:\Psi^{-1}(u,\zeta+\gamma_x(u))\in H_x\}$. It contains $0$.
Let $(u,\zeta),(v,\zeta')\in N_x$. The first coordinate of $\Psi$ is $\pi$, so $u,v\in\Sh(H_x)=P_x$.
By \cref{lem:fanokernel}(c), $\Psi^{-1}(u+v,\zeta+\zeta'+\gamma_x(u)+\gamma_x(v)+D_x(u,v))\in H_x$,
and translating by the element of (a), which lies in $U_x$, gives
$\Psi^{-1}(u+v,\zeta+\zeta'+\gamma_x(u+v))\in H_x$, as all other terms occur twice. Negatives are
automatic, so $N_x$ is a subgroup of the group $\Wb\times M_0$ of exponent $2$.

Fix a set $s$ of labels. As $\Psi$ is a bijection, $|H_s|$ is the number of $p\in\Wb\times M_0$
with $\Psi^{-1}(p)\in H_x$ for all $x\in s$. Let $A_s$ be the number of $(u,\zeta)$ with
$\Psi^{-1}(u,\zeta+\varepsilon_x(u))\in H_x$ for all $x\in s$. The involution
$(u,\zeta)\mapsto(u,\zeta+\beta(u))$ gives $A_s=|N_s|$. We show $|H_s|=A_s$. If $k\notin s$, then
$\varepsilon_x=0$ for $x\in s$. Let $k\in s$. If $i,j\in s$, the two conditions agree for $u\neq w$,
and for $u=w$ neither is satisfied, because $\varepsilon_i=\varepsilon_j=0$ and
$\Psi^{-1}(w,\zeta)\in H_i\cap H_j$ would give $w\in\Sh(H_i\cap H_j)$. Otherwise let $y=j$ if
$j\in s$ and $y=i$ if $j\notin s$, so that every $x\in s$ with $w\in P_x$ is $y$ or $k$. Write
$t=\zeta_y+\zeta''$ with $\zeta_y\in U_y$ and $\zeta''\in U_k$. The involution
$(u,\zeta)\mapsto(u,\zeta+\zeta_y)$ for $u=w$, the identity for $u\neq w$, maps the first set onto
the second. Indeed, for $u=w$ the condition for $k$ changes by $\zeta_y+t=\zeta''\in U_k$, the
condition for $y\neq k$ by $\zeta_y\in U_y$, both harmless by \cref{lem:fanokernel}(c), and every
other $x\in s$ has $w\notin P_x$, so its condition fails before and after. The translation depends
on $s$. Thus $|H_s|=|N_s|$ for every $s$, including $s=\emptyset$, and $\Prof_2(H)=\Prof_2(N)$ is
a $\GF2$-profile.
\end{proof}

\begin{lemma}[dual obstruction]\label{lem:fanodual}
Let $H$ be a family of subgroups of $W\times\ZZ/4\times E$ indexed by the labels and let $i,j,k$ be
labels. An \emph{obstruction} for $(i,j,k)$ consists of homomorphisms $l_x\colon M_0\to\GF2$, one
for each label $x$, and $\mu,\nu\colon M_0\to\GF2$ such that
\begin{enumerate}[label=(\roman*)]
\item $l_x$ vanishes on $U_x$ for every label $x$,
\item $\sum_{x\in\ell}l_x=0$ for every line $\ell$,
\item $l_x(d(u,c))=x\cdot u$ for every label $x$, every $u\in\Wb$ and every $c\in\GF2$,
\item $\mu+\nu=l_k$,
\item $\mu$ vanishes on $U_i$ and on $U_k$, and $\nu$ vanishes on $U_j$ and on $U_k$.
\end{enumerate}
Let $E$ be finite, let $H$ satisfy the digit condition, and let $i\neq j$ be a vacant pair. Then
the following hold.
\begin{enumerate}[label=(\alph*)]
\item Either $\Prof_2(H)$ is a $\GF2$-profile, or there are a label
$k\in\ell(i,j)\setminus\{i,j\}$ and an obstruction for $(i,j,k)$.
\item If $\ell(i,j)\neq L$, then $\Prof_2(H)$ is a $\GF2$-profile.
\end{enumerate}
\end{lemma}
% Lean: Fano.Obstruction, Fano.third_point, Fano.representable_or_obstruction, Fano.outside_representable (B0145/Fano/Dichotomy.lean), Fano.solvable_or_dual (B0145/Fano/Duality.lean), Fano.extend, Fano.extend_cases, Fano.line_relations, Fano.standard_of_obstruction, Fano.outside_sum, Fano.same_point, Fano.not_obstructed (B0145/Fano/Obstruction.lean)

\begin{proof}
(a) Let $w=w(i,j)$ and let $k$ be the third label of $\ell(i,j)$. By \cref{lem:fano}(b),
$w\in P_k$, $w\neq0$, and every label $x$ with $w\in P_x$ is one of $i,j,k$. Put
$T=(U_i+U_k)\cap(U_j+U_k)$. An element $t\in T$ is a change of the correction at the point
$(k,w)$ that can be absorbed modulo $U_k$ both by $U_i$ and by $U_j$; these are exactly the changes
that the count in \cref{lem:vacancy}(b) tolerates on either side of the vacant pair $\{i,j\}$. In the $\GF2$-vector space $M_0^7$ of families indexed by the labels
consider the subspace $S$ spanned by the families $(S_x\beta)_x$ for $\beta\colon\Wb\to M_0$, the
families $(t_x)_x$ of \cref{lem:vacancy} for $t\in T$, and $\prod_xU_x$, and let
$\tau=(\tau_x)_x$.

If $\tau\in S$, then $\tau=(S_x\beta)_x+(t_x)_x+(\zeta_x)_x$ with $\zeta_x\in U_x$, so that
$S_x\beta+t_x+\tau_x=\zeta_x\in U_x$ for every $x$. Changing $\beta$ at $0$ to $\beta(0)=0$ does not
change $S_x\beta$. Since $t\in T$, it has the two decompositions required in
\cref{lem:vacancy}(b), and \cref{lem:vacancy} shows that $\Prof_2(H)$ is a $\GF2$-profile.

If $\tau\notin S$, there is a linear functional $f$ on $M_0^7$ that vanishes on $S$ with
$f(\tau)\neq0$. Let $l_x(\zeta)$ be the value of $f$ on the family with entry $\zeta$ at $x$ and $0$
elsewhere, so that $f((z_x)_x)=\sum_xl_x(z_x)$. Then (i) holds, $l_k$ vanishes on $T$, and
$\sum_xl_x(\tau_x)\neq0$. A line $\ell$ is the set of labels $x$ with $n\in P_x$ for a nonzero
$n\in\Wb$. For $\beta$ with $\beta(n)=\zeta$ and $\beta(u)=0$ for $u\neq n$, $S_x\beta$ is $\zeta$
for $x\in\ell$ and $0$ otherwise, and $f((S_x\beta)_x)=0$ gives (ii).

For a label $x$ let $r_x\in\GF2^4$ be the vector with $l_x(d(u,c))=r_x\cdot(u,c)$. By (ii) for the
lines $123$, $145$, $246$ and $347$,
\[
r_3=r_1+r_2,\qquad r_5=r_1+r_4,\qquad r_6=r_2+r_4,\qquad r_7=r_3+r_4 .
\]
By (i) and \cref{lem:fanokernel}(c), $r_x\cdot(m,\varphi_x(m))=0$ for $m\in P_x$, and the last entry of
$r_x$ vanishes for $x\notin L$. For $x\in\{1,2,4\}$, which lie off $L$, the first three entries of
$r_x$ are orthogonal to $P_x$, so $r_x=(\epsilon_xx,0)$ with $\epsilon_x\in\GF2$. Then
$r_3=((\epsilon_1,\epsilon_2,0),0)$ and $3\in P_3$ with $\varphi_3(3)=1$ give
$\epsilon_1=\epsilon_2$, and $r_5=((\epsilon_1,0,\epsilon_4),0)$ and $5\in P_5$ give
$\epsilon_1=\epsilon_4$. With $\epsilon=\epsilon_1$ the four relations give $r_x=(\epsilon x,0)$ for
every label $x$. If $\epsilon=0$, every $l_x$ vanishes on $\tau_x$, which lies in the image of $d$, contradicting
$\sum_xl_x(\tau_x)\neq0$. Hence $\epsilon=1$, which is (iii). Finally $l_k$ vanishes on
$T=(U_i+U_k)\cap(U_j+U_k)$, and in a finite-dimensional space the annihilator of an intersection
of two subspaces is the sum of their annihilators. This gives $\mu$ and $\nu$ with (iv) and (v).

(b) Suppose that there is an obstruction for $(i,j,k)$ with $k\in\ell(i,j)\setminus\{i,j\}$. Then
$\ell(i,k)=\ell(j,k)=\ell(i,j)\neq L$. Let $x\neq y$ be labels with $\ell(x,y)\neq L$. At most one
of them lies in $L$, as two labels lie on one line, and $P_x+P_y=\Wb$, as distinct subgroups of
index $2$. For $u\in\Wb$ write $u=m+m'$ with $m\in P_x$ and $m'\in P_y$, and choose bits $c=c'$
equal to $\varphi_x(m)$ if $x\in L$, to $\varphi_y(m')$ if $y\in L$, and to $0$ otherwise. Then
$d(u,0)=d(m,c)+d(m',c')\in U_x+U_y$ by \cref{lem:fanokernel}(c). Applied to $(i,k)$ and to $(j,k)$
this gives $\mu(d(u,0))=\nu(d(u,0))=0$, hence $l_k(d(u,0))=0$ by (iv). Choosing $u$ with $k\cdot u=1$
contradicts (iii). So the second alternative of (a) is impossible.
\end{proof}

\subsection{The obstruction on the line \texorpdfstring{$L$}{L}}

In the proof of \cref{prop:three-seven} the shadows of an aligned family with full pairs have the
orders of a model, and the kernel of $\pi$ supplies a $\GF2$-profile. When the remaining
obstruction lies on $L$, a vacant pair on $L$ has a smaller shadow than any model allows, and the
kernel $U_s$ carries one binary dimension more when $s$ misses $L$: the element $\delta$ lies in
$U_x$ for $x\notin L$, while the functional $\mu$ of the obstruction is $1$ at $\delta$ and vanishes
on $U_x\cap\ker r$ for $x\in L$. \Cref{prop:retraction} splits off this second binary factor
$2^{o(s)}$, and \cref{lem:liftedmodel} moves it into the model: one extra coordinate $z$, tied to
$\xi$ by one linear equation for each label of $L$, adds a factor $q$ exactly when $s$ misses $L$.
Each of the three pairs of $L$ has its own third label, so the three coefficients of these
equations can be chosen independently, and a pair loses the factor $q$ of its model exactly when it
is vacant.

\begin{proposition}[the remaining obstruction]\label{prop:retraction}
Let $E$ be finite, let $H$ satisfy the digit condition, let $i,j,k$ be the three labels of $L$ in
some order, and let $(l_x)_x,\mu,\nu$ be an obstruction for $(i,j,k)$. Put
$r(\zeta)=(l_1\zeta,l_2\zeta,l_4\zeta)\in\Wb$ for $\zeta\in M_0$,
\[
B=\ker r\cap\ker\mu\le M_0,\qquad C_x=\Sh(H_x)\times(U_x\cap B)\le\Wb\times B,
\]
and let $o(s)=1$ if $s\cap L=\emptyset$ and $o(s)=0$ otherwise, for a set $s$ of labels. Then
$\mu(\delta)=1$, and
\[
|H_s|=|\Sh(H_s)|\,2^{o(s)}\,|C_s|\qquad\text{for every set $s$ of labels.}
\]
\end{proposition}
% Lean: Fano.first_bit, Fano.twist_in, Fano.outerBit, Fano.twistBit, Fano.Obstruction.retraction, Fano.Obstruction.dot_retraction, Fano.Obstruction.retraction_digitVec, Fano.Obstruction.mem_twist, Fano.Obstruction.card_twist, Fano.Obstruction.first_bit_one, Fano.Obstruction.kernel, Fano.Obstruction.family, Fano.Obstruction.card_family, Fano.Obstruction.card_decomposition (B0145/Fano/Split.lean)

\begin{proof}
The labels $1,2,4$ are the vectors $e_1,e_2,e_3$, so (iii) of \cref{lem:fanodual} gives
$r(d(u,c))=u$. The relations (ii) for the lines $123,145,246,347$ express every $l_x$ through
$l_1,l_2,l_4$, and give $x\cdot r(\zeta)=l_x(\zeta)$ for every label $x$. By (i), $r(U_x)\subseteq P_x$.

Fix $s$ and let $c_s(p)=\varphi_3(p)$ if $3\in s$ and $c_s(p)=0$ otherwise, for $p\in P_s$. For
$x\in s$ and $p\in P_s$, either $\varphi_x(p)=c_s(p)$ or $x\notin L$. Indeed, if $3\in s$ and
$x\in\{5,6\}$, then $p\in P_3\cap P_x=\{0,7\}$, where $\varphi_3$ and $\varphi_x$ vanish, and the
other cases are immediate. By \cref{lem:fanokernel}(c), $d(p,\varphi_x(p))\in U_x$, and
$d(p,\varphi_x(p))+d(p,c_s(p))$ is $0$ or $\delta$, where $\delta\in U_x$ in the second case since
$x\notin L$. Hence $d(p,c_s(p))\in U_s$, and
\[
\zeta\longmapsto\bigl(r(\zeta),\ \zeta+d(r(\zeta),c_s(r(\zeta)))\bigr)
\]
is a bijection from $U_s$ onto $P_s\times(U_s\cap\ker r)$, with inverse
$(p,\zeta')\mapsto\zeta'+d(p,c_s(p))$. So $|U_s|=|P_s|\,|U_s\cap\ker r|$. The section
$p\mapsto d(p,c_s(p))$ of $r$ depends on $s$.

Next, $\mu(\delta)=1$. Otherwise $\nu(\delta)=l_k(\delta)=k\cdot0=0$ by (iii) and (iv), so that
$\mu(d(u,c))=\alpha\cdot u$ and $\nu(d(u,c))=\alpha'\cdot u$ for some $\alpha,\alpha'\in\Wb$. By (v)
and \cref{lem:fanokernel}(c), $\mu$ vanishes on $d(m,\varphi_i(m))$ for $m\in P_i$ and on
$d(m,\varphi_k(m))$ for $m\in P_k$, so $\alpha$ is orthogonal to $P_i+P_k=\Wb$ and $\alpha=0$.
Likewise $\alpha'=0$ by $P_j+P_k=\Wb$. Then $l_k(d(u,0))=0$ for all $u$, contradicting (iii).

If $s\cap L=\emptyset$, then $\delta\in U_s$ by \cref{lem:fanokernel}(c) and $r(\delta)=0$, so
$\mu$ is onto on $U_s\cap\ker r$ and $|U_s\cap\ker r|=2\,|U_s\cap B|$. If some $x\in s$ lies in
$L=\{i,j,k\}$, then $\mu$ vanishes on $U_s\cap\ker r$: for $x\in\{i,k\}$ by (v), and for $x=j$
because $\mu(\zeta)=l_k(\zeta)+\nu(\zeta)=k\cdot r(\zeta)+0=0$ for $\zeta\in U_j\cap\ker r$. In both
cases $|U_s\cap\ker r|=2^{o(s)}|U_s\cap B|$. By alignment $C_s=P_s\times(U_s\cap B)$, so
$|U_s|=2^{o(s)}|C_s|$, and \cref{lem:fanokernel}(b) gives the identity.
\end{proof}

\begin{lemma}[lifting a model]\label{lem:liftedmodel}
Let $E$ be an arbitrary abelian group and let $H$ be an aligned family of subgroups of
$W\times\ZZ/4\times E$ with retention $\rho$, such that $\ell(x,y)=L$ for every vacant pair
$x\neq y$ and $\rho(L)=0$. Let $K$ be a finite field with $q$ elements and $v$ a $\rho$-model over
$K$. Let $a,b,c\in\{0,1\}$ be $1$ exactly if the pair $\{3,5\}$, $\{3,6\}$, $\{5,6\}$,
respectively, is vacant, read $a,b,c$ in $K$, and put $s'_3=av_6+bv_5$, $s'_5=cv_3$ and $s'_x=0$
for $x\notin\{3,5\}$. For a label $x$ let
\[
Z'_x=\{(\xi,z)\in K^3\times K:\ v_x\cdot\xi=0,\ \text{and }z=s'_x\cdot\xi\text{ if }x\in L\}.
\]
Then for every set $s$ of labels there is $n_s\in\NN$ with
\[
|\Sh(H_s)|=2^{n_s}\qquad\text{and}\qquad|Z'_s|=q^{n_s+o(s)},
\]
where $o(s)$ is as in \cref{prop:retraction}.
\end{lemma}
% Lean: Fano.pairBit, Fano.coefBit, Fano.coefBit_pair, Fano.shift, Fano.lifted, Fano.shift_difference, Fano.card_outer, Fano.card_inner, Fano.card_inner_single, Fano.card_lifted_of_zero, Fano.third_independent, Fano.card_pair (B0145/Fano/Model.lean), Fano.NormalNotProjected, Fano.card_projImage_two, Fano.mem_projImage_iff, Fano.count (B0145/Fano/TypeTwo.lean)

\begin{proof}
The sets $Z'_x$ are subgroups, defined by homogeneous linear equations. An element of $Z'_s$ is a
pair $(\xi,z)$ with $\xi\in Z_s$ and $z=s'_x\cdot\xi$ for every $x\in s\cap L$. Hence
$|Z'_s|=q\,|Z_s|$ if $s\cap L=\emptyset$, and if $s\cap L=\{x\}$ then $z$ is determined by $\xi$ and
$|Z'_s|=|Z_s|$. If $Z_s=0$, then $\xi=0$; one of the graph equations then forces $z=0$ when
$s\cap L\neq\emptyset$, and $z$ is arbitrary when $s\cap L=\emptyset$. Thus $|Z'_s|=q^{o(s)}$ in
this case.

For distinct $x,y\in s$, $\Sh(H_s)\le P_x\cap P_y=\{0,w\}$ with $w=w(x,y)$, and $w\in\Sh(H_s)$ if
and only if every label of $s$ is $\rho$-accepted by $(x,y)$ and $s$ is not a vacant pair. Indeed,
if $w\in\Sh(H_s)$ and $z\in s\setminus\{x,y\}$, then $w\in P_z$, so $\ell=\ell(x,y)\subseteq s$ by
\cref{lem:fano}(b), and $H_s\le\bigcap_{z'\in\ell}H_{z'}$ gives $\rho(\ell)=1$; and if $s=\{x,y\}$,
then $w\in\Sh(H_x\cap H_y)$. Conversely, if $\rho(\ell)=1$, acceptance gives $s\subseteq\ell$, so
$\bigcap_{z'\in\ell}H_{z'}\le H_s$ and $w\in\Sh(H_s)$; if $\rho(\ell)=0$, acceptance gives
$s=\{x,y\}$, which is not vacant, so $w\in\Sh(H_s)$. This replaces \cref{lem:fano}(d), which
assumes full pairs.

For $s=\emptyset$ take $n_s=3$: $|\Sh(H_\emptyset)|=8$ and $|Z'_\emptyset|=q^4$. For $s=\{x\}$ take
$n_s=2$: $|\Sh(H_x)|=|P_x|=4$ by alignment, $|Z_x|=q^2$ by \cref{lem:fano}(e), and the first
paragraph gives $|Z'_x|=q^{2+o(s)}$.

Let $|s|\ge2$ and suppose first that $s$ contains at most one label of $L$. Choose distinct
$x,y\in s$. They are not a vacant pair, since a vacant pair lies on $L$. So $w(x,y)\in\Sh(H_s)$ if
and only if every label of $s$ is accepted by $(x,y)$, and by \cref{lem:fano}(e) the same
condition decides between $|Z_s|=q$ and $|Z_s|=1$. We take $n_s=1$ or $n_s=0$ accordingly, and
the first paragraph gives $|Z'_s|=q^{n_s+o(s)}$.

Suppose next that $s$ contains distinct $x,y\in L$, so that $o(s)=0$ and $\ell(x,y)=L$, and let
$z_0$ be the third label of $L$. A label of $s$ outside $\{x,y\}$ is not accepted by $(x,y)$, as
$\rho(L)=0$. If $s$ contains such a label, then $w(x,y)\notin\Sh(H_s)$ and $Z_s=0$ by
\cref{lem:fano}(e), and $n_s=0$ works. Let $s=\{x,y\}$. Then $Z'_s$ is in bijection with the set
of $\xi\in Z_x\cap Z_y$ with $s'_x\cdot\xi=s'_y\cdot\xi$. The difference $s'_x-s'_y$ is a combination
of $v_x$, $v_y$ and $v_{z_0}$, and its coefficient at $v_{z_0}$ is the vacancy bit of $\{x,y\}$:
for $\{3,5\}$, $\{3,6\}$ and $\{5,6\}$ the difference is congruent to $av_6$, $bv_5$ and $cv_3$
modulo $v_x$ and $v_y$, up to sign, with $z_0=6$, $5$ and $3$. If the pair is not vacant, every
$\xi\in Z_x\cap Z_y$ qualifies, $|Z'_s|=q$ by \cref{lem:fano}(e), and $w(x,y)\in\Sh(H_s)$, so
$n_s=1$. If it is vacant, the condition is $v_{z_0}\cdot\xi=0$, and $\det(v_x,v_y,v_{z_0})\neq0$ by
\cref{def:model}, since $z_0$ is not accepted by $(x,y)$. Then $\xi=0$, $|Z'_s|=1$ and
$w(x,y)\notin\Sh(H_s)$, so $n_s=0$.
\end{proof}

\subsection{The Fano row is mixed}

\begin{proposition}[the Fano row is mixed]\label{prop:fanomixed}
The following hold.
\begin{enumerate}[label=(\alph*)]
\item Let $E$ be finite, let $H$ satisfy the digit condition, let $i,j,k$ be the three labels of
$L$ in some order and let $(l_x)_x,\mu,\nu$ be an obstruction for $(i,j,k)$. Suppose that
$\ell(x,y)=L$ for every vacant pair $x\neq y$ and that the retention $\rho$ of $H$ has $\rho(L)=0$, and
let $v$ be a $\rho$-model over a finite field $K$ with $q$ elements. With $C$ as in
\cref{prop:retraction} and $Z'$ as in \cref{lem:liftedmodel},
\[
\Prof_2(H)=\Prof_2(C)+\Prof_q(Z').
\]
\item If $E$ is finite and $H$ satisfies the digit condition, then $\Prof_2(H)$ is a
$(2,7)$-profile.
\item If $E$ is finite and $H_1,\dots,H_7$ are subgroups of $\Wf\times E$ with $\Sh(H_r)=P[f_r]$
for $r=1,\dots,7$ (shadows as in \cref{def:coords} for $n=4$), where $(f_1,\dots,f_7)=(7,14,24,25,27,28,30)$, then $\Prof_2(H)$ is a
$(2,7)$-profile.
\end{enumerate}
\end{proposition}
% Lean: Fano.natLogb_mul, Fano.logIndex_eq, Fano.logIndex_obstructed, Fano.mixed_of_digitCondition (B0145/Fano/TypeTwo.lean), FourFactors.FanoMixed, FourFactors.mixed_relabel (B0145/FourFactors/Assembly.lean), FourFactors.logIndex_map (B0145/FourFactors/Lift.lean), FourFactors.fanoMixed (B0145/FourFactors/FanoCase.lean)

\begin{proof}
(a) Let $s$ be a set of labels. By \cref{prop:retraction,lem:liftedmodel},
\[
\log_2|H_s|=\log_2|C_s|+n_s+o(s)\qquad\text{and}\qquad\log_q|Z'_s|=n_s+o(s).
\]
At $s=\emptyset$, where $n_\emptyset+o(\emptyset)=3+1$, this reads
$\log_2|W\times\ZZ/4\times E|=\log_2|\Wb\times B|+4$ and $\log_q|K^3\times K|=4$. Subtracting the
two identities at $s$ from those at $\emptyset$ gives
$\Prof_2(H)(s)=\Prof_2(C)(s)+\Prof_q(Z')(s)$.

(b) If $H$ has full pairs, \cref{lem:fanokernel}(d) applies. If some vacant pair $x\neq y$ has
$\ell(x,y)\neq L$, then \cref{lem:fanodual}(b) applies. Otherwise there is a vacant pair $i\neq j$,
and every vacant pair lies on $L$, so $i,j\in L$. By \cref{lem:fanodual}(a), $\Prof_2(H)$ is a
$\GF2$-profile or there is an obstruction for $(i,j,k)$, where $k$ is the third label of $L$. In the
second case $\rho(L)=0$, since $H_L\le H_i\cap H_j$ and $w(i,j)\notin\Sh(H_i\cap H_j)$. By
\cref{prop:models} there is a $\rho$-model over a field $K$ with $q\in\{2,7\}$ elements, and (a)
gives $\Prof_2(H)=\Prof_2(C)+\Prof_q(Z')$. The family $C$ consists of subgroups of the finite group
$\Wb\times B$ of exponent $2$, and $Z'$ of subgroups of $K^3\times K$, of exponent $q$. So the first
summand is a $\GF2$-profile and the second a $\GF2$-profile or a $\GF7$-profile.

(c) By \cref{lem:fanocoords} the family $(\eta(H_{\sigma(x)}))_x$ satisfies the digit condition,
and by (b) its $2$-profile is a $(2,7)$-profile. As $\eta$ is an isomorphism, this is the
$2$-profile of $(H_{\sigma(x)})_x$, and relabelling by $\sigma$ as in \cref{lem:fourlift} gives the
assertion for $H$.
\end{proof}

\section{Assembly, sharpness and field dependence}\label{sec:four}

We prove \cref{thm:main}; part (iii) is proved in \cref{sec:fourcharts}, and parts (iv) and (v)
use the subgroups of \cref{sec:eight}. We use the notation of \cref{sec:fourcharts}: the shadow
$\Sh(H)\le V$ of a subgroup $H$ of $\Wf\times E$, the fifty subspaces $P[j]$, the chartable sets and
the rows $F$ and $D$ of \cref{prop:fourcover}, and the automorphisms $\hat A$ of $\Wf\times E$ of
\cref{lem:fourlift}, with $\hat AH=\hat A(H)$. We write $F_1<\dots<F_7$ and $D_1<\dots<D_7$ for the
elements of $F$ and $D$; they are the sequences $(f_1,\dots,f_7)$ of \cref{prop:fanomixed} and
$(d_1,\dots,d_7)$ of \cref{prop:hyperplanes}.

\subsection{Proof of the main theorem}

\begin{proof}[Proof of \cref{thm:main}(i) for $p=7$]
Let $E$ be finite with $2E=0$, let $n\le7$, let $H_1,\dots,H_n$ be subgroups of $G=\Wf\times E$ and
let $Y=\{j:\Sh(H_i)=P[j]\text{ for some }i\}$, so that $|Y|\le n$.

If $|Y|\le6$, \cref{cor:sixshadows} gives a $\GF2$-vector space structure on $(V\times V)\times E$,
a bijection $f\colon G\to(V\times V)\times E$ and subspaces $U_i$ with $f(x)\in U_i$ if and only if
$x\in H_i$, so $\Prof_2(H)$ is a $\GF2$-profile as after \cref{cor:sixshadows}.
% Lean: recode_profile, cor_recode4 (P0006Four/Theorems.lean)

Let $|Y|=7$. Then $n=7$, and each $H_i$ has a shadow $P[j(i)]$ with $i\mapsto j(i)$ injective,
since otherwise the seven elements of $Y$ would be indices of the shadows of at most six members.
By \cref{prop:fourcover} there is $A\in\mathrm{GL}(V)$ for which one of four alternatives holds,
and by \cref{lem:fourlift}(i),(iii) the subgroups $\hat AH_i$ have the shadows $P[Aj(i)]$ and
$\Prof_2(\hat AH)=\Prof_2(H)$. If $AY$ is chartable with a map $\alpha$, \cref{lem:fourchart}(iv)
gives a $\GF2$-vector space structure on $(V\times V)\times E$ and subspaces $U_i$ with
$\kappa_\alpha(x)\in U_i$ if and only if $x\in\hat AH_i$; by \cref{lem:fourlift}(ii) the bijection
$\kappa_\alpha\circ\hat A$ has this property for the $H_i$, and $\Prof_2(H)$ is a $\GF2$-profile as
before. If there is $B\in\mathrm{GL}(V)$ with $BP[j]\le P[7]$ or $e_4\in BP[j]$ for every $j\in AY$,
then \cref{prop:splitlast} applies to the subgroups $\widehat{BA}H_i$, whose shadows are
$BP[Aj(i)]$. If $AY=F$ or $AY=D$, let $\rho(k)$ be the index with $Aj(\rho(k))=F_k$, respectively
$Aj(\rho(k))=D_k$; then the family $(\hat AH_{\rho(k)})_k$ satisfies the hypothesis of
\cref{prop:fanomixed}(c), respectively of \cref{prop:hyperplanes}. In each case the $2$-profile of
the transformed family is a $(2,7)$-profile, and so is $\Prof_2(H)$, by \cref{lem:fourlift}(iv)
and the relabelling by $\rho$.

By the definition of a $(2,7)$-profile, $\Prof_2(H)=\Prof_2(A')+\Prof_7(B')$ for subspaces $A'_i$ of a
finite $\GF2$-vector space $M$ and $B'_i$ of a finite $\GF7$-vector space $M'$. By \eqref{eq:dual},
$\Prof_2(A')(s)=\dim\sum_{i\in s}A_i'^0$ in $M^\ast$ and $\Prof_7(B')(s)=\dim\sum_{i\in s}B_i'^0$ in
$M'^\ast$, which is the second assertion of (i) with $V_2=M^\ast$, $V_7=M'^\ast$, $U_i=A_i'^0$ and
$U'_i=B_i'^0$. For a finite index set $I$ with $|I|\le7$ in place of $\{1,\dots,n\}$, a bijection
$\psi\colon\{1,\dots,|I|\}\to I$ reduces the assertion to the family $(H_{\psi(k)})_k$, as
relabelling the index set by a bijection carries $\ZZ/p$- and $(2,7)$-profiles to profiles of the
same kind (replace $U_i$ by $U_{\psi(j)}$).
\end{proof}
% Lean: FourFactors.relabel_of_image, FourFactors.seven_mixed, FourFactors.fourFactorThresholds_of (B0145/FourFactors/Assembly.lean), thm_main_i, mixed_of_card, cor_rank4 (P0006Four/Theorems.lean), mixed_iff, exists_rank_of_representable (P0006Four/Cones.lean), Threshold.linear_pull, Threshold.mixed_pull (B0017/SevenSubgroups.lean)

\begin{proof}[Proof of \cref{thm:main}(i) for $p>7$]
In the proof for $p=7$ the field $\GF7$ enters only through \cref{prop:three-seven}, in
\cref{prop:splitlast,prop:hyperplanes}, and through the models of \cref{prop:models}, in
\cref{prop:fanomixed}. We repeat that proof with \cref{thm:oddprimes} with $q=p$ in place of
\cref{prop:three-seven}, with the reductions modulo $p$ of the integer models of \cref{prop:models}
in place of the models over $\GF7$, and with \cref{lem:dualfamily}(d) for $\ZZ/p$. Every case then
gives $\Prof_2(H)=f+g$ with $f$ a $\GF2$-profile and $g$ a $\GF2$-profile or a $\GF p$-profile,
which is a $(2,p)$-profile (\cref{sec:prelim}).
\end{proof}
% Lean: cor_primes4, seven_mixedAt, normalForm_mixedAt, hyperplane_mixedAt, fanoMixedAt, mixed_of_coverAt, mixed_of_digitConditionAt, prime_models, int_models (P0006Four/Primes.lean)

\begin{proof}[Proof of \cref{thm:main}(ii)]
By (i) with $p=7$, $\Prof_2(H)$ is the sum of a rank function over $\GF2$ and one over $\GF7$, both
with coefficient $1$, so it lies in $\mathcal R_n$. In the notation of that proof,
$\Prof_7(B')=\Prof_2(B')/\log_27$ by the remark after \eqref{eq:dual}, and $\Prof_2(A')$ and
$\Prof_2(B')$ are generators of $\FFCone_n$, the subspaces being regarded as subgroups. So
$\Prof_2(H)=\Prof_2(A')+(1/\log_27)\Prof_2(B')$ lies in $\FFCone_n$, already before the closure is
taken.
\end{proof}
% Lean: cor_rank4 (P0006Four/Theorems.lean), mixed_cone, rankCone, closedConeOn, IsFiniteFieldProfileOn (P0006Four/Cones.lean)

\begin{proof}[Proof of \cref{thm:main}(iv) and (v)]
Let $E$ be finite with $2E=0$, let $\varphi_i$, $i\in N$, be as in \cref{def:witness} and
$K_i=\ker\varphi_i\le W$. For finite abelian groups $\Gamma$, $F$ and subgroups $(H_i)_{i\in N}$ of
$\Gamma$ we have $\bigcap_{i\in s}(H_i\times F)=H_s\times F$ and $[\Gamma\times F:H_s\times F]=[\Gamma:H_s]$
for every $s\subseteq N$, so the subgroups $H_i\times F$ of $\Gamma\times F$ have the same
$2$-profile as the $H_i$. The isomorphism $((W\times E)\times\ZZ/4)\to\Wf\times E$,
$(((a,b,c),e),d)\mapsto((a,b,c,d),e)$, maps $(K_i\times E)\times\ZZ/4$ onto $\widetilde K_i$, and an
isomorphism preserves $2$-profiles. Applying the first remark with $F=E$ and with $F=\ZZ/4$ gives
$\Prof_2(\widetilde K)=\Prof_2((K_i)_{i\in N})=h_W$ by \cref{def:witness}.

(iv) By \cref{thm:escape}(iii), $h_W\notin\LinCone_8$, and $\FFCone_8\subseteq\LinCone_8$
(\cref{def:cones}), so $h_W\notin\FFCone_8$. By (ii), the $2$-profile of at most seven subgroups of
$\Wf\times E$ lies in $\FFCone_n\subseteq\LinCone_n$, so eight is the least number in question.

(v) By the same remark, $h$ is the $2$-profile of the seven subgroups $(K_i)_{i\in\{\sv A,\dots,\sv G\}}$
of $W$, the restriction of $h_W$ to the subsets of $\{\sv A,\dots,\sv G\}$. By (i), $h$ is a
$(2,7)$-profile. It is not a $\GF2$-profile by \cref{prop:seven-mixed}(i), and it is not the rank
function of subspaces of a finite-dimensional vector space over a division ring by
\cref{prop:seven-mixed}(ii) with $E'=0$. If $h=\Prof_2(U)$ for subspaces $U_i$ of a
finite-dimensional vector space $M$ over a field with $q$ elements, then $h(\{\sv A\})=2$ gives
$|M/U_{\sv A}|=q^m=4$ for some $m\ge1$, so $2=0$ in the field, and the $U_i$ are subspaces of $M$
regarded as a $\GF2$-vector space, which would make $h$ a $\GF2$-profile. Finally, a bijection $f$
and subspaces $U_i$ as in (iii) for these seven subgroups would map every intersection onto the
corresponding intersection, and give $h=\Prof_2(U)$, a $\GF2$-profile.
\end{proof}
% Lean: kernels4, logIndex_kernels4, logIndex_kernels4_castSucc, seven_not_rank4, seven_not_binary4, seven_not_finiteField4, six_sharp4 (P0006Four/Kernels.lean), thm_main_ii, kernels4_separated, eight_minimum4, seven_sharp4, recode_profile (P0006Four/Theorems.lean), finiteField_cone_subset_rank_cone (P0006Four/Cones.lean), FourFactors.appendEquiv, FourFactors.eight_not_mem_closedCone (B0145/FourFactors/Eight.lean)

\subsection{Quotients and small doubles}

For an abelian group $X$ we write $2X=\{2x:x\in X\}$ and $X[2]=\{x\in X:2x=0\}$.

\begin{corollary}[quotients and small doubles]\label{cor:quotients}
Let $\Gamma$ be a finite abelian group, let $n\le7$ and let $H_1,\dots,H_n$ be subgroups of
$\Gamma$ such that $X=\Gamma/H_{\{1,\dots,n\}}$ satisfies $4x=0$ for every $x\in X$ and $|2X|\le16$. Then
$\Prof_2(H)$ is a $(2,7)$-profile.
\end{corollary}
% Lean: mixed_of_meet, quotient_doubles, exists_cover4 (P0006Four/Quotients.lean)

\begin{proof}
Let $K=H_{\{1,\dots,n\}}$, so that $X=\Gamma/K$, and let $q\colon\Gamma\to X$ be the quotient map. The
group $X$ is finite. The covering step of the proof of \cref{prop:hyperplanes}, with
$\Wf$ in place of $W$ and a basis of $2X$ of at most four elements, gives a surjective
homomorphism $\sigma\colon\Wf\times X[2]\to X$, and $X[2]$ is finite with $2X[2]=0$. Since
$K\le H_i$, we have $q^{-1}(q(H_i))=H_i$ for every $i$. Inverse images under the surjections $q$ and
$\sigma$ keep $2$-profiles, as in that proof, so $\Prof_2(H)=\Prof_2(q(H))$ is the $2$-profile of the
subgroups $\sigma^{-1}(q(H_i))$ of $\Wf\times X[2]$, a $(2,7)$-profile by \cref{thm:main}(i).
\end{proof}

The proof gives two further forms. Let $X$ be an abelian group with a surjective homomorphism
$\sigma\colon\Wf\times F\to X$, where $F$ is finite with $2F=0$; by the covering step this holds for
every finite $X$ with $4X=0$ and $|2X|\le16$. Then the $2$-profile of at most seven subgroups
$K_1,\dots,K_n$ of $X$ is a $(2,7)$-profile, and the $2$-profile of subgroups $(K_i)_{i\in I}$ of $X$
indexed by a finite set $I$ with $|I|\le6$ is a $\GF2$-profile: the preimages $\sigma^{-1}(K_i)$ have
the same $2$-profile, which is a $(2,7)$-profile by \cref{thm:main}(i), respectively a
$\GF2$-profile, since the bijection of \cref{thm:main}(iii) maps every intersection of the
preimages onto the corresponding intersection of subspaces.
% Lean: quotient_cover, quotient_doubles, exists_cover4 (P0006Four/Quotients.lean), FourFactors.card_comap, FourFactors.logIndex_comap (B0145/FourFactors/Cover.lean), FourFactors.representable_of_linearizable (B0145/FourFactors/Six.lean)

\subsection{The eight-variable separation}\label{sec:eight}

\begin{definition}[the functional $T$]\label{def:T}
Let $N=\{\sv A,\sv B,\sv C,\sv D,\sv E,\sv F,\sv G,\sv X\}$ and $\sv S=\sv{DEF}$. For a function $h$
on $2^N$, with the notation of \cref{def:terms}, put
\begin{align*}
T(h)=\hc{\sv X}{\sv{GC}}-\bigl[\,&\hc{\sv X}{\sv{AB}}+\hc{\sv X}{\sv C}-h(\sv X)+\Ih{\sv{AB}}{\sv C}
+2\hc{\sv X}{\sv S}+\hc{\sv G}{\sv X}-\hc{\sv G}{\sv S}\\
&+\hc{\sv D}{\sv{AB}}+\hc{\sv E}{\sv{AC}}+\hc{\sv F}{\sv{BC}}
+h(\sv{AC})+h(\sv{BC})-h(\sv{ABC})-h(\sv C)\\
&+\hc{\sv D}{\sv{GC}}+\hc{\sv E}{\sv{GB}}+\hc{\sv F}{\sv{GA}}+\Ih{\sv G}{\sv{AB}}
+\hc{\sv G}{\sv{DC}}+\hc{\sv G}{\sv{EB}}+\hc{\sv G}{\sv{FA}}\\
&+\Ih{\sv X}{\sv A}+\Ih{\sv G}{\sv C}+\Ih{\sv B}{\sv{AC}}+\hc{\sv B}{\sv{GAC}}\,\bigr].
\end{align*}
This is a linear functional on $\RR^{2^N}$.
\end{definition}
% Lean: Statements.score, Statements.setScore (B0017/Statements/Basic.lean)

\begin{definition}[the example]\label{def:witness}
Write the elements of $W$ as $(a,b,c)$. Define homomorphisms $\varphi_i\colon W\to(\ZZ/4)^2$ for
$i\in N$ by
\begin{gather*}
\varphi_{\sv A}=(a,0),\quad \varphi_{\sv B}=(b,0),\quad \varphi_{\sv C}=(c,0),\quad
\varphi_{\sv D}=(a+b,0),\\
\varphi_{\sv E}=(a+c,0),\quad \varphi_{\sv F}=(b+c,0),\quad
\varphi_{\sv G}=(a+b+c,0),\quad \varphi_{\sv X}=(a-b,2c).
\end{gather*}
For $(a,b,c)$ uniformly distributed on $W$ and $s\subseteq N$, let $h_W(s)$ be the Shannon entropy in
bits of the joint random variable $(\varphi_i)_{i\in s}$. For $s\subseteq N$ let
$\Phi_s\colon W\to((\ZZ/4)^2)^N$ be the homomorphism with components $\varphi_i$ for $i\in s$ and
$0$ for $i\notin s$. Then $h_W(s)=\log_2|\Phi_s(W)|=6-\log_2|\bigcap_{i\in s}\ker\varphi_i|$, an
integer, for every $s\subseteq N$; hence $h_W=\Prof_2((\ker\varphi_i)_{i\in N})$, and the values of
$h_W$ on the sets of \cref{tab:witness} are those listed there.
\end{definition}
% Lean: Statements.witnessVar, Statements.witnessEntropy, Statements.entropy (B0017/Statements/Basic.lean), Witness.joint, Witness.size, Witness.bits, Witness.size_pow, Witness.prob, Witness.witnessEntropy_eq (B0017/Witness.lean), Subgroups.witness (B0017/Subgroups.lean), Threshold.profile_kernels (B0017/Threshold.lean), def_witness, lem_witnessvalues, witness_table (P0006/Scores.lean)

\begin{table}[ht]
\centering
\small
\caption{Values of $h_W$ on thirty-five sets of labels.}\label{tab:witness}
\begin{tabular}{@{}cl@{}}
\toprule
$h_W$ & sets of labels\\
\midrule
$2$ & $\sv A$, $\sv B$, $\sv C$, $\sv G$\\
$3$ & $\sv X$\\
$4$ & $\sv{AB}$, $\sv{AC}$, $\sv{AF}$, $\sv{AG}$, $\sv{BC}$, $\sv{BE}$, $\sv{BG}$, $\sv{CD}$, $\sv{CG}$,
$\sv{CX}$, $\sv{DE}$, $\sv{GX}$,\\
& $\sv{ABD}$, $\sv{ACE}$, $\sv{AFG}$, $\sv{BCF}$, $\sv{BEG}$, $\sv{CDG}$\\
$5$ & $\sv{AX}$, $\sv{ABX}$, $\sv{CGX}$, $\sv{DEF}$, $\sv{DEFX}$\\
$6$ & $\sv{ABC}$, $\sv{ABG}$, $\sv{ACG}$, $\sv{ACX}$, $\sv{BCG}$, $\sv{ABCG}$, $\sv{DEFG}$\\
\bottomrule
\end{tabular}
\end{table}

The joint variable $(\varphi_i)_{i\in s}$ and $\Phi_s$ determine each other, so they have the same
entropy. Each value of the homomorphism $\Phi_s$ is taken on a coset of
$\ker\Phi_s=\bigcap_{i\in s}\ker\varphi_i$, so the image of the uniform distribution is uniform on
$\Phi_s(W)$, a set of $64/|\ker\Phi_s|$ elements, and $|\ker\Phi_s|$ divides $64$. This gives the
formula of \cref{def:witness}. The kernel of $\varphi_{\sv A}$ is $\{a=0\}$, with $16$ elements, and
likewise for $\sv B$, $\sv C$ and $\sv G$; the kernel of $\varphi_{\sv X}$ is $\{a=b,\ 2c=0\}$, with
$8$ elements. For the sets of the row $4$ of \cref{tab:witness} the kernel has $4$ elements: for
example $\sv{AB}$ gives $a=b=0$, $\sv{CG}$ gives $c=0$ and $b=-a$, $\sv{DE}$ gives $b=c=-a$, and
$\sv{GX}$ gives $a=b$ and $c=2a$; the set $\sv{ABD}$ has the kernel of $\sv{AB}$ because
$\varphi_{\sv D}=\varphi_{\sv A}+\varphi_{\sv B}$, $\sv{CDG}$ that of $\sv{CG}$ because
$\varphi_{\sv D}=\varphi_{\sv G}-\varphi_{\sv C}$, and the other sets of this row are similar. For
$\sv{CGX}$ the kernel is $\{c=0,\ a=b,\ 2a=0\}$, for $\sv{AX}$ and $\sv{ABX}$ it is
$\{a=b=0,\ 2c=0\}$, and for $\sv{DEF}$ the equations $a+b=a+c=b+c=0$ give $b=c=-a$ and $2a=0$; each
has two elements, and $\sv{DEFX}$ has the kernel of $\sv{DEF}$ since $a-b=(a+c)-(b+c)$ and
$2c=(a+c)+(b+c)-(a+b)$. In the row $6$ the equations force $a=b=c=0$, for $\sv{DEFG}$ through
$b=c=-a$, $2a=0$ and $a+b+c=-a=0$.

\begin{theorem}[separation by $T$]\label{thm:escape}
With $N$, $T$ and $h_W$ as in \cref{def:T,def:witness}, the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every division ring $K$, every finite-dimensional vector space $V$ over $K$ and all
subspaces $(V_i)_{i\in N}$ of $V$, the function $h(s)=\dim_K\sum_{i\in s}V_i$ satisfies $T(h)\le0$.
\item We have $T(g)\le0$ for every $g\in\LinCone_8$.
\item We have $T(h_W)=1$, and consequently $h_W\notin\LinCone_8$.
\item The cone $\FFCone_8$ is strictly contained in $\AbCone_8$.
\end{enumerate}
\end{theorem}
% Lean: R0049 (B0017/Verify.lean), Statements.AbelianEntropyEscapes (B0017/Statements/Main.lean), abelianEntropyEscapes (B0017/Main.lean), rank_score_nonpos, even_bound, odd_bound (B0017/RankScore.lean), even_inclusion, odd_inclusion (B0017/Inclusion.lean), even_cost, odd_cost (B0017/Costs.lean), thm_escape (P0006/Theorems.lean)

\begin{proof}[Proof of \cref{thm:escape}]
(i) We outline the argument; the declarations listed for \cref{thm:escape} in \cref{app:lean} give the
details of each inequality. Write $d=\dim_K$, denote each $V_i$ by its label and put $S=\sv D+\sv E+\sv F$. By the
modular law $d(Y+Z)+d(Y\cap Z)=d(Y)+d(Z)$, every conditional term and every term $I_h$ of the
bracket in \cref{def:T} is nonnegative on $h$, and so are
$\Sigma=\hc{\sv X}{\sv{AB}}+\hc{\sv X}{\sv C}-h(\sv X)+\Ih{\sv{AB}}{\sv C}$,
$\Gamma=h(\sv{AC})+h(\sv{BC})-h(\sv{ABC})-h(\sv C)$ and
$\hc{\sv G}{\sv X}+\hc{\sv X}{\sv S}-\hc{\sv G}{\sv S}$. Let $\Xi$ be the sum of the six terms
$\hc{\sv D}{\sv{AB}}$, $\hc{\sv D}{\sv{GC}}$, $\hc{\sv E}{\sv{AC}}$, $\hc{\sv E}{\sv{GB}}$,
$\hc{\sv F}{\sv{BC}}$, $\hc{\sv F}{\sv{GA}}$, and $\Xi'$ the sum of $\hc{\sv D}{\sv{AB}}$,
$\hc{\sv E}{\sv{AC}}$, $\hc{\sv F}{\sv{BC}}$, $\hc{\sv G}{\sv{DC}}$, $\hc{\sv G}{\sv{EB}}$,
$\hc{\sv G}{\sv{FA}}$. If $2=0$ in $K$, then
\[
\hc{\sv X}{\sv{GC}}\le\Sigma+\hc{\sv X}{\sv S}+\Xi+\Ih{\sv G}{\sv{AB}}+\Gamma,
\]
and the bracket minus the right-hand side is
$\hc{\sv G}{\sv X}+\hc{\sv X}{\sv S}-\hc{\sv G}{\sv S}+\hc{\sv G}{\sv{DC}}+\hc{\sv G}{\sv{EB}}
+\hc{\sv G}{\sv{FA}}+\Ih{\sv X}{\sv A}+\Ih{\sv G}{\sv C}+\Ih{\sv B}{\sv{AC}}+\hc{\sv B}{\sv{GAC}}\ge0$.
If $2\neq0$ in $K$, then
\[
\hc{\sv X}{\sv{GC}}\le\Sigma+\hc{\sv G}{\sv X}+\hc{\sv X}{\sv S}-\hc{\sv G}{\sv S}+\Xi'+\Gamma
+\Ih{\sv X}{\sv A}+\Ih{\sv G}{\sv C}+\Ih{\sv B}{\sv{AC}}+\hc{\sv B}{\sv{GAC}},
\]
and the bracket minus the right-hand side is
$\hc{\sv X}{\sv S}+\hc{\sv D}{\sv{GC}}+\hc{\sv E}{\sv{GB}}+\hc{\sv F}{\sv{GA}}+\Ih{\sv G}{\sv{AB}}\ge0$.
In both cases $T(h)\le0$.

The first bound comes from the modular law, which gives
$d(\sv X+\sv G+\sv C)-d(\sv G+\sv C)\le\Sigma+\hc{\sv X}{\sv S}+d(P+\sv G+\sv C)-d(\sv G+\sv C)$ with
$P=S\cap(\sv A+\sv B)$, and from the inclusion
\[
\mathcal S\cap(\sv A+\sv B)\le\bigl((\sv B+\sv C)\cap\bigl((\sv A+\sv C)+(\sv G\cap(\sv A+\sv B))\bigr)\bigr)+(\sv G+\sv C),
\]
where $\mathcal S$ is the sum of $\sv D\cap(\sv A+\sv B)\cap(\sv G+\sv C)$,
$\sv E\cap(\sv A+\sv C)\cap(\sv G+\sv B)$ and $\sv F\cap(\sv B+\sv C)\cap(\sv G+\sv A)$: the codimension
of $\mathcal S$ in $S$ is at most $\Xi$, and the right-hand side of the inclusion exceeds $\sv G+\sv C$
by at most $\Ih{\sv G}{\sv{AB}}+\Gamma$ dimensions. For the inclusion write $x=x_D+x_E+x_F$ with
$x_E=y+x_B$ and $x_F=z+x_A$, where $y,z\in\sv G$, $x_B\in\sv B$ and $x_A\in\sv A$; as $2=0$,
$z-y=z+y=x-x_D-x_A-x_B\in\sv G\cap(\sv A+\sv B)$, and $x=(x_B+x_F)+(x_D+y)$ with
$x_B+x_F=x_E+x_A+(z-y)$. The second bound comes from the modular law, which gives
$\hc{\sv X}{\sv{GC}}+\Ih{\sv{AB}}{\sv C}\le\Sigma+\hc{\sv G}{\sv X}+\hc{\sv X}{\sv S}+\Ih{\sv X}{\sv A}
+\Ih{\sv G}{\sv C}+\Ih{\sv B}{\sv{AC}}+\hc{\sv B}{\sv{GAC}}$, and from
$\hc{\sv G}{\sv S}\le\Xi'+\Ih{\sv{AB}}{\sv C}+\Gamma$, which rests on the inclusion
\[
\sv G\cap\bigl((\sv D\cap(\sv A+\sv B))+\sv C\bigr)\cap\bigl((\sv E\cap(\sv A+\sv C))+\sv B\bigr)
\cap\bigl((\sv F\cap(\sv B+\sv C))+\sv A\bigr)\le S+Q,\qquad Q=(\sv A+\sv B)\cap(\sv B+\sv C)\cap(\sv A+\sv C):
\]
for $x=x_D+x_C=x_E+x_B=x_F+x_A$ in the left-hand side, with $x_D,x_E,x_F$ in the intersections and
$x_A,x_B,x_C$ in $\sv A,\sv B,\sv C$, the element $x_A+x_B+x_C-x$ lies in $Q$ and
$2x=(x_D+x_E+x_F)+(x_A+x_B+x_C-x)$, and $2$ is invertible in $K$.
% Lean: rank_score_nonpos, even_bound, odd_bound (B0017/RankScore.lean), even_inclusion, odd_inclusion (B0017/Inclusion.lean), even_cost, odd_cost (B0017/Costs.lean)

(ii) A linear rank function on $N$ is a function $h$ as in (i), so $T\le0$ on the generators of
$\LinCone_8$, and hence on $\LinCone_8$ by continuity.

(iii) By \cref{tab:witness}, $\hc{\sv X}{\sv{GC}}=5-4=1$. The first seven terms of the bracket in
\cref{def:T} take the values
\begin{gather*}
\hc{\sv X}{\sv{AB}}=5-4,\quad \hc{\sv X}{\sv C}=4-2,\quad h(\sv X)=3,\quad \Ih{\sv{AB}}{\sv C}=4+2-6,\\
\hc{\sv X}{\sv S}=5-5,\quad \hc{\sv G}{\sv X}=4-3,\quad \hc{\sv G}{\sv S}=6-5,
\end{gather*}
so together they contribute $1+2-3+0+0+1-1=0$. Each of the nine conditional terms
$\hc{\sv D}{\sv{AB}}$, $\hc{\sv E}{\sv{AC}}$, $\hc{\sv F}{\sv{BC}}$, $\hc{\sv D}{\sv{GC}}$,
$\hc{\sv E}{\sv{GB}}$, $\hc{\sv F}{\sv{GA}}$, $\hc{\sv G}{\sv{DC}}$, $\hc{\sv G}{\sv{EB}}$ and
$\hc{\sv G}{\sv{FA}}$ equals $4-4=0$, and the other terms vanish as well, since
\begin{gather*}
h(\sv{AC})+h(\sv{BC})-h(\sv{ABC})-h(\sv C)=4+4-6-2,\qquad
\Ih{\sv G}{\sv{AB}}=\Ih{\sv B}{\sv{AC}}=2+4-6,\\
\Ih{\sv X}{\sv A}=3+2-5,\qquad \Ih{\sv G}{\sv C}=2+2-4,\qquad \hc{\sv B}{\sv{GAC}}=6-6.
\end{gather*}
The bracket therefore vanishes, and $T(h_W)=1$. By (ii), $h_W\notin\LinCone_8$.
% Lean: Witness.score_bits (B0017/Separation.lean)

(iv) Every generator of $\FFCone_8$ is a generator of $\AbCone_8$, so $\FFCone_8\subseteq\AbCone_8$.
For subspaces $(U_i)_{i\in N}$ of a finite-dimensional vector space over a finite field with $q$
elements, $\Prof_2(U)$ is $\log_2q$ times a linear rank function by the remark after \eqref{eq:dual},
so $T(\Prof_2(U))\le0$ by (i), and $T\le0$ on $\FFCone_8$ by continuity. By \cref{def:witness},
$h_W=\Prof_2((\ker\varphi_i)_{i})$ is a generator of $\AbCone_8$, while $T(h_W)=1$. Hence
$h_W\in\AbCone_8\setminus\FFCone_8$.
\end{proof}

\section{Odd-prime ambient groups}\label{sec:oddp}

Throughout this section $p$ is a prime, $\Lambda=(\ZZ/p^2)^3$ and $E$ is an abelian group, and the
hypothesis $pe=0$ for every $e\in E$ is stated where it is used. For a commutative ring $R$ and
$u,v,w\in R^3$ we write $u\cdot v$ for the dot product, $u\times v$ for the cross product and
$[u,v,w]=u\cdot(v\times w)$ for the determinant of the rows $u,v,w$. Let
$\operatorname{red}\colon\ZZ/p^2\to\GF p$ be the reduction modulo $p$, a ring homomorphism, and let
$\operatorname{lift}\colon\GF p\to\ZZ/p^2$ send $c$ to the class of its representative in
$\{0,\dots,p-1\}$, so that $\operatorname{red}(\operatorname{lift}c)=c$. Both maps act coordinatewise
on $\Lambda$ and on $\GF p^3$, and $\operatorname{red}(x\cdot y)=\operatorname{red}x\cdot\operatorname{red}y$
for $x,y\in\Lambda$. We prove \cref{thm:oddseven}.

We use the following facts on $\ZZ/p^2$. If $a\in\ZZ/p^2$ has $\operatorname{red}a=0$, its
representative in $\{0,\dots,p^2-1\}$ is $pk$ with $0\le k<p$, so $a=p\operatorname{lift}(c)$ for the
class $c$ of $k$. Applied to $a-\operatorname{lift}(\operatorname{red}a)$, and with $p\cdot p=0$ in
$\ZZ/p^2$, this gives $pa=p\operatorname{lift}(\operatorname{red}a)$ for every $a$. If
$p\operatorname{lift}(c)=0$ then $p^2$ divides $pk$ for the representative $k<p$ of $c$, so $c=0$.
Hence $p\operatorname{lift}(c+c')=p(\operatorname{lift}c+\operatorname{lift}c')$ and
$p\operatorname{lift}(-c)=-p\operatorname{lift}(c)$ for $c,c'\in\GF p$. The same holds coordinatewise
for $\Lambda$ and $\GF p^3$.
% Lean: prime_mul_prime, eq_prime_mul_lift, prime_mul_eq, prime_mul_lift_eq_zero, prime_mul_lift_add, prime_mul_lift_neg, eq_prime_smul_liftVec, prime_smul_eq, prime_smul_liftVec_eq_zero, prime_smul_liftVec_add, prime_smul_liftVec_neg (B0052/Residue.lean)

\subsection{Residue images and split maps}

\begin{definition}[residue images and split maps]\label{def:splitmap}
The \emph{residue map} is the homomorphism $\pi_p\colon\Lambda\times E\to\GF p^3$,
$\pi_p(x,e)=\operatorname{red}x$. For a subgroup $H\le\Lambda\times E$ the \emph{residue image}
$R(H)=\pi_p(H)$ is a subgroup of $\GF p^3$, hence a subspace. For a map
$\eta\colon\GF p^3\to\Lambda$ let
\[
\Phi_\eta\colon(\GF p^3\times\GF p^3)\times E\to\Lambda\times E,\qquad
\Phi_\eta((u,z),e)=(\eta(u)+p\operatorname{lift}(z),\,e).
\]
For $u\in\GF p^3$ let $l(u)$ be the first nonzero coordinate of $u$, with $l(0)=0$, and
$\operatorname{rep}(u)=l(u)^{-1}u$, with $\operatorname{rep}(0)=0$. For a map
$y\colon\GF p^3\to\Lambda$ let $\eta_y(u)=\operatorname{lift}(l(u))\,y(\operatorname{rep}(u))$.
\end{definition}
% Lean: reduce, lift, reduceVec, liftVec, reduce_lift, reduceVec_liftVec, reduce_dotProduct (B0052/Residue.lean), residueMap, residueImage, splitMap, leadingEntry, representative, reductionSection (B0052/Splitting.lean)

\begin{lemma}[split maps and their defects]\label{lem:cocycle}
Let $\eta\colon\GF p^3\to\Lambda$ satisfy $\operatorname{red}(\eta(u))=u$ for every $u$, write
$\delta(u,v)=\eta(u)+\eta(v)-\eta(u+v)$, and let $H\le\Lambda\times E$. If $pe=0$ for every
$e\in E$, then $(\delta(u,v),0)\in H$ for all $u,v\in R(H)$ in each of the cases (a), (b) and (c).
\begin{enumerate}[label=(\alph*)]
\item $R(H)=\GF p^3$.
\item $R(H)=\{v:N\cdot v=0\}$ for some $N\in\GF p^3$, and there is $n\in\Lambda$ with
$\operatorname{red}n=N$ and $n\cdot\eta(v)=0$ for every $v$ with $N\cdot v=0$.
\item $\eta=\eta_y$ for a map $y\colon\GF p^3\to\Lambda$ with $\operatorname{red}(y(u))=u$ for every
$u$, and $R(H)\subseteq\GF p\,r$ for some $r\neq0$.
\end{enumerate}
Moreover the following hold for every abelian group $E$.
\begin{enumerate}[label=(\alph*),resume]
\item The map $\Phi_\eta$ is a bijection with $\pi_p(\Phi_\eta((u,z),e))=u$, and for all $u,v$
there is $z\in\GF p^3$ with $\delta(u,v)=p\operatorname{lift}(z)$. If $\eta(0)=0$ and
$(\delta(u,v),0)\in H$ for all $u,v\in R(H)$, then $\{t:\Phi_\eta(t)\in H\}$ is a subgroup of
$(\GF p^3\times\GF p^3)\times E$.
\item If $y\colon\GF p^3\to\Lambda$ satisfies $\operatorname{red}(y(u))=u$ for every $u$, then
$\operatorname{red}(\eta_y(u))=u$ for every $u$, $\eta_y(0)=0$, and
$\eta_y(c\operatorname{rep}(u))=\operatorname{lift}(c)\,y(\operatorname{rep}(u))$ for $u\neq0$ and
$c\in\GF p$.
\end{enumerate}
\end{lemma}
% Lean: cocycle_mem_of_top, cocycle_mem_of_plane, cocycle_mem_of_line, splitMap_bijective, residueMap_splitMap, splitMap_add, splitMap_neg, exists_cocycle_eq, pullbackSubgroup, prime_smul_mem, reduceVec_reductionSection, reductionSection_zero, reductionSection_smul, leadingEntry_smul, leadingEntry_smul_representative, representative_smul, representative_representative, leadingEntry_representative (B0052/Splitting.lean)

\begin{proof}
(d) Since $\operatorname{red}(\eta(u)+p\operatorname{lift}(z))=u$, the residue map recovers $u$. If
$\Phi_\eta((u,z),e)=\Phi_\eta((u',z'),e')$, then $e=e'$, $u=u'$ and
$p\operatorname{lift}(z-z')=0$, so $z=z'$. For $(x,e)\in\Lambda\times E$ the element
$x-\eta(\operatorname{red}x)$ reduces to $0$, so it is $p\operatorname{lift}(z)$ for some $z$, and
$(x,e)=\Phi_\eta((\operatorname{red}x,z),e)$. The element $\delta(u,v)$ reduces to $u+v-(u+v)=0$, so
it is $p\operatorname{lift}(z)$ for some $z$. From
$p\operatorname{lift}(z+z')=p(\operatorname{lift}z+\operatorname{lift}z')$ and
$p\operatorname{lift}(-z)=-p\operatorname{lift}(z)$ we get, for $t=((u,z),e)$ and $t'=((u',z'),e')$,
\[
\Phi_\eta(t+t')=\Phi_\eta(t)+\Phi_\eta(t')-(\delta(u,u'),0),\qquad
\Phi_\eta(-t)=-\Phi_\eta(t)+(\eta(u)+\eta(-u),0).
\]
Now $\Phi_\eta(0)=(\eta(0),0)=0$. If $\Phi_\eta(t),\Phi_\eta(t')\in H$, then $u,u'\in R(H)$, so
$(\delta(u,u'),0)\in H$ and $\Phi_\eta(t+t')\in H$. As $-u\in R(H)$ and $\eta(0)=0$, also
$(\eta(u)+\eta(-u),0)=(\delta(u,-u),0)\in H$, so $\Phi_\eta(-t)\in H$.

(e) We have $l(u)\operatorname{rep}(u)=u$, so $\operatorname{red}(\eta_y(u))=l(u)\operatorname{rep}(u)=u$,
and $\eta_y(0)=\operatorname{lift}(0)\,y(0)=0$. For $b\neq0$ we have $l(bu)=b\,l(u)$, hence
$\operatorname{rep}(bu)=\operatorname{rep}(u)$. For $u\neq0$ this gives
$l(\operatorname{rep}(u))=1$, and for $c\neq0$ it gives $l(c\operatorname{rep}(u))=c$ and
$\operatorname{rep}(c\operatorname{rep}(u))=\operatorname{rep}(u)$. The case $c=0$ is $\eta_y(0)=0$.

(a)--(c) Let $pe=0$ for every $e\in E$. If $w\in\Lambda$ and $\operatorname{red}w\in R(H)$, take
$(x,e)\in H$ with $\operatorname{red}x=\operatorname{red}w$; then
$p(x,e)=(p\operatorname{lift}(\operatorname{red}x),pe)=(pw,0)$, so $(pw,0)\in H$. By (d),
$\delta=\delta(u,v)=p\operatorname{lift}(z)$ with $\operatorname{red}(\operatorname{lift}z)=z$, so
it suffices to show that $\delta=pw$ for some $w$ with $\operatorname{red}w\in R(H)$. In case (a),
$w=\operatorname{lift}z$ will do. In case (b), $u$, $v$ and $u+v$ lie in $R(H)$, so $n\cdot\delta=0$,
while $n\cdot\delta=p\,(n\cdot\operatorname{lift}z)=p\operatorname{lift}(N\cdot z)$; hence
$N\cdot z=0$ and $z\in R(H)$. In case (c), there are $a,b\in\GF p$ with $u=a\operatorname{rep}(r)$
and $v=b\operatorname{rep}(r)$, since $r=l(r)\operatorname{rep}(r)$. By (e),
$\delta=(\operatorname{lift}a+\operatorname{lift}b-\operatorname{lift}(a+b))\,y(\operatorname{rep}(r))$.
The coefficient reduces to $0$, so it is $p\operatorname{lift}(c)$ for some $c\in\GF p$, and
$\delta=pw$ with $w=\operatorname{lift}(c)\,y(\operatorname{rep}(r))$ and
$\operatorname{red}w=c\operatorname{rep}(r)$. If $a\neq0$, then $\operatorname{rep}(r)=a^{-1}u\in R(H)$,
so $c\operatorname{rep}(r)\in R(H)$; the case $b\neq0$ is the same. If $a=b=0$, then
$p\operatorname{lift}(c)=0$, so $c=0$ and $\operatorname{red}w=0\in R(H)$.
\end{proof}

\subsection{Points on rich lines}

We read a nonzero vector $N$ of $K^3$ as a point and a nonzero vector $u$ as a line, the point lying
on the line when $N\cdot u=0$.

\begin{lemma}[a point on at most two rich lines]\label{lem:richpoint}
Let $K$ be a field with $2\neq0$, and let $X\subseteq K^3$ be a nonempty finite set with
$|X|\le7$, $0\notin X$ and $N\times M\neq0$ for all distinct $N,M\in X$. For $P\in X$, call
$u\in K^3$ a \emph{rich line at $P$} if $u\neq0$, $P\cdot u=0$, and there are $M,M'\in X$ with
$M\neq P$, $M'\neq P$, $M\neq M'$ and $M\cdot u=M'\cdot u=0$. Then there is $P\in X$ such that for
all rich lines $u,v,w$ at $P$ with $u\times v\neq0$ and $u\times w\neq0$ we have $v\times w=0$.
\end{lemma}
% Lean: IsRichLine, ne_of_lines, subset_of_three_rich_lines, exists_collinear_of_rich_lines, diagonal_of_rich_lines, exists_point_on_at_most_two_rich_lines (B0052/RichLines.lean), eq_smul_cross, cross_eq_zero_of_common, dotProduct_eq_zero_of_cross, cross_eq_zero_of_cross, triple_eq_zero_of_orthogonal, dotProduct_eq_zero_of_triple (B0052/CrossProduct.lean)

\begin{proof}
We use the following facts for vectors of $K^3$. If $x\times y\neq0$ and $x$, $y$ lie on two lines
$u$ and $v$, then $u\times v=0$, since $u$ and $v$ are multiples of $x\times y$. Three points on one
line have vanishing triple product. A point $z$ with $[z,x,y]=0$ lies on every line through $x$ and
$y$ when $x\times y\neq0$. If $v\neq0$ and $v\times a=v\times b=0$, then $a\times b=0$. Since
distinct points of $X$ have nonzero cross product, the first fact gives: if $P\in X$, if
$y\times y'\neq0$ for two lines $y$ and $y'$ through $P$, and if $x\in X\setminus\{P\}$ lies on $y$
and $z$ lies on $y'$, then $x\neq z$.

Suppose that the conclusion fails, so that every $P\in X$ has three rich lines $u,v,w$ with
$u\times v$, $u\times w$ and $v\times w$ nonzero. Let $P\in X$ be such a point, with points
$a_1\neq a_2$ of $X\setminus\{P\}$ on $u$, $b_1\neq b_2$ on $v$ and $c_1\neq c_2$ on $w$. By the
last fact the seven points $P,a_1,a_2,b_1,b_2,c_1,c_2$ are distinct, and as $|X|\le7$,
$X=\{P,a_1,a_2,b_1,b_2,c_1,c_2\}$. Applying this at an arbitrary point of $X$ shows that for any two
distinct points $M,M'$ of $X$ there are a third point $M''\in X$ and a line $z$ through $M$, $M'$
and $M''$.

Let $x\in\{a_1,a_2\}$, let $x'$ be the other point, let $y\in\{b_1,b_2\}$ and let $y'$ be the other
point. Let $M''$ be a third point on a line $z$ through $x$ and $y$. If $M''=P$, then $z$ is a
multiple of $u$ and of $v$, which contradicts $u\times v\neq0$. If $M''=x'$, then $z$ is a multiple of
$u$, so $y$ lies on $u$ and $u\times v=0$. The case $M''=y'$ is the same with $v$. Hence the third
point is $c_1$ or $c_2$. Let $C$, $C'$, $C''$ and $C'''$ be the third points found for the pairs
$(a_1,b_1)$, $(a_2,b_2)$, $(a_1,b_2)$ and $(a_2,b_1)$. If $C=C''$, then the line through $a_1$ and $C$
contains $b_1$ and $b_2$, so it is a multiple of $v$ and $a_1$ lies on $v$, which is impossible.
In the same way $C\neq C'''$, with the shared point $b_1$, and $C'\neq C'''$, with the shared point
$a_2$. As all four points lie in $\{c_1,c_2\}$, this gives $C'=C$ and $C'''=C''$.

No three of $a=a_1$, $b=a_2$, $c=b_1$, $d=b_2$ are collinear (for instance $[a_1,a_2,b_1]=0$ would put
$b_1$ on $u$), so $[a,b,c]$, $[a,b,d]$, $[a,c,d]$ and $[b,c,d]$ are nonzero. The point $P$ lies on
the lines $ab$ and $cd$, the point $C$ on $ac$ and $bd$, and the point $C''$ on $ad$ and $bc$. If a
point $Q\neq0$ has $[Q,x,y]=[Q,x',y']=0$, then
$Q\times((x\times y)\times(x'\times y'))=(Q\cdot(x'\times y'))(x\times y)-(Q\cdot(x\times y))(x'\times y')=0$,
so $(x\times y)\times(x'\times y')$ is a multiple of $Q$. Expanding each factor by
$(x\times y)\times z=(x\cdot z)y-(y\cdot z)x$ gives the identity, valid over every commutative ring,
\[
\bigl[(a\times b)\times(c\times d),\ (a\times c)\times(b\times d),\ (a\times d)\times(b\times c)\bigr]
=-2\,[a,c,d]\,[b,c,d]\,[a,b,d]\,[a,b,c],
\]
whose left-hand side is therefore a multiple of $[P,C,C'']$ and whose right-hand side is nonzero, as
$2\neq0$. Hence $[P,C,C'']\neq0$. But $P$, $C$ and $C''$ all lie on $w$, so $[P,C,C'']=0$, a
contradiction.
% Lean: quadrangle_identity, diagonal_points_not_collinear (B0052/RichLines.lean), cross_smul_left, cross_smul_right, eq_smul_of_cross_eq_zero (B0052/CrossProduct.lean)
\end{proof}

\subsection{Lifts}

\begin{definition}[lifts]\label{def:lift}
Let $X\subseteq\GF p^3$ be a finite set. A \emph{lift} of $X$ is a map $n\colon\GF p^3\to\Lambda$ with
$\operatorname{red}(n(N))=N$ for every $N\in X$ such that every $u\in\GF p^3$ has some $y\in\Lambda$
with $\operatorname{red}y=u$ and $n(N)\cdot y=0$ for every $N\in X$ with $N\cdot u=0$.
\end{definition}
% Lean: IsLift (B0052/Lifting.lean)

The notation $n$ denotes a simultaneous lift of the incidences of $X$. Its values on $X$ may differ
from the coordinatewise representative lift. An element $y$ as in the definition is a witness for
$u$.

\begin{lemma}[lifts exist]\label{lem:lift}
Let $p\neq2$ and let $X\subseteq\GF p^3$ be a finite set with $|X|\le7$, $0\notin X$ and
$N\times M\neq0$ for all distinct $N,M\in X$. Then $X$ has a lift.
\end{lemma}
% Lean: exists_lift (B0052/Lifting.lean)

\begin{proof}
We use two corrections. First, let $a,y\in\Lambda$ with $\operatorname{red}(a\cdot y)=0$, and write
$a\cdot y=p\operatorname{lift}(c)$. Since $(p\operatorname{lift}(m))\cdot y=p\operatorname{lift}(m\cdot\operatorname{red}y)$
and $a\cdot p\operatorname{lift}(w)=p\operatorname{lift}(\operatorname{red}a\cdot w)$, we have
$(a+p\operatorname{lift}(m))\cdot y=0$ for every $m\in\GF p^3$ with $m\cdot\operatorname{red}y=-c$,
and $a\cdot(y+p\operatorname{lift}(w))=0$ for every $w\in\GF p^3$ with $\operatorname{red}a\cdot w=-c$.
Second, for $u,v\in\GF p^3$ and $\alpha,\beta\in\GF p$: if $u_i\neq0$, then $m=(\alpha/u_i)e_i$
has $m\cdot u=\alpha$; if $u\times v\neq0$, choose $i$ with $D=[u,v,e_i]=(u\times v)_i\neq0$, and
$m=D^{-1}(\alpha\,(v\times e_i)+\beta\,(e_i\times u))$ has $m\cdot u=\alpha$ and $m\cdot v=\beta$.
% Lean: exists_correction (B0052/Residue.lean), exists_normal_correction, exists_point_correction (B0052/Lifting.lean), exists_dotProduct_eq, exists_dotProduct_eq_two (B0052/CrossProduct.lean)

We use induction on $X$. For $X=\emptyset$ the map $\operatorname{lift}$ is a lift, with
$y=\operatorname{lift}(u)$. Let $X\neq\emptyset$. As $p\neq2$, we have $2\neq0$ in $\GF p$, and
\cref{lem:richpoint} gives a point $P\in X$ as there. By induction $X\setminus\{P\}$ has a
lift $n'$, with a witness $y(u)$ for every $u$. For $m\in\GF p^3$ to be chosen, let $n$ agree with
$n'$ except that $n(P)=n_P=\operatorname{lift}(P)+p\operatorname{lift}(m)$. Then
$\operatorname{red}(n_P)=P$, so $\operatorname{red}(n(N))=N$ for every $N\in X$.

\emph{Multiples of a solved line.} Let $r\neq0$ with $n_P\cdot y(r)=0$, and let $u\neq0$ with
$r\times u=0$, so that $u=c\,r$ with $c\neq0$. Then $y'=\operatorname{lift}(c)\,y(r)$ reduces to $u$,
satisfies $n_P\cdot y'=0$, and for $N\in X\setminus\{P\}$ with $N\cdot u=0$ we have $N\cdot r=0$,
hence $n'(N)\cdot y'=0$. So $y'$ is a witness for $u$.

\emph{Choice of $m$.} For $r$ with $P\cdot r=0$ we have
$\operatorname{red}(\operatorname{lift}(P)\cdot y(r))=P\cdot r=0$. If there is a rich line $u_1$ at
$P$, the first correction gives $c_1$ with $n_P\cdot y(u_1)=0$ whenever $m\cdot u_1=-c_1$. If
moreover there is a rich line $u_2$ at $P$ with $u_1\times u_2\neq0$, it gives $c_2$ for $u_2$, and
the second correction gives $m$ with $m\cdot u_1=-c_1$ and $m\cdot u_2=-c_2$. Every rich line $u$
at $P$ satisfies $u_1\times u=0$ or, by the choice of $P$, $u_2\times u=0$, and the previous paragraph
with $r=u_1$ or $r=u_2$ gives a witness for $u$. If every rich line $u$ at $P$ has $u_1\times u=0$,
choose $m$ with $m\cdot u_1=-c_1$ only. If there is no rich line at $P$, let $m=0$.

\emph{Witnesses.} Let $u\in\GF p^3$. For $u=0$ take $y=0$. If $P\cdot u\neq0$, the witness $y(u)$
for $n'$ is one for $n$, as $P$ imposes no condition. If $P\cdot u=0$ and $u$ is a rich line at $P$,
a witness was found above. Let $P\cdot u=0$ and let $u$ not be a rich line at $P$. Then at most one
$N\in X\setminus\{P\}$ satisfies $N\cdot u=0$. We take $y=\operatorname{lift}(u)+p\operatorname{lift}(w)$,
which reduces to $u$. Since $\operatorname{red}(n_P\cdot\operatorname{lift}(u))=P\cdot u=0$, the
first correction gives $c_P$ with $n_P\cdot y=0$ whenever $P\cdot w=-c_P$. If such an $N$ exists, it
gives in the same way $c_N$ with $n'(N)\cdot y=0$ whenever $N\cdot w=-c_N$, and as $N\times P\neq0$,
the second correction gives $w$ satisfying both conditions. Otherwise the second correction gives
$w$ with $P\cdot w=-c_P$, as $P\neq0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:oddseven}}{the theorem for odd p}}

\begin{proof}[Proof of \cref{thm:oddseven}]
(i) Every subspace $S$ of $K^3$, for a field $K$, is $K^3$, or $\{v:n\cdot v=0\}$ for some $n\neq0$,
or contained in $Kr$ for some $r\neq0$. Indeed, for $x,y,z,v\in K^3$ we have
$[x,y,z]\,v=[v,y,z]\,x+[x,v,z]\,y+[x,y,v]\,z$. If $S$ contains $a,b$ with $a\times b\neq0$ and some
$v\in S$ has $[v,a,b]\neq0$, this identity gives $S=K^3$. If $a\times b\neq0$ but $[v,a,b]=0$ for
all $v\in S$, let $n=a\times b$; every $v\in S$ has $n\cdot v=0$, and conversely, if $n\cdot v=0$ and
$n_i\neq0$, the identity with $(x,y,z)=(a,b,e_i)$ writes $v$ as a combination of $a$ and $b$. If
$a\times b=0$ for all $a,b\in S$, take $r=e_1$ if $S=0$ and otherwise a nonzero $r\in S$; then
$r\times v=0$, hence $v\in Kr$, for every $v\in S$.
% Lean: cramer, eq_smul_of_cross_eq_zero, triple_single, submodule_trichotomy (B0052/CrossProduct.lean)

For $i\in I$ let $S_i=R(H_i)$. Let $N_i$ be a chosen nonzero vector with
$S_i=\{v:N_i\cdot v=0\}$ if such a vector exists, and $N_i=0$ otherwise, choosing the same vector for
equal subspaces. Let $X$ be the set of the nonzero $N_i$. Then $|X|\le|I|\le7$ and $0\notin X$. If
$N_i,N_j\in X$ and $N_i\times N_j=0$, then $N_j=cN_i$ with $c\neq0$, so $S_i=S_j$ and $N_i=N_j$.
By \cref{lem:lift}, $X$ has a lift $n$, and we choose for every $u$ a witness $y(u)$. Let
$\eta=\eta_y$. By \cref{lem:cocycle}(e), $\operatorname{red}(\eta(u))=u$ for every $u$ and
$\eta(0)=0$.

Let $i\in I$. If $S_i=\GF p^3$, then \cref{lem:cocycle}(a) applies. If $S_i$ is a plane, then
$N=N_i\in X$ and $S_i=\{v:N\cdot v=0\}$. For $v$ with $N\cdot v=0$ we have
$N\cdot\operatorname{rep}(v)=0$, so $n(N)\cdot y(\operatorname{rep}(v))=0$, and
$n(N)\cdot\eta(v)=\operatorname{lift}(l(v))\,(n(N)\cdot y(\operatorname{rep}(v)))=0$. Hence
\cref{lem:cocycle}(b) applies with $n=n(N)$. If $S_i\subseteq\GF p\,r$ with $r\neq0$, then
\cref{lem:cocycle}(c) applies. In every case $(\eta(u)+\eta(v)-\eta(u+v),0)\in H_i$ for all
$u,v\in S_i$.

The group $(\GF p^3\times\GF p^3)\times E$ has exponent $p$, as $pe=0$ for $e\in E$, so it is a
$\GF p$-vector space whose subgroups are subspaces. By \cref{lem:cocycle}(d), $f=\Phi_\eta^{-1}$ is
a bijection and $U_i=\{t:\Phi_\eta(t)\in H_i\}$ is a subspace, and $f(H_i)=U_i$.

(ii) Let $E$ be finite. The bijection $f$ maps $H_s$ onto $U_s$ for every $s\subseteq I$ and
$\Lambda\times E$ onto $(\GF p^3\times\GF p^3)\times E$, so $\Prof_p(H)=\Prof_p(U)$, a
$\GF p$-profile, and by the remark after \eqref{eq:dual}, $\Prof_2(H)=(\log_2p)\Prof_p(H)=\Prof_2(U)$,
a generator of $\FFCone_I$. By \eqref{eq:dual}, $\Prof_p(H)(s)=\dim\sum_{i\in s}U_i^0$ for every
$s\subseteq I$, with annihilators in the dual of the finite-dimensional $\GF p$-vector space
$(\GF p^3\times\GF p^3)\times E$.
% Lean: oddseven_in_mixed, oddseven_rank (P0006/OddPrimes.lean), exists_smul_of_isProfile, exists_rank_of_isProfile (P0006/Cones.lean)
\end{proof}

\section{Remaining questions}\label{sec:open}

Let $\Gamma$ be a finite abelian group and $H_1,\dots,H_7$ subgroups of $\Gamma$. Does the
function $s\mapsto\log_2[\Gamma:\bigcap_{i\in s}H_i]$ always lie in the mixed-linear cone
$\FFCone_7$ on seven variables? A function outside the larger cone $\LinCone_7$ generated over
division rings would answer this negatively, and \cref{cor:rank} answers it positively for the
groups $(\ZZ/4)^4\times E$ with $2E=0$. Since every $(2,7)$-profile lies in the mixed-linear cone,
\cref{prop:three-seven} answers it positively for the groups $(\ZZ/4)^3\times E$ with $2E=0$ and
\cref{cor:quotients} for the groups $\Gamma$ with $4\Gamma=0$ and $|2\Gamma|\le16$, and
\cref{thm:oddseven}(ii) answers it positively for the groups $(\ZZ/p^2)^3\times E$ with $pE=0$,
where $p$ is an odd prime. Towards the question of AxelHu quoted in the introduction, a first step
is the question whether part (i) of \cref{thm:main} holds for the groups $(\ZZ/4)^5\times E$ with $2E=0$,
and for every finite abelian group of exponent $4$.
% Lean: cor_rank4 (P0006Four/Theorems.lean), quotient_doubles (P0006Four/Quotients.lean), mixed_cone (P0006Four/Cones.lean), seven_in_mixed (P0006/Cones.lean), oddseven_in_mixed (P0006/OddPrimes.lean)

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations giving the numbered result and its constituent constructions, and
the files that contain them. A path \texttt{B0017/X}, \texttt{B0051/X}, \texttt{B0052/X} or
\texttt{B0145/X} denotes the file \texttt{batches/B0017/B0017/X}, \texttt{batches/B0051/B0051/X},
\texttt{batches/B0052/B0052/X} or \texttt{batches/B0145/B0145/X} of \cite{clarelab2026math} at the
commit \texttt{cada2849}, \texttt{94aa5418}, \texttt{dc5be9df} or \texttt{cbc3b86c} respectively, and
its names are relative to the namespace of the batch. A path \texttt{P0006/X},
\texttt{P0006Fields/X} or \texttt{P0006Four/X} denotes a file of the Lake project
\texttt{papers/P0006/lean}, \texttt{papers/P0006/lean-fields} or \texttt{papers/P0006/lean-four}
of \cite{li2026math}, and its names are relative to the namespace
\texttt{P0006}, \texttt{P0006Fields} or \texttt{P0006Four}.

Batch \texttt{B0051} contains a library \texttt{B0017} of its own, in the directory
\texttt{batches/B0051/B0017}, a reduced copy of modules of batch \texttt{B0017}. The two libraries
provide modules of the same names and cannot be loaded in one Lake workspace, so
\cref{thm:oddprimes} is restated in the separate project \texttt{papers/P0006/lean-fields}. Compared
with batch \texttt{B0017} at commit \texttt{cada2849}, the definitions of the copy in the namespace
\texttt{B0017.Statements} that the statement of \cref{thm:oddprimes} uses are \texttt{Cube},
unchanged, and the renamed definitions \texttt{profile}~$\mapsto$~\texttt{logIndex} and
\texttt{IsProfile}~$\mapsto$~\texttt{IsRepresentable}, with the same bodies up to these renamings;
moreover \texttt{Bits3} is unchanged and \texttt{BinaryRecoding}~$\mapsto$~\texttt{GF2Linearizable}
is renamed in the same way. The definition \texttt{B0051.Statements.IsMixedRepresentableOver} has,
for $q=7$ and up to these renamings, the body of \texttt{IsMixedProfile}. The lemmas of \cref{sec:oddfields} use the namespace
\texttt{B0017.Z4Cube}, which is \texttt{B0017.Threshold} renamed. Its definitions have the bodies of
those of \texttt{B0017} up to the renamings \texttt{adjust}~$\mapsto$~\texttt{carryCochain}, \texttt{defect}~$\mapsto$~\texttt{carryCocycle}, \texttt{chart}~$\mapsto$~\texttt{digitEquiv}, \texttt{shadow}~$\mapsto$~\texttt{projImage}, \texttt{code}~$\mapsto$~\texttt{digits}, \texttt{binary}~$\mapsto$~\texttt{binaryImage}, \texttt{bump}~$\mapsto$~\texttt{pointIndicator}, \texttt{toggle}~$\mapsto$~\texttt{shiftEquiv}, \texttt{errorAt}~$\mapsto$~\texttt{shiftedCocycle}, \texttt{ground}~$\mapsto$~\texttt{kerRestrict}, \texttt{units}~$\mapsto$~\texttt{natLogb}, \texttt{Accept}~$\mapsto$~\texttt{InPairClosure}, \texttt{Aligned}~$\mapsto$~\texttt{PlaneImages}, \texttt{FullPairs}~$\mapsto$~\texttt{PairImages}, \texttt{retained}~$\mapsto$~\texttt{dependentLines}, \texttt{Sorted}~$\mapsto$~\texttt{ModelOnIncreasing}, \texttt{patch}~$\mapsto$~\texttt{twistedSubgroup}, \texttt{replacement}~$\mapsto$~\texttt{twistedFamily}, \texttt{Hits}~$\mapsto$~\texttt{CoversAllPlanes} and \texttt{mask}~$\mapsto$~\texttt{bitsOf}, and up to the names of the theorems and local hypotheses used inside the bodies of
\texttt{digits}, \texttt{binaryImage} and \texttt{twistedSubgroup}; its other definitions keep their
names. The copy omits the declarations of \texttt{B0017} that the files of \texttt{B0051} do not
use, among them those on models over $\GF7$.

Batch \texttt{B0145} contains a library \texttt{B0017} of its own, in the directory
\texttt{batches/B0145/B0017}, with unchanged copies of those files of a later revision of batch
\texttt{B0017} that the files of \texttt{B0145} use. For the same reason the four-factor statements
are proved in the separate project \texttt{papers/P0006/lean-four}, which requires only batch
\texttt{B0145}. In the file \texttt{B0017/Statements/Basic.lean} of this copy, compared with batch
\texttt{B0017} at commit \texttt{cada2849}, the definitions are renamed by \texttt{profile}~$\mapsto$~\texttt{logIndex}, \texttt{IsFiniteFieldProfile}~$\mapsto$~\texttt{IsFqCharacterizable}, \texttt{IsAbelianProfile}~$\mapsto$~\texttt{IsAbelianCharacterizable}, \texttt{IsProfile}~$\mapsto$~\texttt{IsRepresentable}, \texttt{IsMixedProfile}~$\mapsto$~\texttt{IsMixedRepresentable}, \texttt{BinaryRecoding}~$\mapsto$~\texttt{GF2Linearizable}, \texttt{score}~$\mapsto$~\texttt{ineqT}, \texttt{setScore}~$\mapsto$~\texttt{setIneqT}, \texttt{balancedScore}~$\mapsto$~\texttt{balancedIneqT} and \texttt{oddCharge}~$\mapsto$~\texttt{kernelIndicator}, with the same bodies up to these renamings, and all other definitions of the file, among
them \texttt{Cube}, \texttt{Bits3}, \texttt{closedCone}, \texttt{IsRankFunction},
\texttt{witnessVar} and \texttt{witnessEntropy}, are literally the same.

\input{leanmap}

\end{document}